\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,array}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,pdfauthor={Santiago Pineda Montoya},bookmarksnumbered=true]{hyperref}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{December 12, 2026}

\hypersetup{pdftitle={How many initial primes generate the multiplicative group modulo a prime?}}
\title[Generation by initial primes]{How many initial primes generate\\ the multiplicative group modulo a prime?}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\Px}{\mathbf P_x}
\newcommand{\Ex}{\mathbf E_x}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Nm}{\operatorname{N}}

\newcommand{\mapref}[2]{\hyperref[#2]{\textcolor{linkred}{#1~\ref*{#2}}}}
\newcommand{\maploc}[2]{\hyperref[#2]{\textcolor{linkred}{#1}}}
\tikzset{
  block/.style={rectangle,draw=black!78,rounded corners=1.1pt,line width=.53pt,
    align=center,text=black,fill=white,inner xsep=3pt,inner ysep=4pt,
    text width=4.27cm,minimum height=1.23cm,outer sep=1pt,
    font=\footnotesize},
  goal/.style={block,fill=black!9,draw=black!83,line width=.88pt},
  finite/.style={block,fill=black!2,draw=black!80,dash pattern=on 3pt off 1.45pt,line width=.77pt},
  proofedge/.style={-{Stealth[length=2mm,width=1.65mm]},draw=black!84,line width=.56pt,
   line cap=round,line join=round,rounded corners=2.2pt},
  topic/.style={font=\scshape\footnotesize,text=black,align=center}
}
\newcommand{\maphead}[1]{{\bfseries\fontsize{8.8}{10.4}\selectfont #1}}
\newcommand{\proofheading}[1]{\par\smallskip\noindent{\bfseries #1.}\enspace}
\makeatletter
\newcommand{\startmap}{\par\medskip\noindent\begin{minipage}{\linewidth}\centering
  \def\@captype{figure}\begin{tikzpicture}[x=5cm,y=-2.04cm]}
\newcommand{\finishmap}[2]{\end{tikzpicture}\caption{#1}\label{#2}\end{minipage}\par\medskip}
\makeatother

\hypersetup{bookmarksdepth=2}
\newcommand{\resultroom}{\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<5\baselineskip\newpage\fi}
\crefname{remark}{Remark}{Remarks}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\begin{document}
\begin{abstract}
Let $\kappa(p)$ be the least number of consecutive primes starting
with $2$ that generate the multiplicative group modulo an odd prime
$p$. We prove the density assertion of Brown and Zassenhaus. The
proportion of primes $p\le X$ with $\kappa(p)>\lfloor\log p\rfloor$
is $O(\log\log\log X/\log\log X)$. More generally, for each
$c>0$, the first $\lfloor c\log p/\log\log p\rfloor$ primes
suffice on a set of lower relative density at least $c/(1+c)$.

We obtain these bounds by studying the index of the subgroup
generated by $r$ multiplicatively independent integers at most
$(\log x)^A$, with $A>1$ fixed and $p$ chosen uniformly among
primes in $(x,2x]$. When $r\log\log x/\log x\to\infty$, one
integer strictly below $A$, chosen before sampling $p$, is a
multiple of the index with probability tending to one. We classify
and realize all limiting laws. For fixed initial segments we give
a counterexample to a proposed extension of Pappalardi's estimate
and a finite rank criterion for its local analogue.

For every $r\to\infty$ with $r\le\log x/\log\log x$, the probability
that $\kappa(p)\le r$ is at least
$(1-o(1))r\log\log x/(\log x+r\log\log x)$.
A fixed zero-free width for the prime-level fields of the base $2$
suffices for density one at every growing length. Under the Riemann
hypothesis for specified fields of growing rank, the probability of
failure is asymptotic to $2^{-r}$ when $r\to\infty$ and
$2^r\sqrt{\log x\log\log x}=o(x^{1/4})$.
\end{abstract}
\maketitle
\raggedbottom
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
How many of the smallest primes does it take to generate all the
nonzero residues modulo a prime? There are two different sources
of a negative answer at a proposed cutoff. All the generators can
belong to a proper power subgroup of small index, or a prime of
large size can divide the index. The distinction matters when the
generators vary with the prime interval. We quantify both effects
and apply the resulting estimates to the question of Brown and
Zassenhaus \cite{BZ}.

\subsection{The problem and its two orders of limits}
Write $\ZZ$ and $\QQ$ for the integers and rationals. A superscript
$\times$ denotes the group of units. Unless otherwise specified,
$p$ and $q$ denote rational primes. We use $\gcd$ for the greatest
common divisor. All logarithms
are natural unless a base is displayed. We use $\#S$ or $|S|$ for
cardinality and $\pi(y)$ for the number of primes up to $y$.
The relative density of a set of primes is the limit of its counting
function divided by $\pi(y)$ as $y\to\infty$ when the limit exists.
Lower and upper relative densities use the limit inferior and superior.
For prime $p$ write $\FF_p=\ZZ/p\ZZ$ and $\FF_p^\times$ for its
multiplicative group. Angle brackets denote the generated subgroup.
We write $f=O(g)$ or $f\ll g$ for $|f|\le Cg$ with $g\ge0$
and a constant $C$ independent of the varying parameters. Subscripts
list permitted dependencies. We write $g\gg f$ for $f\ll g$,
$f\asymp g$ for two-sided bounds on positive functions, $f=o(g)$
for $f/g\to0$ and $f\sim g$ for $f/g\to1$.

Let $p_1=2,p_2=3,\ldots$ be the primes in increasing order. For an odd
prime $p$ put
\[
 \kappa(p)=\min\{j:p_j<p,\
       \langle p_1,\ldots,p_j\bmod p\rangle=\FF_p^\times\}.
\]
The set is nonempty because every positive integer below $p$ factors into
primes below $p$. Brown and Zassenhaus \cite{BZ} investigated the size
of $\kappa(p)$ experimentally. Following the formulation in
\cite[Section~5]{P97}, set
\[
 N(X)=\#\{2<p\le X:\ p\text{ prime},\
                  \kappa(p)>\lfloor\log p\rfloor\}.
\]
The density assertion asks whether $N(X)=o(\pi(X))$. The further question
of whether $N(X)$ is unbounded concerns an exceptional set that can be
invisible in any density-one result.

A more general question arises when the initial primes are replaced by a
tuple of small integers. At what rank can the index of the generated
subgroup be described entirely by finitely many local conditions? In this
question the generators can change with $x$, subject to a height bound,
and the prime is sampled after the tuple is specified. The relevant
uniformity is a bound on the exceptional proportion for each tuple,
with constants independent of that tuple. The exceptional primes themselves
can depend on it.

A tuple $(a_1,\ldots,a_r)$ is multiplicatively independent if
$\prod_{i=1}^r a_i^{e_i}=1$ with integral $e_i$ forces all $e_i=0$.

There is a second question in which the order of limits changes. Given
an infinite multiplicatively independent sequence, first ask for the density
of primes for which a fixed initial segment generates the full group.
One can then let the length of the segment tend to infinity.
Pappalardi \cite[Corollary~4.4 and the ensuing paragraph]{P97} considered
a density of $1+O(2^{-r})$ for $r$ prime generators and suggested
that the same estimate could hold for arbitrary increasing sequences
of multiplicatively independent integers. Twice the squares of the odd primes give a
counterexample with no perfect powers. We give a precise criterion in terms of ranks in the quotients
$\QQ^\times/(\QQ^\times)^q$, with $q$ prime and $(\QQ^\times)^q$ the subgroup of rational $q$th powers.
We treat the two orders of limits separately throughout.

\subsection{Main results for a varying tuple}
Write
\begin{equation}\label{eq:parameters}
 L=\log x,\qquad \ell=\log L,\qquad
 N_x=\pi(2x)-\pi(x),\qquad
 R(x,r)=\frac{\log\ell}{\ell}+\frac{L}{r\ell}.
\end{equation}
We take $x$ sufficiently large and denote uniform probability and expectation
over the primes in $(x,2x]$ by $\Px$ and $\Ex$. Fix a real number $A>1$.
Let $r=r(x)\ge 1$ be an integer and let
\begin{equation}\label{eq:tuple}
 2\le a_1,\ldots,a_r\le L^A
\end{equation}
be multiplicatively independent integers. Since $L^A<x$ for large
$x$, reduction modulo each sampled prime is defined on the group they
generate. For integers $d\ge1$ put $\zeta_d=\exp(2\pi i/d)$ and
take positive real radicals of positive rationals. In $[G:H]$ for
groups we mean the subgroup index, and in $[E:F]$ for fields the
extension degree.
Let $\Gamma$ be the subgroup of $\QQ^\times$ they generate, let
$\Gamma_p$ denote its image in $\FF_p^\times$, and write
\[
 J_p=[\FF_p^\times:\Gamma_p],\qquad
 K_d=\QQ(\zeta_d,a_1^{1/d},\ldots,a_r^{1/d}),\qquad
 n_d=[K_d:\QQ].
\]
Thus $K_1=\QQ$. Use $\lcm$ for the least common multiple. Define
\begin{equation}\label{eq:D}
 D_x=\begin{cases}
 1,&r<2\pi(L),\\
 \lcm\{d\in\ZZ_{\ge1}:d<A,\ n_d\le\ell^4\},&r\ge2\pi(L).
 \end{cases}
\end{equation}
The set in the second line contains $1$ for large $x$. We denote the
Euler totient by $\varphi$, the M\"obius function by $\mu$ and the
indicator of an event $B$ by $\mathbf1_B$. For probability laws
$\nu,\nu'$ on positive integers the total variation distance is
$\frac12\sum_{t\ge1}|\nu(t)-\nu'(t)|$, with $\nu(t)$ denoting the
mass at $t$.

\begin{theorem}[Concentration and distribution]\label{thm:main}
For all $r\ge1$ and $x$ sufficiently large in terms of $A$, one has
\begin{equation}\label{eq:main}
 D_x<A,\qquad \Px(J_p\nmid D_x)\ll_A R(x,r).
\end{equation}
Suppose that $r\ell/L\to\infty$. Then for $t\mid D_x$,
\begin{equation}\label{eq:distribution}
 \Px(J_p=t)=\sum_{e\mid D_x/t}\frac{\mu(e)}{n_{te}}+o(1).
\end{equation}
The main terms form a probability law on the divisors of $D_x$.
Its total variation distance from the law of $J_p$ tends to zero.
Equivalently, for each integer $1\le t<A$,
\begin{equation}\label{eq:short}
 \Px(J_p=t)=\sum_{1\le e<A/t}\frac{\mu(e)}{n_{te}}+o(1).
\end{equation}
The errors are uniform over tuples satisfying \eqref{eq:tuple} in the
sense specified in \cref{rem:uniform}.
\end{theorem}

Thus the index divides one preassigned integer strictly below $A$ outside
the exceptional set. This is stronger than a bound on the individual
index values. For example, when $r\ell/L\to\infty$ and $3<A\le4$, two disjoint sets of primes
of positive limiting proportions cannot exhibit indices $2$ and $3$
for the same sequence of tuples. The main terms in
\eqref{eq:distribution} may vary with $x$. In \cref{thm:limit}
we characterize every subsequential limit as the law of a fixed
tuple's index truncated by taking its greatest common divisor
with a fixed integer $D<A$, and give the converse construction.

For a prime $q$, the local rank is the dimension of the image of $\Gamma$ modulo $q$th powers. Explicitly, put
\[
 s_q=\dim_{\FF_q}\big(\Gamma(\QQ^\times)^q/(\QQ^\times)^q\big).
\]
Here multiplication gives vector addition and raising to an integral power gives scalar multiplication modulo $q$. An empty sum is zero and an empty list of conditions holds vacuously.

\begin{corollary}[Criterion for generation]\label{cor:local}
For all tuples in \eqref{eq:tuple},
\begin{equation}\label{eq:local}
 \Px(J_p>1)\ll_A R(x,r)+
          \sum_{q<A,\ q\ {\rm prime}}\frac{1}{(q-1)q^{s_q}}.
\end{equation}
When $r\ell/L\to\infty$, the probability of generation tends to one
if and only if $s_q\to\infty$ for every prime $q<A$.
In particular, $1<A\le2$ requires no additional rank condition.
\end{corollary}

\resultroom
\begin{corollary}[Initial primes]\label{cor:bz}
One has
\begin{equation}\label{eq:bz}
 N(X)\ll \pi(X)\frac{\log\log\log X}{\log\log X}.
\end{equation}
More generally, for every positive function $w(u)\to\infty$,
\[
 \kappa(p)\le
 \left\lfloor w(p)\frac{\log p}{\log\log p}\right\rfloor
\]
for a set of primes of relative density one.
\end{corollary}

\subsection{Previous results and comparison}
Pappalardi \cite[Theorem~1]{P95} obtained unconditionally
$\kappa(p)\le (1/(2e^2)+o(1))(\log p)^2/\log\log p$
for almost all $p$, by applying the prime number theorem to the
cutoff on p.~466. His exceptional-set estimate at that longer
length is considerably stronger than \eqref{eq:bz}.
This is the closest earlier unconditional bound for the initial segment
that we found. Pappalardi \cite[Theorems~1.5 and~2.2]{P96} also studied
large lower bounds for the size of a subgroup when its rank grows.
An index bound that tends to infinity can leave the event $J_p>1$
undetermined. The generalized Riemann hypothesis (GRH) for a collection of number fields means that all nontrivial
zeros of their Dedekind zeta functions have real part $1/2$.
Under GRH, Pappalardi \cite[Proposition~5.1]{P97} obtains generation
for almost all primes with initial segments
of arbitrarily slowly increasing length. We use neither this hypothesis
nor a fixed-group density formula in \cref{thm:main,cor:local,cor:bz}.
The range of ranks in the unconditional result is more restricted.

For a fixed finitely generated subgroup, the formulas of
Cangelmi and Pappalardi \cite[Theorems~1 and~2]{CP} and
Moree and Stevenhagen \cite[Theorem~4.6]{MS} describe the density
constant and the interaction of the radical extensions. The passage to
a prime density in this framework is conditional in general. We use
the same local degrees. Our issue is to control the entire tail uniformly
while the subgroup and its rank vary. We return to the fixed-group
constants in \cref{sec:fixed}.

Other generation problems involve different choices of the generators
or their exponents. Munsch \cite{Munsch} studies how few elements can be
selected from a substantially longer interval. Klurman, Shparlinski and
Ter\"av\"ainen \cite{KST} consider a large bound $Q$ on the moduli.
For fixed $\varepsilon>0$ they construct a set of at most $(\log Q)^{1+\varepsilon}$
small primes whose subset products cover the unit group for almost all
moduli up to $Q$. Hughes \cite{Hughes} reaches
$(1/\log 2+o(1))\log Q$ primes. Such a covering uses each chosen
prime with exponent zero or one, and the set can be designed for the
covering problem. Here the bases may be prescribed arbitrarily within
\eqref{eq:tuple}, the exponents are unrestricted, and the moduli are prime.
In particular, when $r=\lfloor\log p\rfloor$, the elementary inequality
$2^r<p-1$ for large $p$ rules out a full subset-product covering even
when the subgroup is the entire group.

\subsection{The critical number of generators}
The bound in \eqref{eq:main} for the exceptional proportion stops tending
to zero when $r\ell/L$ tends to a positive constant $c$.
A different statement survives. By \cref{thm:critical}, the first
$\lfloor c\log p/\log\log p\rfloor$ primes generate the group for a
set of primes of lower relative density at least $c/(1+c)$.
For instance, $c=1$ guarantees a lower density of at least one half.
The proof counts a specified subfamily by sieving $p-1$ in the gap
between the two analytic cutoffs. The calculation for fixed levels
is joint with this sieve, which is what preserves the index law.
\Cref{thm:shortinitial,thm:allshort} treat shorter segments.

There are also many failures at small constant multiples of this
scale. At $r\le c_0L/\ell$ with $c_0$ sufficiently small, a common
cubic obstruction gives $\gg N_x/3^r$ failures by
\cref{thm:oddpatterns}. This can coexist with density one.
\Cref{thm:criticalclass} identifies the remaining question as tightness
of the unsifted indices once the conditional law is fixed. Here tightness means that for
each $\epsilon>0$ some fixed $H$ satisfies
$\limsup_{x\to\infty}\Px(J_p>H)<\epsilon$.

\subsection{Short segments and the exceptional probability}
The difficult range in the lower bound arises when $r$ grows
more slowly than $\log\log x$. In \cref{sec:allshort} we sieve
primes splitting in a Kummer field generated by only the first
$\lfloor\sqrt r\rfloor$ primes. This lets us retain many prime
divisors of $p-1$ which do not divide the index.
In \cref{sec:weakzero} the upper estimate for failures uses only
the prime levels of a single base. Counting failures to relative
precision involves a distinct family of growing-rank fields.
Under the hypotheses of \cref{thm:Iplus} we isolate the quadratic
term $2^{-r}$ and, with an additional level-six estimate, the
first cubic correction.
The sharper ranges in \cref{thm:Isharp} follow from a common
conductor bound and a smooth explicit formula. At the largest
prime levels only two radicals are needed.

\subsection{Method of proof}\label{ssec:method}
Each arrow goes from an input to a result using it. Shading marks
conclusions. Dashed boxes identify external estimates, hypotheses or
finite computations. A reference to a proof indicates reuse of an
argument, sometimes under different hypotheses. The labels link to the
relevant passages.

\proofheading{Concentration and generation}
If $J_p$ fails to divide $D_x$, it has a prime-power divisor missing
from $D_x$. At small levels the height restriction forces large
degrees. At intermediate prime levels the conductor over a cyclotomic
base allows us to retain just one radical. At large levels we bound
the index itself by counting collisions of monomials.
\startmap
\node[block] (t) at (0,0) {\maphead{\mapref{Lemma}{lem:trunc}}\\[2pt]Retained radicals};
\node[block] (s) at (1,0) {\maphead{\mapref{Lemma}{lem:split}, \mapref{Lemma}{lem:rank}}\\[2pt]Splitting, rank and height};
\node[finite] (g) at (2,0) {\maphead{Larger sieve \cite{Gallagher}}\\[2pt]Pair counting};
\node[block] (p) at (0,1) {\maphead{\mapref{Prop.}{prop:small}}\\[2pt]Small and fixed levels};
\node[block] (m) at (1,1) {\maphead{\mapref{Prop.}{prop:medium}}\\[2pt]Cyclotomic conductors \cite{TZ}};
\node[block] (j) at (2,1) {\maphead{\mapref{Lemma}{lem:moment}}\\[2pt]Monomial collisions};
\node[finite] (z) at (0,2) {\maphead{Chebotarev \cite{TZ}}\\[2pt]Real zeros \cite{Stark,Siegel}};
\node[block] (a) at (1,2) {\maphead{Prime-power tests}\\[2pt]Missing divisors};
\node[block] (b) at (2,2) {\maphead{\mapref{Prop.}{prop:tail}}\\[2pt]Large prime factors \cite{MV}};
\node[block] (d) at (0,3) {\maphead{\mapref{Lemma}{lem:split}, \mapref{Lemma}{lem:rank}}\\[2pt]One compositum};
\node[goal] (main) at (1,3) {\maphead{\mapref{Theorem}{thm:main}}\\[2pt]One modulus and its law};
\node[block] (u) at (2,3) {\maphead{\mapref{Remark}{rem:uniform}}\\[2pt]Uniformity in the tuple};
\node[block] (f) at (0,4) {\maphead{\mapref{Lemma}{lem:rank}, \mapref{Prop.}{prop:small}}\\[2pt]Prime-level probabilities};
\node[goal] (l) at (1,4) {\maphead{\mapref{Corollary}{cor:local}}\\[2pt]Generation criterion};
\node[block] (v) at (2,4) {\maphead{\mapref{Lemma}{lem:trunc}, \mapref{Prop.}{prop:tail}}\\[2pt]Prime divisors and degrees};
\node[finite] (n) at (0,5) {\maphead{Prime number theorem}\\[2pt]Size of the last generator};
\node[goal] (c) at (1,5) {\maphead{\mapref{Corollary}{cor:bz}}\\[2pt]Brown--Zassenhaus (i)};
\node[block] (direct) at (2,5) {\maphead{\mapref{Sec.}{sec:direct}}\\[2pt]Direct prime-level proof};
\draw[proofedge] (t) -- (p);
\draw[proofedge] ([xshift=-11mm]s.south) -- ++(0,.16) -| ([xshift=11mm]p.north);
\draw[proofedge] (s) -- (m);
\draw[proofedge] (g) -- (j);
\draw[proofedge] (z) -- (p);
\draw[proofedge] ([xshift=11mm]p.south) -- ++(0,.16) -| ([xshift=-11mm]a.north);
\draw[proofedge] ([xshift=11mm]m.south) -- ++(0,.16) -| ([xshift=-11mm]b.north);
\draw[proofedge] (j) -- (b);
\draw[proofedge] (d) -- (main);
\draw[proofedge] (a) -- (main);
\draw[proofedge] ([xshift=-11mm]b.south) -- ++(0,.16) -| ([xshift=11mm]main.north);
\draw[proofedge] (main) -- (u);
\draw[proofedge] (main) -- (l);
\draw[proofedge] (f) -- (l);
\draw[proofedge] (l) -- (c);
\draw[proofedge] (v) -- (direct);
\draw[proofedge] (direct) -- (c);
\draw[proofedge] (n) -- (c);
\finishmap{Both proofs of the initial-prime bound use upper estimates only. Control of real zeros enters the limiting law.}{fig:method}

The primes between the cutoffs have small reciprocal sum when $r\ell/L\to\infty$. The compositum identity then
combines the surviving levels into a single integer $D_x$. Inversion
on its divisors yields the full law. The degree of this compositum
gives the strict inequality $D_x<A$.

\clearpage
\proofheading{A varying tuple and a fixed sequence}
Two limiting operations lead to different questions. In the first,
the tuple varies with the dyadic interval. We extract a subsequence
on which the bounded degrees stabilize and recover the law from
one fixed tuple. Adjoining powers of new primes realizes each
candidate law. In the second, a finite initial segment is held
fixed as the prime bound tends to infinity. Pairwise intersection
bounds measure the defect of the local density. A separate
prime-counting argument identifies this density with a frequency
under the indicated GRH.
\startmap
\node[block] (core) at (0,0) {\maphead{\mapref{Theorem}{thm:main}, \mapref{Corollary}{cor:local}}\\[2pt]Concentration and realization};
\node[block] (data) at (1,0) {\maphead{\mapref{Lemma}{lem:split}, \mapref{Lemma}{lem:rank}}\\[2pt]Divisibility and degrees};
\node[block] (prime) at (2,0) {\maphead{\mapref{Prop.}{prop:small}}\\[2pt]Fixed-level probabilities};
\node[goal] (sharp) at (0,1) {\maphead{\mapref{Sec.}{sec:sharp}}\\[2pt]Sharp height cutoff};
\node[goal] (lim) at (1,1) {\maphead{\mapref{Theorem}{thm:limit}}\\[2pt]Classification and realization};
\node[block] (ex) at (2,1) {\maphead{\mapref{Example}{ex:entangle}}\\[2pt]Dependent local events};
\node[block] (base) at (0,2) {\maphead{\mapref{Eq.}{eq:example}}\\[2pt]One square class};
\node[goal] (counter) at (1,2) {\maphead{\mapref{Sec.}{sec:persistent}}\\[2pt]Persistent failure};
\node[finite] (ob) at (2,2) {\maphead{Quadratic reciprocity}\\[2pt]Primes modulo $8$};
\node[block] (rank) at (0,3) {\maphead{\mapref{Lemma}{lem:rank}}\\[2pt]Two-level degree bound};
\node[goal] (def) at (1,3) {\maphead{\mapref{Theorem}{thm:defect}}\\[2pt]Defect of the local density};
\node[block] (slow) at (2,3) {\maphead{\mapref{Example}{ex:slow}}\\[2pt]Slower convergence};
\node[block] (det) at (0,4) {\maphead{Valuation minor}\\[2pt]Primes outside a finite set};
\node[goal] (fix) at (1,4) {\maphead{\mapref{Theorem}{thm:fixed}}\\[2pt]Finite rank test};
\node[finite] (hyp) at (2,4) {\maphead{GRH at prime levels}\\[2pt]First generator only};
\node[finite] (lo) at (0,5) {\maphead{Splitting under GRH \cite{LO}}\\[2pt]Brun--Titchmarsh \cite{MV}};
\node[goal] (tr) at (1,5) {\maphead{\mapref{Prop.}{prop:grh}}\\[2pt]Transfer to prime densities};
\node[block] (sp) at (2,5) {\maphead{\mapref{Lemma}{lem:split}, \mapref{Lemma}{lem:rank}}\\[2pt]Splitting and degrees};
\draw[proofedge] ([xshift=11mm]core.south) -- ++(0,.16) -| ([xshift=-11mm]lim.north);
\draw[proofedge] (data) -- (lim);
\draw[proofedge] ([xshift=-11mm]prime.south) -- ++(0,.16) -| ([xshift=11mm]lim.north);
\draw[proofedge] (lim) -- (sharp);
\draw[proofedge] (lim) -- (ex);
\draw[proofedge] (base) -- (counter);
\draw[proofedge] (ob) -- (counter);
\draw[proofedge] (rank) -- (def);
\draw[proofedge] (def) -- (slow);
\draw[proofedge] (def) -- (fix);
\draw[proofedge] (det) -- (fix);
\draw[proofedge] (fix) -- (tr);
\draw[proofedge] ([xshift=-11mm]hyp.south) -- ++(0,.16) -| ([xshift=11mm]tr.north);
\draw[proofedge] (lo) -- (tr);
\draw[proofedge] (sp) -- (tr);
\finishmap{The upper branches describe varying tuples. The lower branches fix the length before taking the prime density. \mapref{Prop.}{prop:grh} transfers both local criteria to actual primes.}{fig:mapslaws}

The counterexample in \cref{sec:persistent} can be read independently.
The odd prime occurring in each entry certifies independence, whereas
all the entries represent the same rational square class. The
quadratic obstruction thus persists for arbitrarily long segments.
In \cref{thm:fixed}, an integral minor of a valuation matrix quantifies
the rank growth required for exponential convergence.

In the lower part of \cref{fig:mapslaws}, the arrow into
\cref{prop:grh} refers to its consequence for the two criteria.
The proof that the local constants are prime densities uses only the
first entry to control large prime divisors. In particular, the
transfer itself needs no polynomial growth assumption.

\clearpage
\proofheading{The critical scale and shorter segments}
When $r\ell/L\to c$ with $0<c<\infty$, the intermediate interval
can have nonvanishing reciprocal prime mass. Sifting the predecessor
$p-1$ removes the entire interval at once. We must estimate the
sifted event jointly with splitting at each fixed level. This explains
the use of \cref{lem:ind} in both the conditional law and its
classification. For shorter segments, sifting out all small primes
loses part of the leading constant. The progression estimate in
\cref{lem:varyBV} lets us exclude only the harmful splitting events.
\startmap
\node[block] (small) at (0,0) {\maphead{\mapref{Lemma}{lem:split}, \mapref{Lemma}{lem:trunc}}\\[2pt]Retained fields};
\node[block] (fixed) at (1,0) {\maphead{\mapref{Prop.}{prop:small}}\\[2pt]Fixed levels \cite{TZ}};
\node[block] (joint) at (2,0) {\maphead{\mapref{Lemma}{lem:rank}, \mapref{Lemma}{lem:moment}}\\[2pt]Height and tail control};
\node[block] (bd) at (0,1) {\maphead{\mapref{Remark}{rem:boundary}}\\[2pt]Integer height boundary};
\node[block] (ind) at (1,1) {\maphead{\mapref{Lemma}{lem:ind}}\\[2pt]Sieve and splitting};
\node[block] (cond) at (2,1) {\maphead{Proof of \mapref{Prop.}{prop:medium}}\\[2pt]One suitable radical};
\node[block] (law) at (0,2) {\maphead{Proof of \mapref{Theorem}{thm:limit}}\\[2pt]Stabilized degrees};
\node[goal] (class) at (1,2) {\maphead{\mapref{Theorem}{thm:criticalclass}}\\[2pt]Limits and loss of mass};
\node[goal] (crit) at (2,2) {\maphead{\mapref{Theorem}{thm:critical}}\\[2pt]Critical rank on a sifted set};
\node[goal] (odd) at (0,3) {\maphead{\mapref{Theorem}{thm:oddpatterns}}\\[2pt]Odd-power obstructions};
\node[block] (con) at (1,3) {\maphead{\mapref{Eq.}{eq:manycond}, \mapref{Eq.}{eq:shortconductors}}\\[2pt]Several conductors};
\node[finite] (sieve) at (2,3) {\maphead{Sieve estimates \cite{KedBV,TaoFL}}\\[2pt]Progressions and products};
\node[finite] (page) at (0,4) {\maphead{Landau--Page \cite{FGKMT}}\\[2pt]Large sieve \cite{MV}};
\node[block] (prog) at (1,4) {\maphead{\mapref{Lemma}{lem:varyBV}}\\[2pt]Varying-field progressions};
\node[goal] (short) at (2,4) {\maphead{\mapref{Theorem}{thm:shortinitial}}\\[2pt]Short initial segments};
\node[block] (aux) at (0,5) {\maphead{\mapref{Lemma}{lem:split}, \mapref{Lemma}{lem:rank}}\\[2pt]Splitting in smaller fields};
\node[goal] (all) at (1,5) {\maphead{\mapref{Theorem}{thm:allshort}}\\[2pt]All growing lengths};
\node[block] (tail) at (2,5) {\maphead{\mapref{Lemma}{lem:moment}}\\[2pt]Control above the cutoff};
\draw[proofedge] ([xshift=11mm]small.south) -- ++(0,.16) -| ([xshift=-11mm]ind.north);
\draw[proofedge] (fixed) -- (ind);
\draw[proofedge] (ind) -- (bd);
\draw[proofedge] ([xshift=11mm]ind.south) -- ++(0,.16) -| ([xshift=-11mm]crit.north);
\draw[proofedge] (cond) -- (crit);
\draw[proofedge] (ind) -- (class);
\draw[proofedge] (crit) -- (class);
\draw[proofedge] (law) -- (class);
\draw[proofedge] (con) -- (odd);
\draw[proofedge] (con) -- (prog);
\draw[proofedge] ([xshift=11mm]con.south) -- ++(0,.16) -| ([xshift=-11mm]short.north);
\draw[proofedge] (sieve) -- (short);
\draw[proofedge] (page) -- (prog);
\draw[proofedge] (prog) -- (all);
\draw[proofedge] ([xshift=-11mm]short.south) -- ++(0,.16) -| ([xshift=11mm]all.north);
\draw[proofedge] (aux) -- (all);
\draw[proofedge] (tail) -- (short);
\draw[proofedge] (joint.east) -- (2.492,0) |- (crit.east);
\finishmap{Sifted laws, odd-power failures and short initial segments. The lower branch reuses disjointness from \mapref{Lemma}{lem:ind} and the exceptional-zero argument from \mapref{Prop.}{prop:small} at new degrees.}{fig:mapscrit}

The conductor calculation from \cref{prop:medium} applies once
a suitable entry has been found. The argument in \cref{thm:critical}
produces such an entry at its own rank. The large-rank hypothesis of
\cref{prop:tail} is therefore unnecessary in this branch. For odd prime
levels, the absence of a varying real character gives a complementary
lower bound for the frequency of failure.

The two open questions have different inputs. The upper and lower
bounds in \cref{thm:criticalclass} motivate \cref{que:tight}.
The comparison of \cref{cor:bz} with \cref{thm:oddpatterns} motivates
\cref{que:infinite}. The lengths in these last two results differ.

\clearpage
\proofheading{Which hypotheses control the error}
A zero-free width $\delta$ for a field means that its Dedekind zeta
function has no zero with real part greater than $1-\delta$, where
$0<\delta\le1/2$. An upper splitting estimate for the base two
suffices for density one at every growing length. The estimates of a
relative error for rare failures use other fields. The distinction
between the two hypotheses is explicit in \cref{sec:weakzero}.
\startmap
\node[finite] (h) at (0,0) {\maphead{One radical \cite{FSW}}\\[2pt]Prime-level zero-free width};
\node[block] (data) at (1,0) {\maphead{\mapref{Lemma}{lem:split}, \mapref{Lemma}{lem:rank}}\\[2pt]Degrees and splitting};
\node[finite] (many) at (2,0) {\maphead{Several radicals \cite{FSW}}\\[2pt]Zero-free width at each level};
\node[block] (p) at (0,1) {\maphead{\mapref{Prop.}{prop:Iwidth}}\\[2pt]Prime-level upper estimate};
\node[goal] (fixed) at (1,1) {\maphead{\mapref{Prop.}{prop:Iexceptions}}\\[2pt]Fixed prime, growing rank};
\node[goal] (sum) at (2,1) {\maphead{\mapref{Theorem}{thm:Iplus}}\\[2pt]Quadratic and cubic terms};
\node[goal] (t) at (0,2) {\maphead{\mapref{Theorem}{thm:Iwidth}}\\[2pt]Any growing initial segment};
\node[block] (u) at (1,2) {\maphead{\mapref{Lemma}{lem:moment}}\\[2pt]Control of large indices};
\node[goal] (cor) at (2,2) {\maphead{\mapref{Corollary}{cor:Iplusex}}\\[2pt]Relative error windows};
\node[goal] (c) at (0,3) {\maphead{\mapref{Corollary}{cor:Iwidth}}\\[2pt]Unsifted critical law};
\node[block] (l) at (1,3) {\maphead{\mapref{Lemma}{lem:sharpsmooth}}\\[2pt]Conductor and weights};
\node[goal] (z) at (2,3) {\maphead{\mapref{Theorem}{thm:Isharp}}\\[2pt]Sharper ranges};
\node[block] (k) at (0,4) {\maphead{Proof of \mapref{Theorem}{thm:critical}}\\[2pt]Complement of the sieve};
\node[block] (a) at (1,4) {\maphead{Proof of \mapref{Prop.}{prop:medium}}\\[2pt]Character conductors};
\node[finite] (f) at (2,4) {\maphead{Dedekind explicit formula}\\[2pt]Stated zero-free regions};
\draw[proofedge] (h) -- (p);
\draw[proofedge] ([xshift=-11mm]data.south) -- ++(0,.16) -| ([xshift=11mm]p.north);
\draw[proofedge] ([xshift=-11mm]many.south) -- ++(0,.16) -| ([xshift=11mm]fixed.north);
\draw[proofedge] (many) -- (sum);
\draw[proofedge] (data) -- (fixed);
\draw[proofedge] (p) -- (t);
\draw[proofedge] (u) -- (t);
\draw[proofedge] (sum) -- (cor);
\draw[proofedge] (cor) -- (z);
\draw[proofedge] (l) -- (z);
\draw[proofedge] (k) -- (c);
\draw[proofedge] (a) -- (l);
\draw[proofedge] ([xshift=-11mm]f.north) -- ++(0,-.16) -| ([xshift=11mm]l.south);
\draw[proofedge] (p.west) -- (-.492,1) |- (c.west);
\draw[proofedge] ([xshift=11mm]u.north) -- ++(0,-.16) -| ([xshift=-11mm]sum.south);
\finishmap{Separate zero hypotheses. \mapref{Prop.}{prop:Iwidth} supplies a sufficient condition for the two applications on the left. Rare-event estimates use fields of several generators.}{fig:mapszero}

At one fixed prime level we need an error smaller than the inverse
degree. When summing over levels, the high levels can be tested with
the first two generators. Their independence modulo large prime
exponents follows from a nonzero minor of their valuation matrix.
The finite calculation in \cref{sec:census} determines actual
exceptions in a bounded interval. It enters only the census table.
\startmap
\node[finite] (a) at (0,0) {\maphead{\mapref{Sec.}{sec:census}}\\[2pt]Order descent on CPU and GPU};
\node[goal] (c) at (1,0) {\maphead{\mapref{Table}{tab:census}}\\[2pt]All nine failures};
\node[finite] (b) at (2,0) {\maphead{\mapref{Sec.}{sec:census}}\\[2pt]Prime-power tests on CPU};
\draw[proofedge] (a) -- (c);
\draw[proofedge] (b) -- (c);
\finishmap{The two checks of the finite table are independent of the asymptotic proofs.}{fig:mapscensus}

\clearpage
\subsection{Guide to the proofs and notation}\label{sec:guide}
The tables below identify the quantities shared by several sections
and record where a proof uses an earlier argument with changed
parameters. A result in parentheses in the right column indicates
reuse of part of its proof. In particular, the bound for the critical
rank does not assume the high-rank premise of \cref{prop:tail}.

\begin{table}[htbp]
\centering\small
\caption{Notation for the varying tuple. All probabilities here are
relative to primes in $(x,2x]$.}\label{tab:notation}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{33mm}p{112mm}@{}}
\toprule
Symbol & Meaning \\
\midrule
$L,\ell,N_x$ & $\log x$, $\log\log x$ and the number of sampled primes \\
$\Px,\Ex$ & Uniform probability and expectation on these primes \\
$N(X)$ & Count of failures at the Brown--Zassenhaus length up to $X$ \\
$\kappa(p),J_p$ & First successful length and index for the prescribed tuple \\
$K_d,n_d$ & Radical field at level $d$ and its absolute degree \\
$s_q$ & Rank of the generators modulo rational $q$th powers \\
$D_x,R(x,r)$ & Predetermined modulus and exceptional bound in \cref{thm:main} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering\small
\caption{Internal inputs to the principal proofs. External estimates are
cited at the point of application.}\label{tab:inputs}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{56mm}>{\raggedright\arraybackslash}p{89mm}@{}}
\toprule
Conclusion & Main inputs and intermediate arguments \\
\midrule
\Cref{prop:small} & \Cref{lem:split,lem:trunc}, \eqref{eq:tz} and real-zero descent \\
\Cref{prop:medium,prop:tail} & \Cref{lem:split,lem:rank}, \eqref{eq:tzab}, then \cref{lem:moment} \\
\Cref{thm:main} & \Cref{lem:split,lem:rank,prop:small,prop:tail} \\
\Cref{cor:local,cor:bz} & \Cref{thm:main,prop:small}, \eqref{eq:qrank}. See also \cref{sec:direct} \\
\Cref{thm:limit} & \Cref{thm:main,cor:local,lem:split,prop:small} \\
\Cref{thm:defect,thm:fixed} & \Cref{lem:rank}, \eqref{eq:pair} and a valuation minor \\
\Cref{prop:grh} & \Cref{lem:split,lem:rank} and a fixed first generator \\
\Cref{lem:ind} & \Cref{lem:split,lem:trunc,prop:small} and \eqref{eq:tzab} \\
\Cref{thm:critical} & \Cref{lem:rank,prop:small,lem:ind,lem:moment}, (\cref{prop:medium}) \\
\Cref{thm:shortinitial} & \Cref{lem:split,lem:rank,lem:moment}, \eqref{eq:manycond} and \eqref{eq:shortconductors} \\
\Cref{thm:oddpatterns} & \Cref{lem:split,lem:rank} and \eqref{eq:manycond} \\
\Cref{thm:criticalclass} & \Cref{thm:critical,lem:ind,prop:small}, (\cref{thm:limit}) \\
\Cref{lem:varyBV} & \eqref{eq:qrank}, \eqref{eq:manycond}, (\cref{lem:ind,prop:small}) \\
\Cref{thm:allshort} & \Cref{lem:split,thm:shortinitial,lem:varyBV} \\
\Cref{prop:Iwidth,prop:Iexceptions} & \eqref{eq:qrank}, \eqref{eq:Ifsw} and, for several radicals, \eqref{eq:manycond} \\
\Cref{thm:Iwidth,cor:Iwidth} & \eqref{eq:Iupper}, \cref{lem:moment,prop:small}, (\cref{thm:shortinitial,thm:critical}) \\
\Cref{thm:Iplus,cor:Iplusex} & \Cref{lem:split,lem:rank,lem:moment} and \eqref{eq:Ifsw} \\
\Cref{lem:sharpsmooth} & (\Cref{prop:medium}), \eqref{eq:Imellin} and \eqref{eq:Ilocalzeros} \\
\Cref{thm:Isharp} & \Cref{lem:sharpsmooth,lem:moment}, (\cref{thm:Iplus,cor:Iplusex}) \\
\bottomrule
\end{tabular}
\end{table}
\clearpage

\section{Radicals, degrees and discriminants}\label{sec:radicals}

For an integer $d\ge1$ put $F_d=\QQ(\zeta_d)$ and denote by
$\boldsymbol\mu_d$ the group of $d$th roots of unity. For a prime $q$
write $v_q$ for the additive valuation of $\QQ^\times$ with $v_q(q)=1$.
For a number field $E$ let $\mathcal O_E$ be the ring of integers,
$\Delta_E$ the absolute value of its discriminant and
$\operatorname{rd}(E)=\Delta_E^{1/[E:\QQ]}$ its root discriminant.
We use $\Nm_{E/\QQ}$ for the norm on elements and for the absolute
norm on ideals. For a nonzero integral ideal $\mathfrak a$ the latter
is $|\mathcal O_E/\mathfrak a|$. For a finite extension $E'/E$ write
$\mathfrak d_{E'/E}$ for its relative discriminant ideal in $\mathcal O_E$.

For a Galois extension $E/F$, write $\Gal(E/F)$ for the group
of automorphisms of $E$ fixing $F$ pointwise. At an unramified
prime we use arithmetic Frobenius, which acts on the residue field
by raising to the norm of the prime below. The inertia subgroup
consists of the automorphisms above that prime acting trivially on
the residue field. A prime splits completely if it is unramified
and all its residue degrees are one.

\begin{lemma}[Splitting and composita]\label{lem:split}
If $p\nmid d\prod_i a_i$, then $p$ is unramified in $K_d$ and
\[
 d\mid J_p\quad\Longleftrightarrow\quad
 p\text{ splits completely in }K_d.
\]
For positive integers $u,v$, one has
$K_{\lcm(u,v)}=K_uK_v$.
\end{lemma}
\begin{proof}
The field $K_d$ is the common splitting field of $X^d-1$ and the $X^d-a_i$.
For $a\in\{1,a_1,\ldots,a_r\}$, the derivative $dX^{d-1}$ has no
common zero with $X^d-a$ modulo $p$. Within each root set, distinct
roots thus have distinct reductions at a prime over $p$. Every inertia
element fixes the reductions and hence the roots, proving that inertia
is trivial. Frobenius acts on the reductions by the $p$th power map.
It fixes every root precisely when all these polynomials split over
$\FF_p$. The first polynomial splits if and only if $d\mid p-1$.
Under this condition one root of $X^d-a_i$ in $\FF_p$ gives all
the others by multiplication by the $d$th roots of unity.

Choose a generator $g$ of $\FF_p^\times$ and write $a_i=g^{b_i}$
modulo $p$. In the additive group of exponents modulo $p-1$, the
subgroup generated by the $b_i$ consists of all multiples of
$\gcd(p-1,b_1,\ldots,b_r)$. This gcd therefore equals $J_p$.
When $d\mid p-1$, the congruence $dz\equiv b_i\bmod (p-1)$ is
soluble exactly when $d\mid b_i$. This proves the first equivalence.

Set $h=\lcm(u,v)$. Raising the $h$th roots to integer powers gives
$K_uK_v\subseteq K_h$. Since $h/u$ and $h/v$ are coprime, take integers
$b,c$ such that $b(h/u)+c(h/v)=1$. Then
$(a_i^{1/u})^b(a_i^{1/v})^c=a_i^{1/h}$. The two cyclotomic fields
generate $F_h$ by the same identity. This proves the reverse inclusion.
\end{proof}

\begin{lemma}[Size of the radical group]\label{lem:rank}
Write $m_d$ for the cardinality of the image of $\Gamma$ in
$\QQ^\times/(\QQ^\times)^d$, and $\omega(d)$ for the number of
distinct prime divisors of $d$. Then
\begin{align}
 [K_d:F_d]&\ge m_d/d^{\omega(d)},\label{eq:rad}\\
 n_q&=(q-1)q^{s_q}\quad(q\text{ prime}),\label{eq:qrank}\\
 r&\le m_d+\pi(L^{A/d}).\label{eq:height}
\end{align}
In particular, for $r\ge 2\pi(L)$ and $A\le d\le\ell$, one has
$n_d>\ell^4$ once $x$ is sufficiently large in terms of $A$.
\end{lemma}
\begin{proof}
Let $B_d$ denote the image of $\Gamma$ in $F_d^\times/(F_d^\times)^d$.
For $b\in\Gamma$, writing $b$ as a product of integral powers of
the $a_i$ gives $b^{1/d}\in K_d$. The pairing
\[
 \Gal(K_d/F_d)\times B_d\longrightarrow\boldsymbol\mu_d,\qquad
 (\sigma,[b])\longmapsto\sigma(b^{1/d})/b^{1/d}
\]
is independent of the representative and root, since either change
multiplies the chosen radical by an element of $F_d^\times$. It is
multiplicative in $[b]$ and also in $\sigma$ because the Galois
group fixes $\boldsymbol\mu_d$ pointwise.
An automorphism in its left kernel fixes every generating radical.
An element in its right kernel has a $d$th root fixed by the whole
Galois group. Both kernels are therefore trivial. The Galois group
embeds into a product of copies of $\boldsymbol\mu_d$ by recording the action on
the generating radicals. Both groups are finite abelian of exponent
dividing $d$. A cyclic group of order $h\mid d$ admits exactly $h$
homomorphisms into $\boldsymbol\mu_d$. Decomposing into cyclic factors
shows that each group has the same size as its dual. Each injects
into the other's dual, which proves $[K_d:F_d]=|B_d|$.

Consider the surjection from the rational image of size $m_d$ onto
$B_d$. A kernel class has a positive representative $b=c^d$ for
some $c\in F_d^\times$. At a rational prime $q\nmid d$, the field
$F_d$ is unramified. For any normalized valuation $v_{\mathfrak q}$
above $q$ this gives $v_q(b)=v_{\mathfrak q}(b)=d\,v_{\mathfrak q}(c)$.
Positive rational classes modulo $d$th powers are determined by
their prime valuations modulo $d$. Only the $\omega(d)$ primes
dividing $d$ may contribute, so the kernel has size at most
$d^{\omega(d)}$, proving
\eqref{eq:rad}. For prime $q$ the kernel is trivial by the norm map.
If $b=c^q$ in $F_q$, then $b^{q-1}=\Nm_{F_q/\QQ}(c)^q$.
Hence $b=(b/\Nm_{F_q/\QQ}(c))^q$ in $\QQ$. Since $m_q=q^{s_q}$
and $[F_q:\QQ]=q-1$, this proves \eqref{eq:qrank}, also for $q=2$.

For \eqref{eq:height} write $a_i=b_ic_i^d$ with $b_i,c_i$ positive
integers, choosing each $v_q(b_i)$ as the least nonnegative residue
of $v_q(a_i)$ modulo $d$. These residues determine $b_i$ uniquely,
so at most $m_d$ different $b_i$ occur. Every prime factor of $c_i$
is at most $c_i\le a_i^{1/d}\le L^{A/d}$. All the $a_i$ lie in the
group generated by these primes and the $b_i$. Its rank is at most
$m_d+\pi(L^{A/d})$, and is at least $r$ by independence.

If $r\ge2\pi(L)$ and $A\le d\le\ell$, then $L^{A/d}\le L$ gives
$m_d\ge r-\pi(L)\ge\pi(L)$. From $2^{\omega(d)}\le d$ we have
$d^{\omega(d)}\le\exp((\log\ell)^2/\log 2)$, while
$\pi(L)\sim e^\ell/\ell$. By \eqref{eq:rad},
\[
 \log n_d\ge\ell-\log\ell-\frac{(\log\ell)^2}{\log 2}+o(1)
                >4\log\ell
\]
for all sufficiently large $x$.
\end{proof}

\begin{lemma}[Retaining a bounded number of radicals]\label{lem:trunc}
For $d\ge2$ and $B\ge2$ there is a Galois field $E$ over $\QQ$
contained in $K_d$, obtained from $F_d$ by adjoining at most
$\lceil\log B/\log 2\rceil$ of the radicals, such that, with $n=[E:\QQ]$,
\begin{equation}\label{eq:trunc}
 \min(n_d,B)\le n\le d B,\qquad
 \log\operatorname{rd}(E)\le
 \log d+\left\lceil\frac{\log B}{\log 2}\right\rceil
                       d(\log d+A\ell).
\end{equation}
\end{lemma}
\begin{proof}
Begin with $F_d$ and adjoin a radical that increases the degree until
the absolute degree reaches $B$ or there are no further increases.
Each step multiplies the degree by an integer between $2$ and $d$.
After $j$ steps the degree is at least $2^j$, so at most
$\lceil\log B/\log2\rceil$ steps are needed. If a last step occurs,
its starting degree is less than $B$, so its final degree is less
than $dB$. With no steps the degree is $\varphi(d)\le d$. If the
final degree is below $B$, every radical is already present and
$E=K_d$. Each intermediate field contains $\zeta_d$ and hence all
conjugates of every selected radical, so is Galois over $\QQ$.

The cyclotomic discriminant formula gives
$\operatorname{rd}(F_d)=d\prod_{q\mid d,\ q\ {\rm prime}}q^{-1/(q-1)}
\le d$. If $E'=E_0(a^{1/d})$ is a step,
the monic minimal polynomial over $E_0$ is a factor of $X^d-a$ in
$\mathcal O_{E_0}[X]$. The discriminant of this factor divides the
discriminant of the full polynomial by the product formula for
discriminants, and the relative discriminant of $E'/E_0$ divides
the discriminant of the order generated by $a^{1/d}$. Hence
\[
 \Nm_{E_0/\QQ}(\mathfrak d_{E'/E_0})
   \le (d^d a^{d-1})^{[E_0:\QQ]}.
\]
Indeed the product of the derivatives $dX^{d-1}$ over the roots
of $X^d-a$ has absolute value $d^d a^{d-1}$. By the tower formula
$\Delta_{E'}=\Delta_{E_0}^{[E':E_0]}\Nm_{E_0/\QQ}\mathfrak d_{E'/E_0}$,
\begin{align*}
 \log\operatorname{rd}(E')-\log\operatorname{rd}(E_0)
 &=\frac{\log\Nm_{E_0/\QQ}\mathfrak d_{E'/E_0}}{[E':\QQ]}\\
 &\le\frac{d\log d+(d-1)\log a}{[E':E_0]}\\
 &\le d(\log d+A\ell).
\end{align*}
Summing over the steps gives \eqref{eq:trunc}.
\end{proof}

\section{Two uniform splitting estimates}\label{sec:analytic}

For a finite Galois extension $E/\QQ$ of degree $n$, write
$\zeta_E(s)$ for its Dedekind zeta function, defined initially by
$\sum_{\mathfrak a\ne0}(\Nm\mathfrak a)^{-s}$ over integral ideals
for $\Re s>1$. Write $\zeta(s)=\zeta_{\QQ}(s)$ for the Riemann
zeta function. We reserve $\zeta_d$ with a positive integer
subscript and no argument for a root of unity. Let
$\pi_1(y,E)$ count unramified rational primes up to $y$ that
split completely in $E$. Write $\Li(y)=\int_2^y dt/\log t$ for $y\ge2$.
We specialize the effective Chebotarev theorem of Thorner and
Zaman~\cite[Theorems~1.1 and~1.4]{TZ} to the identity class.
The constants $c,C>0$ below are absolute.

Let $\epsilon_E=1$ if the real exceptional zero $\beta_E$ of
$\zeta_E$ in the theorem occurs, and $\epsilon_E=0$ otherwise.
In the second case omit the term containing $\beta_E$. In the
first case the exceptional character has value one at the identity,
which explains the sign in the numerator below. If $E\ne\QQ$ and
$y\ge(\Delta_E n^n)^C$, the first specialization gives
\begin{equation}\label{eq:tz}
 \pi_1(y,E)=\frac{\Li(y)-\epsilon_E\Li(y^{\beta_E})}{n}
 \left(1+O\left(
 e^{-c\log y/\log(\Delta_E n^n)}
       +e^{-c\sqrt{(\log y)/n}}\right)\right).
\end{equation}
We take $C$ large enough that $y^{\beta_E}\ge2$ whenever the
exceptional term occurs. The numerator then belongs to $[0,\Li(y)]$.

For the second specialization take an abelian subgroup $H$ of
$\Gal(E/\QQ)$. Let $F=E^H$, $f=[F:\QQ]$ and let $\widehat H$
denote the character group of $H$. Each $\chi\in\widehat H$
corresponds by class field theory to a Hecke character of $F$.
Denote its finite conductor ideal by $\mathfrak f_\chi$ and put
\[
 \mathcal Q=\mathcal Q_{E/F}
       =\max_{\chi\in\widehat H}\Nm_{F/\QQ}\mathfrak f_\chi.
\]
The identity lies in $H$. In this application the possible real
zero is the exceptional zero for the character family of $E/F$
in \cite[Theorem~1.4]{TZ}. Its character still takes the value one
at the identity. In the error and threshold of \eqref{eq:tz} this
version permits replacing
$\Delta_E n^n$ by $\Delta_F\mathcal Q f^f$ and the degree $n$ in
the square root by $f$. The denominator of the main term remains
$n$ since we count rational primes splitting completely in $E$.
Both exponentials are at most one, so for sufficiently large $y$
\begin{equation}\label{eq:tzab}
 \pi_1(y,E)\ll\frac{\Li(y)}{n}
 \qquad\text{if}\qquad y\ge(\Delta_F\mathcal Q f^f)^C.
\end{equation}
We only use an upper bound here. In particular we need no estimate
on the distance of an exceptional zero from one for \eqref{eq:tzab}.

\subsection{Small and fixed levels}
We first obtain an upper bound over all small levels. An asymptotic
at a fixed level also requires a bound on the exceptional term
uniform in the tuple.

\begin{proposition}\label{prop:small}
Uniformly over tuples satisfying \eqref{eq:tuple}, one has
\begin{align}
 \Px(d\mid J_p)&\ll_A n_d^{-1}+\ell^{-4}
               &&(1\le d\le\ell),\label{eq:small}\\
 \Px(d\mid J_p)&= n_d^{-1}+o_{A,d}(1)
               &&(d\text{ fixed}).\label{eq:fixed}
\end{align}
The second assertion allows $K_d$ to vary with $x$.
\end{proposition}

\begin{proof}
For $d=1$ both claims follow from $n_1=1$. Suppose $2\le d\le\ell$.
Apply \cref{lem:trunc} with $B=\ell^4$. The selected field $E$ has
degree $n\le\ell^5$, and
\begin{align*}
 \log\operatorname{rd}(E)
 &\le\log\ell+\lceil4\log\ell/\log 2\rceil
                 \ell(\log\ell+A\ell)\ll_A\ell^2\log\ell,\\
 \log(\Delta_E n^n)&=n(\log\operatorname{rd}(E)+\log n)
   \ll_A\ell^7\log\ell=o(L).
\end{align*}
Thus \eqref{eq:tz} applies at $2x$ if $E\ne\QQ$. When $E=\QQ$
use the prime number theorem. In either case $p>x>\max(d,L^A)$
for large $x$, so \cref{lem:split} and $E\subseteq K_d$ imply
\[
 \Px(d\mid J_p)\le\frac{\pi_1(2x,E)}{N_x}
 \ll\frac{\Li(2x)}{nN_x}\ll\frac1n
 \le\frac1{n_d}+\ell^{-4}.
\]
Here $N_x\sim x/L$ by the prime number theorem and
$n\ge\min(n_d,\ell^4)$.

For \eqref{eq:fixed}, first take $B\ge2$ fixed independently of $x$.
For fixed $d$, \eqref{eq:trunc} now gives $n\le dB$ and
$\log\operatorname{rd}(E)\ll_{A,d,B}\ell$, so $\Delta_E\le L^{C_0}$
for some $C_0=C_0(A,d,B)\ge1$. If $E\ne\QQ$ the two exponential
errors in \eqref{eq:tz} tend to zero uniformly. We claim that every
exceptional zero in this estimate satisfies
$1-\beta_E\gg_{A,d,B}L^{-1/2}$.

It suffices to consider $1-\beta_E<L^{-1/3}$. In this range
$\beta_E$ is simple by \cite[Theorem~3.1]{TZ} applied to the
trivial abelian extension $E/E$, since
$L^{-1/3}\log(\Delta_E n^n 3^n)=o(1)$. Heilbronn's theorem for
normal extensions, recalled in \cite[p.~136 and Theorem~3]{Stark},
places it in a quadratic subfield. Indeed,
$\zeta_{\QQ}$ has no zero in $(0,1)$. The discriminant of this
subfield is at most $\Delta_E$ by the discriminant tower formula.
Factoring its zeta function into $\zeta_{\QQ}$ and a quadratic
Dirichlet $L$-function, we see that $\beta_E$ is a zero of this
$L$-function. Its primitive conductor $f_0$ equals the absolute value
of the quadratic discriminant. The classical Siegel bound~\cite{Siegel}
therefore gives
\[
 1-\beta_E\gg_\varepsilon f_0^{-\varepsilon}
 \gg_{A,d,B} L^{-1/2}
 \qquad\left(\varepsilon=\frac{1}{2C_0}\right).
\]
At $y=x,2x$ and $\beta_E\ge1/2$ we now have
\[
 \frac{\Li(y^{\beta_E})}{\Li(y)}
 \ll \frac{y^{\beta_E-1}}{\beta_E}
 \le 2\exp(-(1-\beta_E)\log y)
 \ll_{A,d,B} e^{-c_{A,d,B}\sqrt L}
\]
for some $c_{A,d,B}>0$. Smaller $\beta_E$ would give a ratio at
most $\Li(y^{1/2})/\Li(y)\ll y^{-1/2}$. Subtract \eqref{eq:tz}
at the two endpoints. Since $\Li(2x)-\Li(x)\sim x/L\sim N_x$ and
each $\Li(y)\ll N_x$, this gives
\[
 \frac{\pi_1(2x,E)-\pi_1(x,E)}{N_x}
 =\frac1n+o_{A,d,B}(1).
\]
This conclusion also holds
for $E=\QQ$. If $E=K_d$ this proves the desired estimate at the
given $x$ up to the stated uniform error. Otherwise $n\ge B$, so both
the frequency for $K_d$ and $1/n_d$ belong to the interval from
$0$ to $1/B+o_{A,d,B}(1)$. The upper limit of the absolute error,
taken uniformly in the tuple, is therefore at most $1/B$ for every
fixed $B$. Letting $B$ tend to infinity proves \eqref{eq:fixed}.
Only the latter argument involves an ineffective constant.
\end{proof}

\subsection{Prime levels up to a constant times \texorpdfstring{$L/\ell$}{log x / log log x}}
At a prime level we can keep the cyclotomic part of the extension as the base field. Controlling the conductors of the remaining abelian characters extends the useful range of levels.

\begin{proposition}\label{prop:medium}
There is a constant $c_A>0$ such that, for $r\ge 2\pi(L)$,
\begin{equation}\label{eq:medium}
 \Px(q\mid J_p)\ll \frac{1}{q(q-1)}
 \qquad \left(\ell<q\le U_0:=c_A L/\ell,\ q\text{ prime}\right).
\end{equation}
\end{proposition}

\begin{proof}
Take $x$ large enough that $\ell>A$. If every $a_i$ were a $q$th
power, their positive $q$th roots would be integers bounded by
$L^{A/q}\le L$. A relation among the roots would give a relation
among the $a_i$ on raising to the $q$th power. Yet the roots all
belong to the group generated by the $\pi(L)$ primes up to $L$,
whose rank is less than $r$. Choose $a=a_i$ which is not a $q$th power. Put
$F=\QQ(\zeta_q)$ and $E=F(a^{1/q})$. By the norm and pairing
arguments of \cref{lem:rank}, the extension $E/F$ is cyclic of
degree $q$, and $[E:\QQ]=q(q-1)$. By \cref{lem:split} the event
$q\mid J_p$ implies complete splitting in $K_q$, hence also in $E$.

In \eqref{eq:tzab} choose $H=\Gal(E/F)$. The nontrivial characters of
this cyclic group are powers of any one of them with exponents coprime
to $q$. They have the same kernel on each local unit group, so their
finite conductors coincide. The trivial character has conductor
$\mathcal O_F$. By the abelian conductor-discriminant formula and
the polynomial discriminant bound in the proof of \cref{lem:trunc},
\[
 \mathcal Q^{q-1}=\prod_{\chi\in\widehat H}\Nm_{F/\QQ}\mathfrak f_\chi
       =\Nm_{F/\QQ}\mathfrak d_{E/F}
       \le (q^q a^{q-1})^{q-1}.
\]
Taking $(q-1)$th roots gives $\log\mathcal Q\le q\log q+(q-1)\log a$.
Together with $\Delta_F=q^{q-2}$ and $f=q-1$, this gives
\[
 \log(\Delta_F\mathcal Q f^f)
 \le 3q\log q+q\log a
 \le (3+A)q\ell
\]
when $q\le L$. Choose $0<c_A\le1$ so that $C(3+A)c_A\le 1/2$,
where $C$ is the exponent in \eqref{eq:tzab}. Then
$C\log(\Delta_F\mathcal Q f^f)\le C(3+A)U_0\ell\le L/2$,
so the required threshold is at most $\sqrt x$. Consequently
\[
 \Px(q\mid J_p)\le\frac{\pi_1(2x,E)}{N_x}
 \ll \frac{\Li(2x)}{N_x q(q-1)}\ll \frac{1}{q(q-1)} .
\]
\end{proof}

\section{An index moment and the intervening interval}\label{sec:moment}

The next estimate is the pair-counting argument of Gallagher's larger
sieve \cite{Gallagher} applied to a box of monomials. Retaining all
collisions gives a mean bound for the index with no exponential
constant in the number of generators.

\begin{lemma}\label{lem:moment}
For any $1\le k\le r$, one has
\[
 \Ex J_p\ll_A 1+k\ell\,e^{L/k}.
\]
\end{lemma}
\begin{proof}
Set $b=\lceil x^{1/k}\rceil$ and
$\mathcal M=\{\prod_{i=1}^k a_i^{e_i}:0\le e_i\le b\}$.
By independence these are $M=(b+1)^k\ge x$ distinct integers, each
at most $\exp(Akb\ell)$. Hence the positive integer
\[
 \mathcal D=\prod_{\substack{u,v\in\mathcal M\\u<v}}(v-u)
 \quad\text{satisfies}\quad
 \log\mathcal D\le\tfrac12 M^2 Akb\ell.
\]
For a fixed $p$ let $h_p=|\Gamma_p|=(p-1)/J_p$, and write $\nu_p(z)$
for the number of monomials reducing to $z\in\Gamma_p$. By
Cauchy--Schwarz the number of unordered colliding pairs is
\[
 \sum_{z\in\Gamma_p}\binom{\nu_p(z)}2
 =\tfrac12\left(\sum_{z\in\Gamma_p}\nu_p(z)^2-M\right)
 \ge\frac{M^2}{2h_p}-\frac{M}{2}.
\]
Each such pair contributes at least one factor of $p$ to $\mathcal D$.
Since $h_p^{-1}=J_p/(p-1)\ge J_p/(2x)$, we obtain
\[
 \log\mathcal D\ge\sum_{x<p\le2x}v_p(\mathcal D)\log p
 \ge\sum_{x<p\le2x}\left(\frac{M^2J_p}{4x}-\frac M2\right)\log p.
\]
Use $\log p\ge L$ in the positive term and $\log p\le\log(2x)$ in
the subtracted term. On rearranging we find
\[
 \frac{M^2 L}{4x}\sum_{x<p\le2x}J_p
 \le\log\mathcal D+\frac{M}{2}N_x\log(2x).
\]
Divide by $M^2 L N_x/(4x)$ and insert the upper bound for
$\log\mathcal D$. The result is
\[
 \Ex J_p\le\frac{2xAkb\ell}{L N_x}+\frac{2x\log(2x)}{M L}
 \ll_A k\ell\, e^{L/k}+1,
\]
since $N_x\asymp x/L$, $x/M\le1$ and $b\le2e^{L/k}$.
\end{proof}

\begin{proposition}\label{prop:tail}
For $r\ge 2\pi(L)$,
\[
 \Px(\text{there is a prime }q>\ell\text{ with }q\mid J_p)
   \ll_A R(x,r).
\]
\end{proposition}
\begin{proof}
Take $k=\min(r,\lfloor L\rfloor)$ and
$V_0=L\ell^2 e^{L/k}$. We have $L/k\le(1/2+o(1))\ell$ by the
prime number theorem. In particular $U_0<V_0\le L^2$ for large $x$,
with $U_0$ from \cref{prop:medium}. Markov's inequality and
\cref{lem:moment} give
\[
 \Px(J_p\ge V_0)\ll_A\frac{1+k\ell e^{L/k}}{L\ell^2 e^{L/k}}
        \ll_A \ell^{-1}.
\]
This handles all prime divisors of the index above $V_0$.
For $\ell<q\le U_0$ summing \eqref{eq:medium} costs
$O(\sum_{n>\ell}1/(n(n-1)))=O(1/\ell)$.

For $U_0<q\le V_0$ retain only the necessary condition $p\equiv1\bmod q$.
Write $\pi(y;q,a)$ for the number of primes up to $y$ congruent to
$a\bmod q$. Since $q\le L^2$, we have $\log(2x/q)\ge L/2$
for large $x$. The Brun--Titchmarsh
inequality \cite{MV} gives
\[
 \frac{\pi(2x;q,1)}{N_x}
 \le \frac{4x}{N_x(q-1)\log(2x/q)}\ll \frac1{q-1},
\]
with $N_x\sim x/L$. Replacing $1/(q-1)$ by $1/q$ in the sum
costs $O(\sum_{n>U_0}1/(n(n-1)))=O(1/U_0)$. Mertens' estimate for
the sum of reciprocals of primes and $\log(1+t)\le t$ for $t\ge0$ give
\begin{align*}
 \sum_{\substack{U_0<q\le V_0\\q\ {\rm prime}}}\frac1{q-1}
 &=\log\left(\frac{\log V_0}{\log U_0}\right)+O(1/\log U_0)\\
 &\le\frac{3\log\ell+L/k-\log c_A}{\log U_0}+O(1/\log U_0)
 \ll_A R(x,r).
\end{align*}
Indeed $\log U_0=\ell-\log\ell+\log c_A\sim\ell$ and
$\log V_0-\log U_0=3\log\ell+L/k-\log c_A$.
For $r\le\lfloor L\rfloor$ we have $L/k=L/r$, while otherwise
$L/k\le2$. The union bound over the three ranges proves the result.
\end{proof}

\section{Compression to one modulus}\label{sec:compression}
We now assemble the three ranges. After removing prime factors above the first cutoff, we must also exclude products of small primes whose joint radical field has large degree.

\begin{proof}[Proof of \cref{thm:main}]
If $r<2\pi(L)$, then $R(x,r)\ge L/(2\pi(L)\ell)=1/2+o(1)$.
The low-rank choice $D_x=1$ therefore gives \eqref{eq:main}.
In the rest of the proof suppose $r\ge 2\pi(L)$. Write
$M_A=\lcm\{d\in\ZZ_{\ge1}:d<A\}$. In particular $D_x\mid M_A$.
By \cref{lem:split}, the field $K_{D_x}$ is the compositum of the
fields in the defining set of \eqref{eq:D}. There are at most
$\lceil A\rceil-1$ such fields, and the degree of a compositum is
at most the product of the degrees. This gives
\[
 n_{D_x}\le(\ell^4)^{\lceil A\rceil}.
\]
If $D_x\ge A$, \eqref{eq:rad} and \eqref{eq:height} give instead
\[
 n_{D_x}\ge
 \frac{\pi(L)}{\max_{d\mid M_A}d^{\omega(d)}}\gg_A \frac{L}{\ell}.
\]
These bounds are incompatible for large $x$. This proves $D_x<A$,
including when $A$ itself is an integer.

If $J_p\nmid D_x$, there is a prime $q$ for which $q^{v_q(D_x)+1}$
divides $J_p$. For $q>\ell$ use \cref{prop:tail}. For $q\le\ell$ put
$d=q^{v_q(D_x)+1}$. Either $q\nmid D_x$ and $d=q\le\ell$, or
$q\mid D_x$ and $d\le qD_x<A^2\le\ell$ for large $x$. When
$d<A$, the inequality $n_d>\ell^4$ follows from $d\nmid D_x$ and
\eqref{eq:D}. When $d\ge A$ it follows from \cref{lem:rank}.
By \eqref{eq:small}, the probability of divisibility by this $d$ is
$O_A(\ell^{-4})$. Summation over $q\le\ell$ costs $O_A(\ell^{-3})$,
which establishes \eqref{eq:main}.

For the distribution, suppose $r\ell/L\to\infty$. Then eventually
$r\ge2\pi(L)$ and $R(x,r)\to0$. Put $J'_p=\gcd(J_p,D_x)$ and
write $\mathbf 1_{\mathcal A}$ for the indicator of an event
$\mathcal A$. For every $t\mid D_x$,
M\"obius inversion gives the exact identity
\[
 \mathbf1_{J'_p=t}
   =\sum_{e\mid D_x/t}\mu(e)\,\mathbf1_{te\mid J_p}.
\]
Indeed, if $t\mid J'_p$ the sum is over divisors of $J'_p/t$,
and otherwise it vanishes. Now $te<A$, so \eqref{eq:fixed}
can be used uniformly over the finitely many possible levels.
The probability that $J_p\ne J'_p$ is bounded by \eqref{eq:main},
proving \eqref{eq:distribution}.

To see directly that the main terms are a probability law, choose an
element $\sigma$ uniformly from $\Gal(K_{D_x}/\QQ)$, write
$\Pr$ for probability on this finite group and let
$T(\sigma)$ be the least common multiple of the divisors $d\mid D_x$
for which $\sigma$ fixes $K_d$ pointwise. By \cref{lem:split} it
also fixes $K_{T(\sigma)}$. For $d\mid D_x$, the event $d\mid T(\sigma)$
is equivalent to $\sigma$ fixing $K_d$. Its probability is
\[
 \frac{|\Gal(K_{D_x}/K_d)|}{|\Gal(K_{D_x}/\QQ)|}
   =\frac{[K_{D_x}:K_d]}{[K_{D_x}:\QQ]}=\frac1{n_d}.
\]
The same inversion gives exactly the main terms in
\eqref{eq:distribution}. For uniformity, put
\[
 \eta_A(x)=\max_{1\le d<A}\ \sup_{(a_1,\ldots,a_r)}
              |\Px(d\mid J_p)-1/n_d|,
\]
where the supremum ranges over every allowed rank and every
independent tuple in \eqref{eq:tuple}. By \eqref{eq:fixed},
$\eta_A(x)\to0$. For any set $S$ of positive
integers, replacing $J_p$ by $J'_p$ costs at most
$\Px(J_p\nmid D_x)$. In the resulting sum over $t\in S$ dividing
$D_x$, each inversion contains fewer than $A$ terms and there are
fewer than $A$ possible values of $t$. Thus
\[
 |\Px(J_p\in S)-\Pr(T(\sigma)\in S)|
 \le \Px(J_p\nmid D_x)+A^2\eta_A(x).
\]
For two laws the supremum over sets $S$ is half the sum of
the absolute differences of their masses. Indeed these differences
sum to zero, and the set of positive differences attains the
supremum. This proves the total variation assertion.
Finally, for each
$d<A$ with $d\nmid D_x$ one has $1/n_d<\ell^{-4}$. The terms added
in passing from \eqref{eq:distribution} to \eqref{eq:short} thus
total $O_A(\ell^{-4})$. If $t\nmid D_x$, every term of
\eqref{eq:short} has this property and \eqref{eq:main} bounds its
left side.
\end{proof}

\begin{remark}[Uniformity]\label{rem:uniform}
For fixed $A$ the total variation distance in \cref{thm:main}
is $O_A(R(x,r)+\eta_A(x))$, with $\eta_A$ independent of the tuple.
The estimate of $\eta_A$ uses Siegel's theorem. The concentration
bound and the upper bound for failure of generation use only the
one-sided estimates.
\end{remark}

\begin{proof}[Proof of \cref{cor:local}]
If $J_p>1$ and $J_p\mid D_x$, some prime $q<A$ divides $J_p$.
By \eqref{eq:main}, \eqref{eq:small} and \eqref{eq:qrank},
\begin{align*}
 \Px(J_p>1)
 &\le\Px(J_p\nmid D_x)+\sum_{q<A,\ q\ {\rm prime}}\Px(q\mid J_p)\\
 &\ll_A R(x,r)+\ell^{-4}
      +\sum_{q<A,\ q\ {\rm prime}}\frac1{(q-1)q^{s_q}}.
\end{align*}
The term $\ell^{-4}$ is absorbed by $R(x,r)$. For each
fixed such prime \eqref{eq:fixed} gives the reverse obstruction
\[
 \Px(J_p>1)\ge\Px(q\mid J_p)
      =\frac{1}{(q-1)q^{s_q}}+o_A(1).
\]
If a rank stays bounded along a subsequence this lower bound stays
positive there. Conversely, divergence of all listed ranks forces
the upper bound in \eqref{eq:local} to tend to zero when $r\ell/L\to\infty$.
\end{proof}

\begin{proof}[Proof of \cref{cor:bz}]
Take $A=2$ and $r=\lfloor\log x\rfloor$. By the prime number theorem,
$p_r\sim r\log r$, so all the first $r$ primes lie in $[2,L^2]$ for
large $x$. Their independence follows from unique factorization.
If they generate modulo $p\in(x,2x]$, then
$\kappa(p)\le r\le\lfloor\log p\rfloor$. There is no prime $q<2$,
so the local sum in \eqref{eq:local} is empty. Since $L/r\le2$,
the exceptional proportion is $O((\log\ell)/\ell)$.

To sum this estimate up to $X$, use consecutive disjoint intervals
$(X/2^{j+1},X/2^j]$ down to the first one whose lower endpoint falls
below $\sqrt X$. On these intervals $\log x\asymp\log X$ and
$\log\log x=\log\log X+O(1)$ uniformly. Summing $N_x$ gives at most
$\pi(X)$ and the omitted primes contribute at most $\pi(\sqrt X)$.
Since $\pi(\sqrt X)/\pi(X)\ll X^{-1/2}$, the omitted interval
contributes less than the error in \eqref{eq:bz}.

For general $w$, set $w_*(x)=\inf_{u\ge x}w(u)$ and take
$r=\lfloor\min(L,w_*(x)L/\ell)\rfloor$ on $(x,2x]$.
The infimum satisfies $w_*(x)\to\infty$ even when $w$ is not
monotone. Thus
\[
 \frac{r\ell}L=\min(\ell,w_*(x))+O(\ell/L)\to\infty.
\]
The height bound holds since $r\le\lfloor L\rfloor$. As
$\log u/\log\log u$ is eventually increasing, $w_*(x)\le w(p)$
implies $r\le\lfloor w(p)\log p/\log\log p\rfloor$. The same argument
gives an $o(1)$ exceptional proportion and the preceding summation
applies by uniform smallness on $x\ge\sqrt X/2$.
\end{proof}

\subsection{A prime-level proof for the initial segment}\label{sec:direct}
The density assertion has a shorter route that avoids inversion at
composite levels. Use the two choices of $r$ in the preceding proof.
Both give $r\le L$, $r\ell/L\to\infty$ and hence $r\ge2\pi(L)$
eventually. The height condition holds with $A=2$. For every prime
$q$, the valuation of a product $\prod_{i\le r}p_i^{e_i}$ at $p_j$
is $e_j$. A rational $q$th power has every valuation divisible by $q$,
so $s_q=r$. By \eqref{eq:qrank},
$n_q=(q-1)q^r\ge 2^r>\ell^4$ for all sufficiently large $x$.

For each prime $q\le\ell$, apply \cref{lem:trunc} with $d=q$
and $B=\ell^4$. The retained field $E$ has degree $n$ satisfying
$\ell^4\le n\le\ell^5$ and
$\log\operatorname{rd}(E)\ll\ell^2\log\ell$. In particular
\[
 \log(\Delta_E n^n)=n\big(\log\operatorname{rd}(E)+\log n\big)
 \ll\ell^7\log\ell=o(L).
\]
If $q\mid J_p$, then $p$ splits completely in $E$ by
\cref{lem:split}. In \eqref{eq:tz} the possible real zero only
decreases the main term. Thus
\[
 \Px(q\mid J_p)\le\pi_1(2x,E)/N_x\ll 1/n\le\ell^{-4}.
\]
Summation over at most $\ell$ primes costs $O(\ell^{-3})$.
For $q>\ell$ use \cref{prop:tail}. Since $J_p>1$ has a prime
divisor, the combined bound is $O(R(x,r))$. The interval summation
in the proof of \cref{cor:bz} now gives both conclusions. In
particular, this argument uses neither a lower estimate for
splitting nor a numerical census.

\section{All possible limiting distributions}\label{sec:limits}

Fix a positive integer $D$ and a finite tuple $\mathbf b$ of
multiplicatively independent integers greater than one. At every prime
$p$ dividing none of its entries define
\[
  J_p(\mathbf b)=[\FF_p^\times:\langle b\bmod p:b\in\mathbf b\rangle],
  \qquad K_d(\mathbf b)=\QQ(\zeta_d,b^{1/d}:b\in\mathbf b)
  \quad(d\ge1).
\]
For the empty tuple the subgroup is $\{1\}$, so
$J_p(\varnothing)=p-1$ and $K_d(\varnothing)=\QQ(\zeta_d)$.
Write $\nu_{\mathbf b,D}$ for the limiting law of
$\gcd(J_p(\mathbf b),D)$ over $x<p\le2x$ as $x\to\infty$.
We write $\nu_{\mathbf b,D}(t)$ for its mass at an integer $t$.

To justify existence, fix $d\mid D$. By \cref{lem:split}, the
event $d\mid\gcd(J_p(\mathbf b),D)$ agrees with complete splitting
in $K_d(\mathbf b)$ outside finitely many primes. Chebotarev for
this fixed field, applied at $2x$ and $x$ and divided after
subtraction by $N_x$, gives
\begin{equation}\label{eq:coredegree}
 \nu_{\mathbf b,D}(\{j:d\mid j\})
   =[K_d(\mathbf b):\QQ]^{-1}.
\end{equation}
For each $t\mid D$, the identity
$\sum_{e\mid h}\mu(e)=\mathbf1_{h=1}$ gives the limiting mass
\[
 \nu_{\mathbf b,D}(t)=
    \sum_{e\mid D/t}\frac{\mu(e)}{[K_{te}(\mathbf b):\QQ]} .
\]
Indeed, in the sum of indicators of $te\mid J_p(\mathbf b)$
weighted by $\mu(e)$, the contributing $e$ are precisely the
divisors of $\gcd(J_p(\mathbf b),D)/t$ if $t\mid J_p(\mathbf b)$,
and the sum is empty otherwise. This is a finite inversion. In
particular, the mass at $D$ is $1/[K_D(\mathbf b):\QQ]>0$,
so $D$ is the maximum of the support.

\begin{theorem}[Classification and realization]\label{thm:limit}
Fix $A>1$ and consider all independent tuples satisfying \eqref{eq:tuple}
with $r\ell/L\to\infty$. The collection of all subsequential limiting
laws of $J_p$ is exactly
\[
  \big\{\nu_{\mathbf b,D}:\ 1\le D<A,\ D\in\ZZ,\
      \mathbf b\text{ a fixed tuple as above}\big\}.
\]
Every such law is realized as a full limit. This collection is at
most countable, and every mass in every limiting law is rational.
\end{theorem}

\begin{proof}
\emph{Extraction of the bounded degrees.}
Take a sequence of values of $x$ tending to infinity along which
the distributions converge coordinatewise. By \cref{thm:main},
$\Px(J_p\ge A)\ll_A R(x,r)=o(1)$. The remaining set of positive
integers is finite, so its limiting masses sum to one. The sum of
the absolute errors on that set tends to zero, and the contribution
from its complement is $o(1)$. Thus convergence is also in total
variation.

For each integer $1\le d<A$, pass to a further subsequence on
which $n_d$ is either constant or tends to infinity. Indeed, a
bounded infinite subsequence of integers contains a constant
infinite subsequence. In the absence of a bounded infinite
subsequence there are only finitely many terms below any prescribed
bound. Only finitely many extractions are needed.

Let $\mathcal S$ be the set of these levels with constant degree.
It contains $1$. Put $D=\lcm\mathcal S$. By \cref{lem:split},
$K_D$ is the compositum of the $K_d$ for $d\in\mathcal S$,
so $n_D\le\prod_{d\in\mathcal S}n_d$ is bounded. If $D\ge A$,
\eqref{eq:rad} and \eqref{eq:height} would give
\[
 n_D\ge \frac{r-\pi(L^{A/D})}{D^{\omega(D)}}
     \ge\frac{r-\pi(L)}{D^{\omega(D)}}\longrightarrow\infty,
\]
since $D$ is fixed and $\pi(L)\sim L/\ell=o(r)$. Hence $D<A$.
Every $d\mid D$ has bounded degree by $K_d\subseteq K_D$.
It belongs to the extracted range and therefore has constant degree.
We have proved that $\mathcal S$ is exactly the set of divisors of $D$.

\emph{Identification of the law.}
For $1\le t<A$ with $t\nmid D$, \cref{prop:small} gives
$\Px(J_p=t)\le\Px(t\mid J_p)=1/n_t+o(1)=o(1)$.
This leaves limiting mass only on the divisors of $D$.
Choose for $\mathbf b$ the entire tuple at one point of the
final subsequence and keep it fixed from now on. For each $d\mid D$
its degree $[K_d(\mathbf b):\QQ]$ equals the constant value of $n_d$.
Hence \eqref{eq:fixed} gives the same divisibility probabilities
as \eqref{eq:coredegree}. Finite inversion determines the limiting
mass at every divisor of $D$ and proves necessity. Only the degrees
had to stabilize in this argument.

\emph{Realization.}
Conversely, fix $\mathbf b$ and $1\le D<A$. List in increasing order
the primes $u_j$ that divide none of the entries of $\mathbf b$.
Append $u_j^D$ for $1\le j\le\lfloor L\rfloor$. In any multiplicative
relation the valuation at $u_j$ is $D$ times the exponent of
$u_j^D$, so each such exponent vanishes. Independence of $\mathbf b$
then gives independence of the enlarged tuple. Its length
$r=|\mathbf b|+\lfloor L\rfloor$, where $|\mathbf b|$ denotes the
number of entries, satisfies $r\ell/L\sim\ell\to\infty$.
By the prime number theorem, omitting the fixed finite prime support
of $\mathbf b$ gives $u_{\lfloor L\rfloor}\ll_{\mathbf b} L\ell$.
Consequently $u_{\lfloor L\rfloor}^D/L^A\ll_{\mathbf b,D}
\ell^D/L^{A-D}\to0$, and the fixed entries also satisfy the height
constraint eventually.

The tuple of the $u_j$ themselves satisfies \eqref{eq:tuple} with
height exponent $2$ for all large $x$. In \cref{cor:local}
there are then no primes below the height exponent, and
$R(x,\lfloor L\rfloor)\ll(\log\ell)/\ell$. Except with this
probability the $u_j$ generate $\FF_p^\times$. At any such prime the
$u_j^D$ generate the image of the $D$th power map.
Writing $g$ for a generator of $\FF_p^\times$, the resulting subgroup
after adjoining the fixed entries is
\[
 \langle g^{J_p(\mathbf b)},g^D\rangle
     =\langle g^{\gcd(J_p(\mathbf b),D)}\rangle
\]
by B\'ezout's identity. Since $J_p(\mathbf b)\mid p-1$, this
subgroup has index $\gcd(J_p(\mathbf b),D)$. Thus the two random
indices agree outside a set of probability tending to zero.
This proves convergence to $\nu_{\mathbf b,D}$ for the full family.
There are only countably many finite integer tuples, and the
finite mass formula after \eqref{eq:coredegree} has rational terms.
\end{proof}

\begin{example}[Dependent local events]\label{ex:entangle}
Take $A>10$, $D=10$ and $\mathbf b=(5)$. For
$\zeta_5=\exp(2\pi i/5)$ we have
$1+2(\zeta_5+\zeta_5^{-1})=\sqrt5$. Thus
$K_2(\mathbf b)=\QQ(\sqrt5)\subset K_5(\mathbf b)$, and
$K_{10}(\mathbf b)=K_5(\mathbf b)$ by \cref{lem:split}.
The valuation of $5$ at the prime $5$ is one, so $s_5=1$ and
$[K_5(\mathbf b):\QQ]=4\cdot5=20$ by \eqref{eq:qrank}.
The divisibility probabilities at $2$, $5$ and $10$ are therefore
$1/2$, $1/20$ and $1/20$, respectively. The joint probability is
twice the product of the individual probabilities. Subtracting
the mass at $10$ from the two single-level probabilities gives
\[
 \nu_{(5),10}(2)=\tfrac9{20},\qquad
 \nu_{(5),10}(5)=0,\qquad
 \nu_{(5),10}(10)=\tfrac1{20}.
\]
The remaining mass at $1$ is $1/2$. By \cref{thm:limit} this
distribution occurs as a full limit.
\end{example}

\section{Sharpness and obstructions}\label{sec:examples}
Two examples distinguish the height constraint from independence.
The first attains every allowed modulus. The second maintains a common
quadratic obstruction along an infinite independent sequence.

\subsection{Each allowed integer occurs}\label{sec:sharp}
Fix a positive integer $d<A$, let $r=\lfloor L\rfloor$ and take
$a_i=p_i^d$ for $1\le i\le r$. This is the realization in
\cref{thm:limit} for the empty tuple and $D=d$. Indeed
$p_r^d\ll_d(L\ell)^d=o(L^A)$, and independence follows from
unique factorization. As in the preceding proof, \cref{cor:local}
at height exponent $2$ applied to $p_1,\ldots,p_r$ gives at most
$O(N_x(\log\ell)/\ell)$ primes of $(x,2x]$ where they fail to
generate. At every other prime the subgroup after taking powers
is $(\FF_p^\times)^d$, so $J_p=\gcd(p-1,d)$.
The prime number theorem in fixed arithmetic progressions then gives,
for every $t\mid d$,
\[
 \lim_{x\to\infty}\Px(J_p=t)=
 \frac{\#\{b\in(\ZZ/d\ZZ)^\times:\gcd(b-1,d)=t\}}{\varphi(d)}.
\]
For $d=1$ this is the point mass at $1$. For $d>1$ the choice
$t=d$ selects exactly $b\equiv1\bmod d$ and gives probability
$1/\varphi(d)>0$. Thus every particular positive integer below $A$
must be allowed in a uniform statement. If $A$ is itself an integer,
then at $d=A$ we have $p_r^A/L^A\sim\ell^A\to\infty$ and the
construction violates the height condition.

\subsection{A polynomially growing sequence with a persistent defect}\label{sec:persistent}
Let $u_i=p_{i+1}$, the $i$th odd prime, and put
\begin{equation}\label{eq:example}
 a_i=2u_i^2.
\end{equation}
This sequence is strictly increasing and has $a_i\ll i^2\log^2(2i)$.
In any multiplicative relation the valuation at $u_i$ is twice the
exponent of $a_i$, so all exponents vanish. Each term has $2$-adic
valuation one, which excludes perfect powers. All terms represent
the same nontrivial square class $2$.

Fix $r$ and let $p$ be an odd prime dividing none of $a_1,\ldots,a_r$.
The supplementary law of quadratic reciprocity gives
\[
 \left(\frac{a_i}{p}\right)=\left(\frac{2}{p}\right)
   =(-1)^{(p^2-1)/8}\qquad(1\le i\le r),
\]
where the parentheses denote Legendre symbols. For
$p\equiv\pm1\bmod8$ all the generators lie in the subgroup of
squares, which has index two. These two classes out of the four
reduced classes modulo $8$ have combined relative density $1/2$.
Removing finitely many primes leaves that density unchanged.
Thus for every fixed $r$ the upper relative density of generation
is at most $1/2$. This contradicts the extension suggested after
\cite[Corollary~4.4]{P97}, which would force the densities to tend
to one. The prime sequence in that corollary has full rank modulo
squares. Cangelmi and Pappalardi \cite[Eq.~(15)]{CP} already discuss
arbitrarily small density constants at a given rank for groups
contained in rational power subgroups. Here a single sequence of
non-powers has a persistent obstruction as the rank grows.

For the varying-tuple problem take $A=3$ and $r=\lfloor L\rfloor$.
The height condition holds since $2u_r^2\ll L^2\ell^2=o(L^3)$.
The degree at level two is $n_2=2$ because $K_2=\QQ(\sqrt2)$,
so \eqref{eq:D} gives $D_x=2$ for all large $x$. By \cref{thm:main},
$\Px(J_p\nmid2)\ll(\log\ell)/\ell$. For $x$ sufficiently large
all primes in $(x,2x]$ are of good reduction. The divisibility event
$2\mid J_p$ is exactly $p\equiv\pm1\bmod8$ by the square-class
calculation. The prime number theorem with the classical error for
fixed modulus $8$ gives $\Px(2\mid J_p)=1/2+O(1/L)$. Both
$\Px(2\mid J_p)-\Px(J_p=2)$ and
$\Px(2\nmid J_p)-\Px(J_p=1)$ lie between $0$ and $\Px(J_p\nmid2)$.
Consequently
\[
 \Px(J_p=2)=\tfrac12+O((\log\ell)/\ell),\qquad
 \Px(J_p=1)=\tfrac12+O((\log\ell)/\ell).
\]
More generally, for any admissible tuple with $2<A\le3$ and
$r\ell/L\to\infty$, the probability of $J_p>2$ tends to zero by
\eqref{eq:main}. For $t=2$, the only term of \eqref{eq:short}
is $e=1$, giving $\Px(J_p=2)=1/n_2+o(1)=2^{-s_2}+o(1)$
by \eqref{eq:qrank}.

\section{Fixed initial segments and exponential convergence}\label{sec:fixed}

Let $2\le a_1<a_2<\cdots$ be a fixed sequence of multiplicatively
independent integers. We fix the length $r$ before sending the
prime bound to infinity. Write $K_d(r),n_d(r),s_q(r)$ for the
fields, degrees and ranks of the first $r$ terms. For $z\ge2$ let
$\delta_r(z)$ be the natural relative density of primes avoiding
complete splitting in every $K_q(r)$ for primes $q\le z$.
Chebotarev in the finite compositum gives this density. Indeed, its
Galois group acts on each $K_q(r)$ by restriction, and avoiding the
kernels of these restriction maps defines a conjugacy-stable set.
Ramified primes and prime divisors of the generators contribute only
finitely many exceptions. Define
\begin{equation}\label{eq:defect}
 \delta_r^*=\lim_{z\to\infty}\delta_r(z),\qquad
 b_q(r)=\frac{1}{(q-1)q^{s_q(r)}},\qquad S_r=\sum_{q\ {\rm prime}} b_q(r).
\end{equation}
The limit exists because $\delta_r(z)$ is nonincreasing and
nonnegative. By \eqref{eq:qrank}, $b_q(r)=1/n_q(r)$ is the splitting
probability at $q$. Choose a prime dividing $a_1$ and let $e\ge1$
be its valuation there. For $q\nmid e$, $a_1$ is not a rational
$q$th power, so $s_q(r)\ge1$ and $b_q(r)\le1/(q(q-1))$. This
proves convergence of the series. Generation implies avoidance
at each finite set of levels by \cref{lem:split}, so $\delta_r^*$
bounds the upper relative density of generation from above.

\begin{theorem}[The density defect]\label{thm:defect}
One has, without analytic hypotheses,
\begin{equation}\label{eq:defectbound}
 \frac{S_r}{1+2S_r}\le 1-\delta_r^*\le S_r.
\end{equation}
In particular $\delta_r^*\to1$ if and only if $s_q(r)\to\infty$
for each fixed prime $q$. In that case $1-\delta_r^*\sim S_r$.
Furthermore $1-\delta_r^*=O(2^{-r})$ if and only if
$S_r=O(2^{-r})$.
\end{theorem}

\begin{proof}
\emph{A two-level degree estimate.}
Fix distinct primes $q,v$ and suppress $r$ in the fields, degrees
and local ranks. We claim that
\begin{equation}\label{eq:pair}
 [K_qK_v:\QQ]\ge \tfrac12 n_q n_v.
\end{equation}
Put $F=\QQ(\zeta_{qv})=\QQ(\zeta_q,\zeta_v)$. For $w\in\{q,v\}$,
let $s_w^F$ be the dimension of the image of the subgroup generated
by the $a_i$ in $F^\times/(F^\times)^w$. We determine how much of
$s_w$ can be lost upon passing to $F$.

If $w$ is odd and a positive rational $b$ becomes a $w$th power
in $F$, then the positive real root $b^{1/w}$ belongs to $F$
because $F$ contains all $w$th roots of unity. The subfield
$\QQ(b^{1/w})$ of the abelian extension $F/\QQ$ is Galois and lies
in $\mathbb R$. Every conjugate of $b^{1/w}$ is therefore a real
root of $T^w-b$. This polynomial has only one real root, so the
minimal polynomial is linear and $b^{1/w}\in\QQ$. Thus
$s_w^F=s_w$ for odd $w$.

If $w=2$, then $F$ is the cyclotomic field of the other, odd prime.
Its Galois group is cyclic and has a unique subgroup of index two.
All nontrivial rational square classes that become squares in $F$
must therefore give the same quadratic subfield. Two nonsquares
$b,b'$ with $\QQ(\sqrt b)=\QQ(\sqrt{b'})$ have $b/b'$ a rational
square, as seen by squaring $\sqrt b=\lambda+\tau\sqrt{b'}$ with
$\lambda,\tau\in\QQ$. The irrationality of $\sqrt b$ forces $\tau\ne0$,
then $2\lambda\tau=0$ forces $\lambda=0$. Hence the kernel has dimension at most
one and $s_2^F\ge s_2-1$.

The pairing in the proof of \cref{lem:rank} applies over $F$, which
contains the relevant roots of unity. It gives $[FK_w:F]=w^{s_w^F}$.
The two extensions have coprime degrees. Their compositum over $F$
has degree divisible by both degrees and bounded above by their
product, hence equal to that product. As $F\subset K_qK_v$, we get
\[
 [K_qK_v:\QQ]=(q-1)(v-1)q^{s_q^F}v^{s_v^F}
        \ge \tfrac12(q-1)(v-1)q^{s_q}v^{s_v}
        =\tfrac12 n_q n_v.
\]

\emph{The union of splitting events.}
Choose a uniform element of the Galois group of the compositum
defining $\delta_r(z)$. Let $Y_q$ indicate that its restriction
to $K_q(r)$ is the identity, and put
$Y=\sum_{q\le z}Y_q$, $S_r(z)=\sum_{q\le z}b_q(r)$ with sums
over primes. The restriction map onto each Galois subextension
is surjective and its fibres have equal size. Therefore
$\mathbf E Y_q=b_q(r)$ and, for $q\ne v$,
\[
 \mathbf E(Y_qY_v)=[K_qK_v:\QQ]^{-1}\le2b_q(r)b_v(r).
\]
Since $Y_q^2=Y_q$, it follows that $\mathbf E Y=S_r(z)$ and
\[
 \mathbf E Y^2
 = S_r(z)+2\sum_{q<v\le z}\mathbf E(Y_qY_v)
 \le S_r(z)+4\sum_{q<v\le z}b_q(r)b_v(r)
 \le S_r(z)+2S_r(z)^2.
\]
Cauchy--Schwarz gives
$(\mathbf E Y)^2=(\mathbf E[Y\mathbf1_{Y>0}])^2
 \le(\mathbf E Y^2)\Pr(Y>0)$.
The upper bound follows from $\mathbf1_{Y>0}\le Y$. Thus
\[
 \frac{S_r(z)}{1+2S_r(z)}\le\Pr(Y>0)=1-\delta_r(z)\le S_r(z).
\]
Letting $z\to\infty$ proves \eqref{eq:defectbound}.

\emph{Dependence on the length.}
For each prime $q$, the ranks $s_q(r)$ are nondecreasing in $r$.
Thus $b_q(r)\le b_q(1)$ and $S_r\le S_1<\infty$. In particular
$S_r/(1+2S_1)\le1-\delta_r^*\le S_r$, proving the equivalence
for the exponential bound. If $\delta_r^*\to1$, then $S_r\to0$,
so each $b_q(r)\to0$ and $s_q(r)\to\infty$. Conversely, if
every such rank tends to infinity, dominated convergence gives
$S_r\to0$. Dividing \eqref{eq:defectbound} by $S_r>0$ now
gives the claimed asymptotic.
\end{proof}

\begin{theorem}[A finite criterion at polynomial height]\label{thm:fixed}
Suppose $a_r\le r^B$ for all sufficiently large $r$, where $B>1$
is fixed. Put $m=\lfloor B\rfloor$. Then
\begin{equation}\label{eq:finite}
 1-\delta_r^*=O(2^{-r})\quad\Longleftrightarrow\quad
 s_q(r)\ge\frac{\log 2}{\log q}r-O(1)
       \quad\text{for every prime }q\le2m.
\end{equation}
For the convergence $\delta_r^*\to1$ alone, it suffices and is
necessary that $s_q(r)\to\infty$ for every prime $q\le m$.
\end{theorem}

\begin{proof}
Fix a prime $q$. At every cutoff $z\ge q$, splitting at $q$
forces failure of the finite avoidance condition. Thus
$b_q(r)\le1-\delta_r^*$ after passage to the limit.
Convergence of $\delta_r^*$ to one forces $s_q(r)\to\infty$.
If $1-\delta_r^*\le C2^{-r}$, taking logarithms gives
\[
 s_q(r)\log q\ge r\log 2-\log(C(q-1)).
\]
This proves both necessity claims.

Choose a real $\alpha$ with $B/(m+1)<\alpha<1$. For large $r$ form
the matrix of valuations of the first $r$ terms, with one column
per term and one row per prime dividing their product. For positive
rationals, the vector of prime valuations determines each element
uniquely. Hence the rational rank is $r$ by independence, and the
rank modulo a prime $q$ is $s_q(r)$, since being a rational $q$th
power is equivalent to all valuations being multiples of $q$.
Delete the rows indexed by primes $\le r^\alpha$. The remaining
rational rank $h$ satisfies
\[
 r-\pi(r^\alpha)\le h\le r,\qquad h/r\to1.
\]
All entries are nonnegative. Every remaining column has sum at most
$m$, since a product of $m+1$ primes greater than $r^\alpha$,
counted with repetitions, exceeds $r^{\alpha(m+1)}>r^B\ge a_r$.
Select an $h$ by $h$ submatrix of nonzero determinant $T$.
The Euclidean norm of each column is at most its sum, so Hadamard's
inequality gives $1\le |T|\le m^h$.

For every prime $q$ the rank of the submatrix modulo $q$ is at most
$s_q(r)$. The unimodular operations giving the Smith normal form
preserve this rank. At least $\max(0,h-s_q(r))$ diagonal entries
in the form are therefore divisible by $q$. Their product has
absolute value $|T|$, so $q^{\max(0,h-s_q(r))}\le|T|$. Consequently
\[
 s_q(r)\ge h-\frac{\log|T|}{\log q}
           \ge h\left(1-\frac{\log m}{\log q}\right).
\]
For every fixed prime $q>m$ the last lower bound tends to infinity.
The divergence conditions at $q\le m$ now suffice for convergence
by \cref{thm:defect}.

For the exponential rate put $Q_0=2m+1$. We have $q^{-s_q(r)}
\le(m/q)^h$ uniformly for $q>2m$. For $h\ge2$,
\begin{align*}
 \sum_{q>2m} b_q(r)
 &\le \sum_{n\ge Q_0}\frac1{n-1}\left(\frac mn\right)^h\\
 &\le \left(\frac{m}{Q_0}\right)^h
        \sum_{n\ge Q_0}\frac{(Q_0/n)^2}{n-1}
 \ll_B \left(\frac{m}{2m+1}\right)^h .
\end{align*}
In the first sum $q$ runs over primes and the upper bounds sum
over all integers $n\ge Q_0$. Since $h/r\to1$,
\[
 \log\left(2^r(m/Q_0)^h\right)
  =r\left(\log 2-\frac hr\log(2+1/m)\right)\to-\infty.
\]
The tail is therefore $o(2^{-r})$. For each remaining prime
$q\le2m$ the lower bound in \eqref{eq:finite} gives
$q^{-s_q(r)}\ll_q 2^{-r}$. There are finitely many such primes,
so $S_r=O(2^{-r})$. Apply \cref{thm:defect}.
\end{proof}

\begin{example}[Convergence below the suggested rate]\label{ex:slow}
Merge the two sequences $2u^2$ for primes $u\equiv1\bmod4$ and
$2v^3$ for primes $v\equiv3\bmod4$ in increasing order. Each
term has a unique odd prime factor that occurs in no other term,
and its valuation at $2$ is one. Thus the sequence is independent
and has no perfect powers.

For $j=2,3$ let $M_j(y)$ count the terms of the corresponding
type at most $y$. Applying the prime number theorem in the two
progressions up to $(y/2)^{1/j}$ gives
\[
 M_j(y)\sim \frac{j(y/2)^{1/j}}{2\log(y/2)}.
\]
Let $c_r=M_3(a_r)$. Since $r=M_2(a_r)+M_3(a_r)$ and
$M_3(y)/M_2(y)\to0$, we have $c_r\to\infty$ and $c_r=o(r)$.
Moreover $M_2(r^3)\gg r^{3/2}/\log r>r$ eventually, so $a_r\le r^3$.
Once both types occur, the ranks are
\[
 s_2(r)=1+c_r,\qquad s_3(r)=1+r-c_r,\qquad
 s_q(r)=r\quad(q\ge5).
\]
Indeed, modulo squares the first type supplies the common class
of $2$, and each term of the second type adds an independent odd
prime coordinate. The roles switch modulo cubes. For $q\ge5$
the odd prime coordinate in every column is nonzero modulo $q$.
For $r\ge2$ with both types present we obtain
\[
 S_r=2^{-1-c_r}+\tfrac12 3^{-1-r+c_r}+O(5^{-r}),
 \qquad
 \sum_{q\ge5}b_q(r)
 \le 5^{-r}\sum_{n\ge5}\frac{(5/n)^2}{n-1}.
\]
Since $c_r=o(r)$, the last two contributions to $S_r$ are
$o(2^{-1-c_r})$. Hence \cref{thm:defect} gives
$1-\delta_r^*\sim2^{-1-c_r}\to0$, whereas
$2^r(1-\delta_r^*)\sim2^{r-1-c_r}\to\infty$.
\end{example}

\subsection{When the constants are prime densities}
The finite-level calculation above only involves field degrees.
Passing to densities requires control of splitting at prime levels
beyond every fixed cutoff.

\begin{proposition}\label{prop:grh}
Assume GRH for the Dedekind zeta functions of
$\QQ(\zeta_q,a_1^{1/q})$ at all prime levels $q$.
Then for every fixed $r$ the natural relative density $\delta_r$ of
primes for which $a_1,\ldots,a_r$ generate $\FF_p^\times$ exists
and equals $\delta_r^*$. Consequently
\cref{thm:defect,thm:fixed} apply to the actual densities under this
hypothesis.
\end{proposition}

\begin{proof}
Let $a=a_1$. For $p\nmid a$ let $\ord_p(a)$ be the multiplicative
order of $a$ modulo $p$ and set $I_a(p)=(p-1)/\ord_p(a)$.
At every prime of good reduction for the tuple, the subgroup
generated by $a$ is contained in the one generated by the tuple,
so $J_p\mid I_a(p)$. We first show that
\begin{equation}\label{eq:hooley}
 \lim_{z\to\infty}\limsup_{X\to\infty}
 \frac{\#\{p\le X:p\nmid a,\ q\mid I_a(p)
                           \text{ for some prime }q>z\}}{\pi(X)}=0.
\end{equation}
Take $z$ larger than every prime $q$ for which $a$ is a rational
$q$th power. For sufficiently large $X$ put
$Y=\sqrt X/(\log X)^4$ and $Z=\sqrt X(\log X)^2$, so $z<Y<Z<X$.

\emph{Levels $z<q\le Y$.}
If $q\mid I_a(p)$, then $p\equiv1\bmod q$, in particular $p\ne q$.
By \cref{lem:split}, $p$ splits completely in $E_q=\QQ(\zeta_q,a^{1/q})$.
By \eqref{eq:qrank}, $[E_q:\QQ]=q(q-1)$ and
$[E_q:F_q]=q$ for $F_q=\QQ(\zeta_q)$. Thus the minimal polynomial
over $F_q$ is $T^q-a$ and its discriminant in absolute value is
$q^q a^{q-1}$. The discriminant of the relative power basis is
divisible by the relative field discriminant, so the tower formula
gives
\[
 \log\operatorname{rd}(E_q)
 \le \log\operatorname{rd}(F_q)
      +\frac{\log((q^q a^{q-1})^{q-1})}{q(q-1)}
 \le \log q+\frac{q\log q+(q-1)\log a}{q}
 \ll_a\log q .
\]
Under the stated GRH assumption, the complete-splitting estimate of
Lagarias and Odlyzko~\cite{LO}, in the form \cite[Lemma~2.1]{P97},
therefore gives
\[
 \pi_1(X,E_q)
  =\frac{\Li(X)}{q(q-1)}
     +O\!\left(\sqrt X\log(X\operatorname{rd}(E_q))\right)
  =\frac{\Li(X)}{q(q-1)}+O_a(\sqrt X\log X).
\]
Summing the main terms over all integers $n>z$ in place of primes
uses $\sum_{n>z}1/(n(n-1))=1/\lfloor z\rfloor$. The errors cost
$O_a(Y\sqrt X\log X)=O_a(X/(\log X)^3)$. This range contributes
$O_a(\pi(X)/z+X/(\log X)^3)$ in all.

\emph{Levels $Y<q\le Z$.}
Here $\log(X/q)\ge\tfrac12\log X-2\log\log X\ge\tfrac13\log X$
for large $X$. The Brun--Titchmarsh inequality~\cite{MV} bounds
the number of primes $p\le X$ in the class $1\bmod q$ by
$2X/((q-1)\log(X/q))\ll\pi(X)/(q-1)$. By Mertens' estimate for
reciprocals of primes,
\begin{align*}
 \sum_{Y<q\le Z,\ q\ {\rm prime}}\frac1{q-1}
 &=\log\!\left(\frac{\log Z}{\log Y}\right)+O(1/\log Y+1/Y)\\
 &=\log\!\left(1+\frac{6\log\log X}{\tfrac12\log X-4\log\log X}\right)
     +O(1/\log X)
 \ll\frac{\log\log X}{\log X}.
\end{align*}
The $O(1/Y)$ term bounds the sum of $1/(q(q-1))$.
This range contributes $o(\pi(X))$.

\emph{Levels $q>Z$.}
We have $\ord_p(a)\le(p-1)/q<X/Z$. Set $H=\lfloor X/Z\rfloor$.
Every such $p$ divides $\prod_{1\le j\le H}(a^j-1)$. If the
number of distinct prime divisors of this product is $k$, then
\[
 k\log 2\le\sum_{1\le j\le H}\log(a^j-1)
 \le \frac{H(H+1)}2\log a\ll_a \frac{X}{(\log X)^4}.
\]
Thus this range also contributes $o(\pi(X))$.

For fixed $z$ the upper limit of the proportion in
\eqref{eq:hooley} is now $O_a(1/z)$, which proves that limit.
For fixed $r,z$, any prime of good reduction that passes all tests
up to $z$ but fails to generate has $J_p>1$ with no prime divisor
$\le z$, apart from finitely many primes excluded in \cref{lem:split}.
It therefore contributes to the numerator of \eqref{eq:hooley}.
Writing $G_r(X)$ for the number of primes up to $X$ giving
generation, we obtain for some constant $C_a>0$ independent of $z$
\[
 \delta_r(z)-C_a/z
 \le\liminf_{X\to\infty}\frac{G_r(X)}{\pi(X)}
 \le\limsup_{X\to\infty}\frac{G_r(X)}{\pi(X)}
 \le\delta_r(z).
\]
Let $z\to\infty$ to conclude.
\end{proof}

For a sequence of distinct primes the valuation columns are distinct
unit vectors. Thus $s_q(r)=r$ at every prime level $q$. Keeping
only the splitting event at $2$ for a lower bound and using the
union bound over all other levels gives, for $r\ge2$,
\[
 0\le1-\delta_r^*-2^{-r}\le
 \sum_{q\ge3,\ q\ {\rm prime}}\frac1{(q-1)q^r}
 \le 3^{-r}\sum_{n\ge3}\frac{(3/n)^2}{n-1}\ll3^{-r}.
\]
The obstruction in \eqref{eq:example} and the intermediate rate in
\cref{ex:slow} explain why independence over $\ZZ$ alone cannot
replace control of the local ranks.

\section{Generation at and below the critical rank}\label{sec:critical}

We now study tuples satisfying \eqref{eq:tuple} when $r$ is of
order $L/\ell$. The first-moment and splitting arguments then leave
an interval of prime divisors of $J_p$ whose reciprocal sum need
not tend to zero. Since $J_p\mid p-1$, one can remove that interval
by selecting primes solely through their predecessors. This choice
works simultaneously for all prescribed tuples of the same length.

Choose $0<C_A\le c_A$, where $c_A$ is the constant in
\cref{prop:medium}. We may decrease $C_A$ by a fixed factor.
For the critical and short ranges we use the cutoffs
\begin{equation}\label{eq:criticalUV}
 \begin{aligned}
 U&=C_A L/\ell,\qquad V=r\ell^3 e^{L/r},\\
 \mathcal S_x&=\{p\text{ prime}: x<p\le2x,\ 
             q\nmid p-1\text{ for every prime }U<q\le V\}.
 \end{aligned}
\end{equation}
Here $V$ is the cutoff for the critical rank. The notation
$\Px(\mathcal S_x)$ means $\Px(p\in\mathcal S_x)$, and
$\Px(\cdot\mid\mathcal S_x)$ denotes the conditional probability
on this set once it is nonempty.

\begin{theorem}[The critical scale]\label{thm:critical}
Suppose that $r\ell/L\to c$ with $0<c<\infty$. To allow the integer
boundary of the height range, let
\[
 D'_x=\lcm\{d\in\ZZ_{\ge1}:d\le A,\ n_d\le\ell^4\}.
\]
For all large $x$ one has $D'_x\le A$, with strict inequality if $c>1$.
Uniformly over the tuples in \eqref{eq:tuple},
\begin{align}
 \Px(\mathcal S_x)&=\frac{c}{1+c}+o(1),\label{eq:critdensity}\\
 \Px(J_p\nmid D'_x\mid\mathcal S_x)&\ll_{A,c}\ell^{-1},\label{eq:critdiv}\\
 \Px(J_p=t\mid\mathcal S_x)&=
       \sum_{e\mid D'_x/t}\frac{\mu(e)}{n_{te}}+o(1)
                 \qquad(t\mid D'_x).\label{eq:critlaw}
\end{align}
In particular, for every $c>0$,
\begin{equation}\label{eq:critinitial}
 \liminf_{X\to\infty}
 \frac{\#\{2<p\le X:\kappa(p)\le\lfloor c\log p/\log\log p\rfloor\}}
      {\pi(X)}
 \ge \frac{c}{1+c}.
\end{equation}
\end{theorem}

In \eqref{eq:critdensity} the set $\mathcal S_x$ has a calculable
density. The estimate for generation in \eqref{eq:critinitial} is
one-sided. Primes outside $\mathcal S_x$ can also give generation.

\begin{lemma}[Independence of the sieve from fixed levels]\label{lem:ind}
Under the rank assumption of \cref{thm:critical}, for every fixed integer $d\ge1$,
\[
 \Px\big(\mathcal S_x,\ d\mid J_p\big)=
           \frac{c}{(1+c)n_d}+o_{A,c,d}(1).
\]
The error is uniform in the tuple for the chosen sequence of ranks.
\end{lemma}
\begin{proof}
We first reduce to fields of bounded degree. Fix $B\ge2$. If
$n_d>B$, then by \eqref{eq:fixed} the joint probability is between
zero and $1/B+o_{A,d}(1)$. The proposed main term is also between
zero and $1/B$. We therefore treat $n_d\le B$ uniformly and then
let $B\to\infty$.

Put $E=K_d$. If $d\ge2$, \cref{lem:trunc} gives the entire field
$E$ because its degree is at most $B$. Thus
$\log\Delta_E=n_d\log\operatorname{rd}(E)\ll_{A,d,B}\ell$.
The same bound holds for $d=1$. From $L/r=(1/c+o(1))\ell$ and
$\log r=\ell-\log\ell+\log c+o(1)$ we get
\[
 \log U=\ell-\log\ell+\log C_A,\qquad
 \log V=(1+1/c+o(1))\ell.
\]
In particular $U<V=L^{1+1/c+o(1)}$. Let $\mathcal P$ consist of
the primes $U<q\le V$ unramified in $E$. The number of omitted
primes in that interval is at most
$\log\Delta_E/\log U=O_{A,d,B}(1)$. For each of them,
Brun--Titchmarsh \cite{MV} gives
\[
 \Px(q\mid p-1)\ll\frac{x}{N_x(q-1)\log(2x/q)}
                 \ll\frac1U.
\]
Their omission therefore changes the desired probability by $o(1)$.

Fix a nonnegative integer $j$ and let $m$ be the product of $j$
distinct primes of $\mathcal P$, including $m=1$ for $j=0$.
Then $m\le L^{O_{c,j}(1)}$. The intersection of $E$ and $\QQ(\zeta_m)$
is unramified at every finite prime, by the disjointness of their
ramification sets. By Minkowski's discriminant bound it is $\QQ$.
Consequently $E'=E(\zeta_m)$ has degree $n_d\varphi(m)$ over $\QQ$
and is abelian over $E$. Restriction to $\QQ(\zeta_m)$ identifies
$\Gal(E'/E)$ with $(\ZZ/m\ZZ)^\times$. At any prime ideal
$\mathfrak p$ of $E$ coprime to $m$, the arithmetic Frobenius sends
$\zeta_m$ to $\zeta_m^{\Nm_{E/\QQ}\mathfrak p}$. The characters
of $\Gal(E'/E)$ are therefore the Dirichlet characters modulo $m$
pulled back by the norm of ideals coprime to $m$. Their finite conductors divide $m\mathcal O_E$.
Indeed the norm of a principal generator congruent to one modulo
$m\mathcal O_E$ and positive at every real embedding is congruent to
one modulo $m$. The assertion follows from the definition of the
ray class group. Thus the quantity $\mathcal Q$ in \eqref{eq:tzab}
is at most $m^{n_d}$.

When $E'\ne\QQ$, apply \cite[Theorem~1.4]{TZ} with the abelian
subgroup $\Gal(E'/E)$ at both $y=x$ and $y=2x$. In this application
\[
 \log(\Delta_E\mathcal Q n_d^{n_d})
 \le \log\Delta_E+n_d\log m+n_d\log n_d
 \ll_{A,c,d,B,j}\ell.
\]
Both exponential errors tend to zero uniformly since $n_d\le B$.
For a possible real exceptional zero $\beta$, the relative size
of the correction is $\ll \exp(-(1-\beta)L)$, as $\beta$ is
bounded away from zero. If $1-\beta\ge L^{-1/3}$ this is
$O(\exp(-L^{2/3}))$. Otherwise the zero lies in the region of
\cite[Theorem~3.1]{TZ}, since
$L^{-1/3}\log(\Delta_E\mathcal Q(3n_d)^{n_d})=o(1)$.
It is simple, and $E'/\QQ$ is Galois. The descent used in
\cref{prop:small} places the zero in a quadratic subfield.
Every ramified prime of this subfield divides $m\Delta_E$.
The odd primes in a quadratic discriminant occur only to exponent one
and the exponent at two is at most three. The corresponding primitive
character therefore has conductor
\[
 f_0\le 8m\prod_{\substack{v\mid\Delta_E\\v\ {\rm prime}}}v
      \le 8m\Delta_E\le L^{C_*},
\]
where $C_*\ge1$ depends only on $A,c,d,B,j$. Siegel's bound
\cite{Siegel} with exponent $1/(2C_*)$ now gives
$1-\beta\gg_{A,c,d,B,j} L^{-1/2}$. Thus the correction is $o(1)$
relative to the main term in every case. When $E'=\QQ$, we use
the ordinary prime number theorem.

For sufficiently large $x$, all primes in $(x,2x]$ are coprime to
$md\prod_i a_i$. By \cref{lem:split}, splitting in $E'$ requires
exactly $d\mid J_p$ and $m\mid p-1$. Subtracting the two endpoint
estimates and using $\Li(2x)-\Li(x)\sim N_x$ proves
\begin{equation}\label{eq:siftjoint}
 \Px(d\mid J_p,\ m\mid p-1)=
        \frac{1+o_{A,c,d,B,j}(1)}{n_d\varphi(m)}.
\end{equation}

Let $Y(p)=\#\{q\in\mathcal P:q\mid p-1\}$. By Mertens' estimate,
\[
 W_x:=\sum_{q\in\mathcal P}\frac1{q-1}
 =\log\frac{\log V}{\log U}+o(1)
 \longrightarrow \lambda:=\log(1+1/c).
\]
Indeed, replacing $1/(q-1)$ by $1/q$ costs $O(1/U)$, as does
omitting the bounded number of ramified primes. For fixed $j\ge2$
the contribution in $W_x^j$ of ordered $j$-tuples with a repeated
prime is at most
$\binom j2 W_x^{j-2}\sum_{q>U}(q-1)^{-2}=o(1)$.
Write $\mathbf1_{\mathcal A}$ for the indicator of an event $\mathcal A$.
Summing \eqref{eq:siftjoint} over all unordered $j$-element subsets
of $\mathcal P$ now gives
\[
 \Ex\!\left[\mathbf1_{\{d\mid J_p\}}\binom{Y(p)}j\right]
    =\frac{\lambda^j}{j!\,n_d}+o(1).
\]
The same formula for $j=0,1$ follows directly from \eqref{eq:siftjoint}.
The sum of the relative errors contributes $o(1)$ in absolute value
because the sum of the weights $1/\varphi(m)$ is at most $W_x^j/j!$.
For each fixed integer $h\ge0$, Bonferroni's inequalities give
\[
 \sum_{j=0}^{2h+1}\frac{(-\lambda)^j}{j!\,n_d}+o(1)
 \le \Px(d\mid J_p,\ Y(p)=0)
 \le \sum_{j=0}^{2h}\frac{(-\lambda)^j}{j!\,n_d}+o(1).
\]
The two truncated series approximate $e^{-\lambda}/n_d$ uniformly
in $n_d\ge1$ as $h\to\infty$. First let $x\to\infty$ at fixed $h$,
then let $h\to\infty$. Restoring the ramified primes and using
$e^{-\lambda}=c/(1+c)$ proves the assertion for $n_d\le B$.
The initial bound for $n_d>B$ finishes the proof.
\end{proof}

\begin{proof}[Proof of \cref{thm:critical}]
The case $d=1$ of \cref{lem:ind} gives \eqref{eq:critdensity},
so $\mathcal S_x$ is nonempty for all sufficiently large $x$.

\smallskip\noindent
\emph{The allowable levels.}
For an integer $A<d\le\ell$, \eqref{eq:height} gives
\[
 m_d\ge r-\pi(L^{A/(\lfloor A\rfloor+1)})
      =(c+o(1))L/\ell.
\]
Here the exponent $A/(\lfloor A\rfloor+1)$ is strictly below one.
For $c>1$ and $A$ integral, $d=A$ gives instead
$m_d\ge r-\pi(L)=(c-1+o(1))L/\ell$. In both cases \eqref{eq:rad}
implies, uniformly over the indicated integers,
\[
 n_d\gg_c \frac{L}{\ell}
      \exp\!\left(-\frac{(\log\ell)^2}{\log 2}\right).
\]
This exceeds every fixed power of $\ell$. By \cref{lem:split},
$n_{D'_x}\le\ell^{4\lfloor A\rfloor}$, and
$D'_x\mid\lcm(1,\ldots,\lfloor A\rfloor)$. Hence $D'_x\le\ell$
for large $x$ and the lower bound just proved forces $D'_x\le A$,
strictly if $c>1$.

\smallskip\noindent
\emph{Bounding all unwanted prime powers.}
If $J_p\nmid D'_x$, there is a prime $q$ for which
$d_q:=q^{v_q(D'_x)+1}$ divides $J_p$, where $v_q$ is the exponent
of $q$ in a positive integer. For $q\le\ell$ we have $d_q\le\ell$
for large $x$. Indeed $d_q=q$ when $q\nmid D'_x$ and $d_q\le A^2$
otherwise. If $d_q\le A$, its exclusion from the defining set for
$D'_x$ forces $n_{d_q}>\ell^4$. If $d_q>A$, the degree lower bound
gives the same conclusion. By \eqref{eq:small},
\[
 \sum_{q\le\ell}\Px(d_q\mid J_p)\ll_A\pi(\ell)\ell^{-4}
                                                 \ll_A\ell^{-3}.
\]
For $\ell<q\le U$, we use the conductor argument in the proof of
\cref{prop:medium}. Its rank hypothesis was used only to find an
entry which is not a $q$th power. If every entry were such a power,
its positive $q$th root would be an integer at most
$L^{A/q}\le e^A$, forcing $r\le\pi(e^A)$, contrary to $r\to\infty$.
This range thus costs $\ll\sum_{q>\ell}1/(q(q-1))\ll1/\ell$.
No prime $U<q\le V$ divides $J_p$ on $\mathcal S_x$. For $q>V$,
Markov's inequality and \cref{lem:moment} with $k=r$ give
\[
 \Px(J_p>V)\le\frac{\Ex J_p}{V}
 \ll_A\frac{1+r\ell e^{L/r}}{r\ell^3 e^{L/r}}\ll_A\ell^{-2}.
\]
Dividing the sum of these costs by $\Px(\mathcal S_x)$ now yields
\eqref{eq:critdiv}.

\smallskip\noindent
\emph{Conditional law and initial primes.}
For $t\mid D'_x$, the events $J_p=t$ and $\gcd(J_p,D'_x)=t$ agree
whenever $J_p\mid D'_x$. Thus M\"obius inversion gives
\[
 \Px(J_p=t\mid\mathcal S_x)
 =\sum_{e\mid D'_x/t}\mu(e)\Px(te\mid J_p\,\big|\,\mathcal S_x)
   +O_{A,c}(\ell^{-1}).
\]
Each conditional divisibility probability equals $1/n_{te}+o(1)$
by \cref{lem:ind} and \eqref{eq:critdensity}. Only the finitely
many levels up to $A$ can occur, proving \eqref{eq:critlaw}.

For the initial segment take $r=\lfloor cL/\ell\rfloor$. Since
$p_r\sim cL$, any fixed $1<A<2$ suffices for \eqref{eq:tuple}.
Then $D'_x=1$, so
$\Px(\kappa(p)\le r)\ge\Px(\mathcal S_x)(1-O_{A,c}(\ell^{-1}))
=c/(1+c)+o(1)$. The function $\log p/\log\log p$ is increasing
for large $p$, and the prescribed cutoff therefore covers $r$
throughout $(x,2x]$. Partition $(\sqrt X,X]$ into dyadic intervals
starting from the right, leaving a remainder below $2\sqrt X$.
For each $\varepsilon>0$ and large enough $X$, the proportion on
each complete interval is at least $c/(1+c)-\varepsilon$.
The remainder has $o(\pi(X))$ primes. This proves \eqref{eq:critinitial}
on letting $\varepsilon$ decrease to zero.
\end{proof}

\begin{remark}[The integer boundary]\label{rem:boundary}
Let $A\ge2$ be integral and $0<c\le1$. For
$r=\lfloor cL/\ell\rfloor$ the first $r$ primes lie below $L$ for
all sufficiently large $x$. At $c=1$ use
$\pi(L)=L/\ell+L/\ell^2+o(L/\ell^2)$. Thus $a_i=p_i^A$ satisfy
the height restriction. Their group is contained in the $A$th
powers, and $A\mid J_p$ whenever $p\equiv1\bmod A$. In this example
$K_A=F_A$, so \cref{lem:ind} gives conditional probability
$1/\varphi(A)+o(1)$ on $\mathcal S_x$. This explains the weak
inequality at the boundary.
\end{remark}

\subsection{A lower bound for shorter initial segments}

For the rest of this section the tuple consists of the first $r$
primes. We record a conductor bound also used in
\cref{sec:oddpowers,sec:allshort,sec:weakzero}. For a prime $q$ and
$1\le h\le r$, put
\[
 T_{q,h}=F_q(p_i^{1/q}:1\le i\le h),\qquad
 H_{q,h}=\Gal(T_{q,h}/F_q).
\]
Let $\mathcal Q_{q,h}$ denote the largest absolute norm of a finite
conductor of a character of $H_{q,h}$. The valuation matrix of
$p_1,\ldots,p_h$ at these same primes is the identity. Thus the
classes of the primes are independent modulo $q$th powers,
$|H_{q,h}|=q^h$ by \eqref{eq:qrank}, and the Kummer pairing of
\cref{lem:rank} gives every character in the form
\[
 \sigma\longmapsto\frac{\sigma(b^{1/q})}{b^{1/q}},
 \qquad b=\prod_{i=1}^h p_i^{e_i},\qquad 0\le e_i<q.
\]
For a nontrivial character the fixed field of its kernel is
$F_q(b^{1/q})$, cyclic of degree $q$ over $F_q$. All $q-1$
nontrivial characters of this quotient have the same conductor.
As in the proof of \cref{prop:medium}, the relative discriminant divides the
polynomial discriminant, so for such a character $\chi$,
\[
 (\Nm_{F_q/\QQ}\mathfrak f_\chi)^{q-1}
     \le(q^q b^{q-1})^{q-1}.
\]
Taking logarithms, dividing by $q-1$ and bounding
$\log b\le(q-1)\sum_{i\le h}\log p_i$ gives
\begin{equation}\label{eq:manycond}
 \log\mathcal Q_{q,h}\le q\log q+(q-1)^2\sum_{i\le h}\log p_i
 \ll q\log q+q^2h\log(2h).
\end{equation}
The last inequality uses $p_h\ll h\log(2h)$. There is a second useful
bound for bounded $h$. Each character is the product of powers of
the $h$ characters associated with $p_i^{1/q}$. Its conductor divides
the product of their conductors, since a unit congruent to one modulo
that product lies in the local kernel of each factor. Applying the
preceding discriminant estimate to each $b=p_i$ separately gives
\begin{equation}\label{eq:shortconductors}
 \log\mathcal Q_{q,h}\le hq\log q+(q-1)\sum_{i\le h}\log p_i.
\end{equation}

\resultroom
\begin{theorem}[Short initial segments]\label{thm:shortinitial}
Let $r\to\infty$ with $r\le L/\ell$. Then
\begin{equation}\label{eq:shortinitial}
 \Px(\kappa(p)\le r)\gg\frac{r\min(r,\ell)}{L}.
\end{equation}
If $3\ell\le r\le L/\ell$, one has the stronger bound
\begin{equation}\label{eq:shortconstant}
 \Px(\kappa(p)\le r)\ge(1-o(1))\frac{r\ell}{L+r\ell}.
\end{equation}
The constants are absolute.
\end{theorem}
\begin{proof}
Since $p_r\ll r\log(2r)\ll L$, the choice $A=2$ suffices.
Use $U,V$ from \eqref{eq:criticalUV} and put $Q=\exp(2\ell/r)$.
Here $Q=L^{2/r}=L^{o(1)}<U$. We bound the cost of prime divisors
of $J_p$ in two ranges before applying the sieve.

\smallskip\noindent
\emph{The range $Q<q\le U$.}
For each prime in this range choose $h=h(q)=\lceil2\ell/\log q\rceil$.
Since $q>Q$, we have $h\le r$, and by construction $q^h\ge L^2$.
If $q\mid J_p$, then $p$ splits completely in $T_{q,h}$ by
\cref{lem:split}. Its degree over $\QQ$ is $(q-1)q^h$.

For $q\le L^{1/3}$ we have $h\ll\ell$, and \eqref{eq:manycond}
gives $\log\mathcal Q_{q,h}\ll L^{2/3}\ell\log\ell=o(L)$.
For $q>L^{1/3}$, we have $h\le6$, so
\eqref{eq:shortconductors} gives $\log\mathcal Q_{q,h}\ll q\log q$.
Also $\log(\Delta_{F_q}(q-1)^{q-1})\le2q\log q$ in both ranges.
For $q\le U$, the inequality $q\log q\le C_2 L$ allows us to
choose $C_2$ sufficiently small for the threshold in \eqref{eq:tzab}
to hold at $2x$. The union bound, \eqref{eq:tzab} for the subgroup
$H_{q,h}$ and Mertens' estimate give
\begin{align*}
 \Px(\exists\,q\text{ prime},\ Q<q\le U,\ q\mid J_p)
 &\ll\sum_{Q<q\le U}\frac1{(q-1)q^{h(q)}}\\
 &\le \frac1{L^2}\sum_{q\le U}\frac1{q-1}
 \ll\frac{\log\ell}{L^2}=o(r/L).
\end{align*}

\smallskip\noindent
\emph{The upper cutoff.}
For short segments the bound $O(\ell^{-2})$ above $V$ need not
be small compared with $r/L$. Put $u=L/r\ge\ell$ and enlarge $V$
to $V_1=V\exp(\sqrt u)$. By \cref{lem:moment} with $k=r$,
\[
 \Px(J_p>V_1)\ll\frac{1+r\ell e^u}{r\ell^3e^{u+\sqrt u}}
       \ll\ell^{-2}e^{-\sqrt u}=o(r/L),
\]
because $u e^{-\sqrt u}$ is bounded. Moreover $\log r=\ell-\log u$,
so
\begin{equation}\label{eq:v1size}
 \log V_1=\ell+u+3\log\ell-\log u+\sqrt u
          =(1+o(1))(\ell+L/r)=o(L).
\end{equation}
The last equality uses $r\to\infty$.

\smallskip\noindent
\emph{The sieve and its remainders.}
We count primes with $p-1$ free of the odd primes in
\[
 \mathcal T=\{q\text{ odd prime}: q\le Q\ \text{or}\ U<q\le V_1\}.
\]
If $Q\ge2$, impose also $p\equiv3\bmod 8$. Then $(2/p)=-1$
by the supplementary law for the Legendre symbol, so $2\nmid J_p$.
If $Q<2$, the prime $2$ already belongs to the range $Q<q\le U$.
Let $m_0=8$ when the extra congruence is imposed and $m_0=1$
otherwise. Set
\[
 b_{\rm s}=\varphi(m_0),\qquad X_0=\frac{\Li(2x)-\Li(x)}{b_{\rm s}}.
\]
For squarefree $d$ supported on $\mathcal T$, the conditions
$p\equiv1\bmod d$ and $p\equiv3\bmod m_0$ define one reduced class
$\xi_d$ modulo $m_0d$ by the Chinese remainder theorem. Denote its
prime count on $(x,2x]$ by $A_d$. Its main term is
$X_0/\varphi(d)$ since $(m_0,d)=1$.

We claim that, at sieve level $D_{\rm s}=x^{1/3}$,
\[
 \sum_{d\le D_{\rm s}}^{*}
        |A_d-X_0/\varphi(d)|\ll x/L^5,
\]
where the star restricts the sum to these squarefree $d$.
For $x\le t\le2x$ put
\[
 R_{\rm AP}(t,d)=
 \sum_{\substack{p\le t\\p\equiv \xi_d\bmod m_0d}}\log p
       -\frac{t}{\varphi(m_0d)}.
\]
The moduli $m_0d$ are distinct and at most $8x^{1/3}$, below
$t^{1/2}/(\log t)^B$ for every fixed $B$ at sufficiently large $x$.
Bombieri--Vinogradov \cite[Theorem~17.1]{KedBV} with logarithmic
saving six, followed by deletion of proper prime powers, gives
\[
 \sum_{d\le D_{\rm s}}^{*}|R_{\rm AP}(t,d)|
 \ll x/L^6+D_{\rm s}\sqrt x L^2\ll x/L^6.
\]
Indeed there are $O(L)$ possible exponents at least two, at most
$\sqrt{2x}$ bases for each, and each weight is $O(L)$.
Partial summation now gives
\[
 A_d-\frac{X_0}{\varphi(d)}
   =\frac{R_{\rm AP}(2x,d)}{\log(2x)}-\frac{R_{\rm AP}(x,d)}{\log x}
         +\int_x^{2x}\frac{R_{\rm AP}(t,d)}{t(\log t)^2}\,dt.
\]
Summing the absolute values, including inside the integral, proves
the claim.

Let $g$ be multiplicative on squarefree integers with
$g(q)=1/(q-1)$ on $\mathcal T$ and $g(q)=0$ elsewhere.
It satisfies the dimension-one bound
\[
 \prod_{w\le q<z}(1-g(q))^{-1}
 \le \frac{\log z}{\log w}\left(1+O(1/\log w)\right)
 \qquad (2\le w\le z).
\]
Indeed extend the product to all odd primes in the interval and
apply Mertens' product estimate. The ratio of each new inverse factor
to $(1-1/q)^{-1}$ equals $1+1/(q(q-2))$, whose product over $q\ge w$,
$q>2$, is $1+O(1/w)$.

Write $S$ for the number of primes meeting the optional congruence
and all the exclusions in $\mathcal T$. At sifting limit $2V_1$
we have $\log D_{\rm s}/\log(2V_1)\to\infty$ by \eqref{eq:v1size}.
The fundamental lemma \cite[Lemma~17]{TaoFL} supplies upper and
lower coefficients $\lambda_d^\pm$, supported on the relevant
squarefree $d\le D_{\rm s}$ and bounded by one in absolute value.
Applied to the exclusions $q\mid p-1$ for $q\in\mathcal T$, it gives
\[
 \sum_{d\le D_{\rm s}}^*\lambda_d^- A_d
       \le S\le\sum_{d\le D_{\rm s}}^*\lambda_d^+ A_d,\qquad
 \sum_{d\le D_{\rm s}}^*\lambda_d^\pm g(d)
       =(1+o(1))\prod_{q\in\mathcal T}(1-g(q)).
\]
Hence $S=(1+o(1))X_0\prod_{q\in\mathcal T}(1-g(q))+O(x/L^5)$.

\smallskip\noindent
\emph{Size of the sifted set.}
The same comparison with Mertens' product shows that
\[
 \prod_{U<q\le V_1}\left(1-\frac1{q-1}\right)
  =(1+o(1))\frac{\log U}{\log V_1}
  =(1+o(1))\frac{r\ell}{L+r\ell}.
\]
The product over $2<q\le Q$ is $\gg1/\log(2Q)\gg\min(1,r/\ell)$,
including the empty product. A prime counted by $S$ can fail to
generate only through a prime divisor of $J_p$ in $Q<q\le U$ or
above $V_1$. Their combined cost is $o(r/L)$, and the normalized
remainder $O(x/(N_x L^5))=O(L^{-4})$ is also $o(r/L)$. As
$X_0/N_x\sim1/b_{\rm s}$ and $b_{\rm s}\le4$, we obtain
\[
 \Px(\kappa(p)\le r)
 \ge\frac{S}{N_x}-o(r/L)
 \gg\frac{r\ell}{L+r\ell}\min(1,r/\ell)
 \gg\frac{r\min(r,\ell)}{L}.
\]
Here $r\ell\le L$ and $\min(r,\ell)\to\infty$. For $r\ge3\ell$
one has $Q\le e^{2/3}<2$. The small-prime product and $b_{\rm s}$ are
then both one, giving \eqref{eq:shortconstant}.
\end{proof}

\section{Quantitative obstructions from odd powers}\label{sec:oddpowers}
The preceding lower bounds concern successful generation.
There are also many failures below the Brown--Zassenhaus threshold.
Odd power obstructions have a useful feature here. The possible
real exceptional character in the abelian form of Chebotarev cannot
vary with the tuple.

\begin{theorem}[Prescribed odd-power residue patterns]\label{thm:oddpatterns}
Fix an odd prime $q$. Take the first $r$ primes as generators.
There is $c_q>0$ such that for $1\le r\le c_q L/\ell$,
\[
 \Px(q\mid J_p)\asymp_q \frac1{(q-1)q^r}.
\]
If $r=o(L/\ell)$, then, uniformly for subsets
$I\subseteq\{1,\ldots,r\}$,
\begin{multline}\label{eq:pattern}
 \Px\big(p\equiv1\bmod q,\ 
        \{i:p_i\bmod p\in(\FF_p^\times)^q\}=I\big)\\
 =(1+o_q(1))\frac{(q-1)^{r-|I|}}{(q-1)q^r}.
\end{multline}
In particular, for some absolute $c_0>0$,
\begin{equation}\label{eq:obstruction}
 \#\{x<p\le2x:\kappa(p)>r\}\gg\frac{N_x}{3^r}
 \qquad(1\le r\le c_0 L/\ell).
\end{equation}
\end{theorem}
\begin{proof}
Put $T=K_q=T_{q,r}$ and $H=H_{q,r}=\Gal(T/F_q)$ in the
notation preceding \eqref{eq:manycond}. The group $H$ is elementary
abelian of order $q^r$. The ramified primes divide
$q\prod_{i\le r}p_i$ and are all less than $x$ for large $x$.
For the application of \cite[Theorem~1.4]{TZ} set
\[
 B_{q,r}=\Delta_{F_q}\mathcal Q_{q,r}(q-1)^{q-1}.
\]
By \eqref{eq:manycond}, $\log B_{q,r}\le b_q^*(1+r\log(2r))$
for some constant $b_q^*>0$ depending only on $q$.
Write $\Frob_p(T/\QQ)$ for the arithmetic Frobenius conjugacy
class of an unramified $p$ in $\Gal(T/\QQ)$. For a conjugacy class
$C$ contained in $H$, write $\pi_C(y,T)$ for the number of unramified rational primes
up to $y$ with arithmetic Frobenius class $C$. The abelian subgroup
$H$ meets each such class. As $q$ is odd, a homomorphism
$H\to\{1,-1\}$ is necessarily trivial. Hence the only possible
exceptional Hecke character in the cited theorem is the trivial
one, whose $L$-function is $\zeta_{F_q}$.
This zeta function is fixed and has a pole at one, so the relative
exceptional term is $o_q(1)$ uniformly in $r$ and $C$.
For $y=x,2x$, provided $x\ge B_{q,r}^{C_{\rm TZ}}$ with the absolute
threshold exponent $C_{\rm TZ}$ of that theorem, it follows that
\begin{align*}
 \pi_C(y,T)
 &=\frac{|C|\Li(y)}{(q-1)q^r}\bigl(1+O(\mathcal E_{q,r})+o_q(1)\bigr),\\
 \mathcal E_{q,r}
 &=\exp\!\left(-\frac{aL}{\log B_{q,r}}\right)
   +\exp\!\left(-a\sqrt{\frac L{q-1}}\right)
\end{align*}
for an absolute $a>0$. If $r=o(L/\ell)$, then $\log B_{q,r}=o(L)$.
The threshold holds eventually and $\mathcal E_{q,r}\to0$.
Subtracting at the two endpoints gives the uniform relative estimate
\[
 \Px(\Frob_p(T/\QQ)=C)
    =(1+o_q(1))\frac{|C|}{(q-1)q^r}.
\]

For $1\le r\le c_q L/\ell$ and large $x$,
$\log B_{q,r}\le3b_q^*c_q L$ since $\log(2r)\le2\ell$.
Choose $c_q>0$ small enough that $3C_{\rm TZ}b_q^*c_q\le1$ and
the first exponential, bounded by $\exp(-a/(3b_q^*c_q))$, contributes
at most $1/20$ after multiplication by the implied absolute constant.
The relative errors at $x$ and $2x$ are then at most $1/10$ for
large $x$. On subtraction, the relative error in comparison with
the main term on $(x,2x]$ is at most
\[
 \frac{\Li(2x)+\Li(x)}{10(\Li(2x)-\Li(x))}=\frac3{10}+o(1).
\]
This gives upper and lower bounds by positive constant multiples of
$|C|/((q-1)q^r)$. The identity class corresponds to $q\mid J_p$
by \cref{lem:split}, proving the first assertion.

To verify \eqref{eq:pattern}, choose a primitive $q$th root $\zeta_q$.
Represent an element $\sigma$ of $H$ by the coordinates
$u_i\in\FF_q$ defined by
$\sigma(p_i^{1/q})=\zeta_q^{u_i}p_i^{1/q}$.
All $q^r$ vectors occur, since the coordinate map is injective.
If $\tau\in\Gal(T/\QQ)$ sends $\zeta_q$ to $\zeta_q^{\alpha_\tau}$, with
$\alpha_\tau\in\FF_q^\times$, write
$\tau^{-1}(p_i^{1/q})=\zeta_q^{v_i}p_i^{1/q}$. Then
\[
 \tau\sigma\tau^{-1}(p_i^{1/q})
 =\tau(\zeta_q^{v_i+u_i}p_i^{1/q})
 =\zeta_q^{\alpha_\tau u_i}p_i^{1/q},
\]
because $\tau(\zeta_q^{v_i}p_i^{1/q})=p_i^{1/q}$.
Thus the elements whose
zero coordinates are exactly $I$ form a union of conjugacy classes
containing $(q-1)^{r-|I|}$ elements in total. The restriction of Frobenius to $F_q$ is trivial exactly when
$p\equiv1\bmod q$, which is equivalent to its class being contained
in $H$. For such a prime, all $q$th roots of unity already lie in
$\FF_p$. Therefore $X^q-p_i$ splits completely over $\FF_p$ as
soon as it has a root, which is precisely when the corresponding
Frobenius coordinate vanishes. Sum the class estimates, whose uniform relative error
is preserved even for a single class. Finally $q=3$ and $I$ the
full set give the obstruction used in \eqref{eq:obstruction},
using the two-sided bounds for the larger range.
\end{proof}

For each sufficiently small fixed $c>0$, take
$r=\lfloor cL/\ell\rfloor$. Equations \eqref{eq:critdensity}--\eqref{eq:critdiv}
give a positive lower proportion of successes for the initial
segment. Equation \eqref{eq:obstruction} gives $x^{1-o(1)}$ failures
in the same interval. The latter estimate allows the proportion of
failures to tend to zero. At rank $\lfloor\log p\rfloor$ the size
condition just used is unavailable, and even a formal extrapolation
of $x/((\log x)3^r)$ to $r=\lfloor\log x\rfloor$ tends to zero.
The distinction between odd and quadratic obstructions is therefore
important for the question about infinitely many exceptions.

\section{Limits at the critical scale and loss of mass}\label{sec:criticalclassification}

We can refine \cref{thm:critical} by determining all possible
conditional laws and bounding what can happen on the full prime
interval. For fixed $c>0$ put $\varrho_c=c/(1+c)$ and define
\[
 \mathcal D_{A,c}=
 \{d\in\ZZ_{\ge1}:d<A\}
 \ \cup\ \{d\in\ZZ_{\ge1}:d=A,\ c\le1\}.
\]
As in \cref{sec:limits}, $\nu_{\mathbf b,D}$ denotes the limiting law
of $\gcd(J_p(\mathbf b),D)$, and $\nu_{\mathbf b,D}(t)$ its mass at $t$.
We call a family of laws on the positive integers \emph{tight} if
for each $\varepsilon>0$ some finite initial interval has mass at
least $1-\varepsilon$ for every law in the family. For pointwise
limits of the masses, the mass lost to infinity is one minus the
sum of the limiting masses.

\begin{theorem}[Conditional classification and escape]\label{thm:criticalclass}
Fix $c\in(0,\infty)$. For the family of all tuples satisfying
\eqref{eq:tuple} with $r\ell/L\to c$,
the collection of limits of the laws of $J_p$ conditioned on
$\mathcal S_x$ is precisely
\[
 \{\nu_{\mathbf b,D}:D\in\mathcal D_{A,c},\
          \mathbf b\text{ a fixed independent tuple, possibly empty}\}.
\]
Every member is realized along the entire sequence of ranks
$r=\lfloor cL/\ell\rfloor$. If a conditional law tends to
$\nu=\nu_{\mathbf b,D}$, then for every fixed $t\ge1$ we have
\begin{equation}\label{eq:escaped}
 \varrho_c\nu(t)\le\liminf\Px(J_p=t)
 \le\limsup\Px(J_p=t)\le\nu(t).
\end{equation}
In particular, in any pointwise subsequential limit of the
unconditional masses, the mass lost to infinity is at most $1/(1+c)$.
If the unconditional laws are tight along that subsequence, they
converge there in total variation to $\nu$.
\end{theorem}
\begin{proof}
\emph{Necessity.}
Start with a sequence along which the conditional laws converge.
By \eqref{eq:critdiv} all but $o(1)$ of their mass lies in the fixed
finite set $\{1,\ldots,\lfloor A\rfloor\}$, so pointwise convergence
and total variation convergence are equivalent here. For each
integer $1\le d\le A$, successively pass to a subsequence where
$n_d$ is constant or tends to infinity. There are finitely many
extractions, and the limiting law remains the same.
Let $D$ be the least common multiple of the levels with constant degree.
This set is nonempty since $n_1=1$. By \cref{lem:split} the
degree $n_D$ is bounded by the product of these constant degrees.
The rank estimate used in \cref{thm:critical} implies
$D\in\mathcal D_{A,c}$. The levels of constant degree in the indicated
range are exactly the divisors of $D$ by field inclusion.
Select one tuple $\mathbf b$ on this subsequence. At levels dividing
$D$, its degrees agree with the constant degrees.
By \cref{lem:ind} and \eqref{eq:critdensity}, the conditional
divisibility frequencies at every fixed level $d\le A$ are
$1/n_d+o(1)$. They tend to zero when $d\nmid D$.
If $1\le t\le A$ and $t\nmid D$, the probability that $J_p=t$
is bounded by the probability that $t\mid J_p$ on the same conditional
sample, so the limit is supported on the divisors of $D$. For
$d\mid D$ the limiting divisibility frequencies are those in
\eqref{eq:coredegree}. Finite inversion identifies the limiting
conditional law as $\nu_{\mathbf b,D}$.

\smallskip\noindent
\emph{Realization.}
Fix $D\in\mathcal D_{A,c}$ and a tuple $\mathbf b$ of length
$|\mathbf b|$, and put $r=\lfloor cL/\ell\rfloor$. Choose the
first $r-|\mathbf b|$ primes $u_j$ dividing none of the entries of
$\mathbf b$ and append $u_j^D$ to $\mathbf b$.
The independence follows by valuations at $u_j$. For $D<A$ the
height condition holds since $u_j\ll_{c,\mathbf b} L$.
For $D=A$ one has $c\le1$ and $\pi(L)-L/\ell\to\infty$, so all
the required primes can be taken at most $L$. For $d\mid D$ the
radicals appended at level $d$ are rational. For fixed $d\nmid D$
the valuation vector of $u_j^D$ at the appended primes is $D$
times the $j$th coordinate vector. Modulo $d$ each has order
$d/\gcd(d,D)>1$, and the coordinates vary independently. Hence
\[
 m_d\ \ge\ (d/\gcd(d,D))^{r-|\mathbf b|}.
\]
Thus $n_d\to\infty$ for these $d$ by \eqref{eq:rad}. The conditional
law just proved gives the full limit.

\smallskip\noindent
\emph{Loss of mass.}
Finally assume that the conditional laws converge to
$\nu=\nu_{\mathbf b,D}$. For each fixed $d$, \cref{lem:ind,prop:small}
and \eqref{eq:critdensity} give
\[
 \Px(d\mid J_p\,\big|\,\mathcal S_x)
  =\frac{\varrho_c/n_d+o(1)}{\varrho_c+o(1)}
  =\frac1{n_d}+o(1)=\Px(d\mid J_p)+o(1).
\]
Thus for every $t\mid D$,
\begin{align*}
 \Px(\gcd(J_p,D)=t)
 &=\sum_{e\mid D/t}\mu(e)\Px(te\mid J_p)\\
 &=\Px(\gcd(J_p,D)=t\mid\mathcal S_x)+o(1)
 \longrightarrow\nu(t).
\end{align*}
The final limit uses that $\nu$ is supported on divisors of $D$. When $t\mid D$, the event $J_p=t$ is contained
in $\gcd(J_p,D)=t$, proving the upper bound in \eqref{eq:escaped}.
For fixed $t\nmid D$, the unconditional probability of $t\mid J_p$
tends to zero since no divisor of $D$ is a multiple of $t$.
For the lower bound, use
\[
 \Px(J_p=t)\ge\Px(\mathcal S_x)\Px(J_p=t\mid\mathcal S_x)
       =\varrho_c\nu(t)+o(1).
\]
Consequently every pointwise limit $\sigma$ of the unconditional
masses has $\sum_{t\mid D}\sigma(t)\ge\varrho_c$ and vanishes off the
divisors of $D$. At most $1-\varrho_c=1/(1+c)$ is lost. Under tightness,
for each $\varepsilon>0$ a fixed initial interval retains mass at
least $1-\varepsilon$ in the pointwise limit, whence
$\sum_{t\mid D}\sigma(t)=1$. By \eqref{eq:escaped} all
$\nu(t)-\sigma(t)$ are nonnegative, and their sum is zero.
Thus $\sigma=\nu$. Coordinate convergence on its finite support,
together with vanishing mass off that support, gives total variation
convergence.
\end{proof}

The possible obstruction at the critical scale is thus precise.
For a family with a convergent conditional law, proving tightness of
the unconditional indices would recover the entire law. For the
initial primes $\nu$ is the point mass at one. In that case tightness
is equivalent to generation for almost every prime at the prescribed
rank, so \eqref{eq:escaped} alone leaves the density-one question open.

\section{A leading constant for every growing length}
\label{sec:allshort}

For $r<3\ell$ the loss in \eqref{eq:shortinitial} comes from
discarding every odd prime $p$ for which a small odd prime
$q\le\exp(2\ell/r)$ divides $p-1$, and from the extra condition
modulo eight. A prime $q\mid p-1$ obstructs generation only if all
$r$ generators are $q$th powers modulo $p$. We shall bound this
smaller event by testing just the first $\lfloor\sqrt r\rfloor$
generators. A sieve on the primes passing this test recovers the
leading constant.

\begin{theorem}\label{thm:allshort}
For the first $r$ primes, whenever $r\to\infty$ and $r\le L/\ell$,
\[
 \Px(\kappa(p)\le r)\ \ge\ (1-o(1))\frac{r\ell}{L+r\ell}.
\]
In particular the bound in \eqref{eq:shortconstant} extends to the
whole range of \eqref{eq:shortinitial}.
\end{theorem}

This is a one-sided estimate. For instance, at $r\sim\log\ell$ the
right side is asymptotic to $\ell\log\ell/L$, whereas
\eqref{eq:shortinitial} gives a constant times $(\log\ell)^2/L$.

\subsection{A progression estimate in a varying field}
We follow the approach to Bombieri--Vinogradov with a splitting
condition in \cite{MMBV}. We prove the required uniformity in the
varying field below. For short conductors the single residue class $1$
lets us count primes splitting completely in a compositum. For long
conductors we apply a convolution identity on ideals and then the
large sieve over rational integers.

Assume throughout this subsection that $r\to\infty$ and $r\le3\ell$.
With the same sufficiently small constant $C_2$ as in the proof of
\cref{thm:shortinitial}, set
\[
 h=\lfloor\sqrt r\rfloor,\qquad Q=\exp(2\ell/r),\qquad
 U=C_2L/\ell .
\]
If $Q<2$ there are no small prime levels to consider. Otherwise fix
a prime $q\le Q$ and write
\[
 F=F_q=\QQ(\zeta_q),\quad E=T_{q,h},\quad
 f=[F:\QQ]=q-1,\quad n=[E:\QQ]=f q^h .
\]
The degree follows from \eqref{eq:qrank} since the first $h$ primes
are independent modulo rational $q$th powers, as seen from their
valuations. Put $B_{q,h}^{\rm ram}=q\prod_{i\le h}p_i$. Uniformly in $q$,
\[
 \log n\le\frac{2(h+1)\ell}{r}=o(\ell),\qquad
 \log(8B_{q,h}^{\rm ram})\ll1+\frac{\ell}{r}+h\log(2h)=o(\ell).
\]
The second bound uses the prime number theorem and $h\le\sqrt{3\ell}$.
Thus $q,f,n,B_{q,h}^{\rm ram}=L^{o(1)}$. The discriminants of the radical
polynomials and of $F$ show that every ramified prime of $E$ divides
$B_{q,h}^{\rm ram}$, hence lies below $U$ for large $x$. For each integer $d\ge1$
put
\[
 P_d=\sum_{\substack{x<p\le2x,\ p\equiv1\bmod d\\
                     p\ {\rm splits\ completely\ in}\ E}}\log p .
\]
We use $\mathcal R_q$ for the sieve level in the next lemma.

\begin{lemma}\label{lem:varyBV}
Put $\mathcal R_q=x^{1/(10000q)}$. There is a number $b_0$ equal to one or
to a prime greater than $U$ such that
\begin{equation}\label{eq:varyBV}
 \sum_{\substack{d\le \mathcal R_q,\ d\ {\rm squarefree}\\
        v\mid d\ \Rightarrow\ v>U\ (v\ {\rm prime})\\(d,b_0)=1}}
 \left|P_d-\frac{x}{n\varphi(d)}\right|
 \ll x L^{-10}.
\end{equation}
The estimate is uniform in $q$. The choice of $b_0$ may depend on
$q$ and $x$. The sum includes $d=1$.
\end{lemma}
\begin{proof}
Let $\mathcal R_0=\exp(L^{1/5})$. Since $q=L^{o(1)}$, we have
$\log \mathcal R_q=L/(10000q)\gg L^{1/5}$ and $\mathcal R_q>\mathcal R_0$ for large $x$.
We call $d$ admissible if it is squarefree, every prime divisor
exceeds $U$ and $(d,b_0)=1$. This condition is inherited by divisors.

\smallskip\noindent
\emph{Step 1. Small progression moduli and the exceptional prime.}
For every $d$ supported on primes greater than $U$, the intersection
of $E$ and $\QQ(\zeta_d)$ is unramified at every finite prime. It is
$\QQ$ by Minkowski's discriminant bound, as in the proof of
\cref{lem:ind}. Write $E(d)=E(\zeta_d)$. Both fields are Galois over
$\QQ$, so
\[
 [E(d):\QQ]=n\varphi(d),\qquad
 \Gal(E(d)/F)\simeq\Gal(E/F)\times(\ZZ/d\ZZ)^\times .
\]
In particular $E(d)/F$ is abelian. The second component of the
Frobenius of an ideal coprime to $d$ is its norm modulo $d$.
The corresponding characters have finite conductor dividing
$d\mathcal O_F$ by the ray class argument in the proof of
\cref{lem:ind}. Thus the maximum finite conductor norm
$\mathcal Q_{E(d)/F}$ satisfies
\[
 \log\mathcal Q_{E(d)/F}
 \le \log\mathcal Q_{q,h}+f\log d
 \ll q\log q+q^2 h\log(2h)+f\log d
\]
by \eqref{eq:manycond}. With $\Delta_F$ the absolute discriminant,
put $\mathcal H_d=\Delta_F\mathcal Q_{E(d)/F} f^f$. For $d\le \mathcal R_0$ this gives
$\log(\mathcal H_d3^f)\le L^{1/5+o(1)}$.

For these $d$, the interval $(1-L^{-1/3},1)$ lies in the real part
of the zero-free region with at most one exception in
\cite[Theorem~3.1]{TZ}, since $L^{-1/3}\log(\mathcal H_d3^f)=o(1)$.
A zero there is simple. The field $E(d)$ is Galois over $\QQ$,
so the descent used in the proof of \cref{prop:small} puts the zero
in a primitive quadratic Dirichlet $L$-function. Its conductor
divides $8B_{q,h}^{\rm ram} d$ since the odd prime factors of a fundamental
discriminant occur only to the first power. We have $8B_{q,h}^{\rm ram} d<\mathcal R_0^2$.

Apply Landau--Page in the form of \cite[Lemma~7.1]{FGKMT} at
conductor bound $\mathcal R_0^2$. Since $L^{-1/3}\log(\mathcal R_0^2)=o(1)$, at most
one primitive character of conductor at most $\mathcal R_0^2$ has a zero
in this interval. If its conductor has a prime divisor above $U$,
choose one such divisor as $b_0$. Otherwise take $b_0=1$, including
when there is no such character. Any remaining exceptional character
for admissible $d$ would have conductor dividing $8B_{q,h}^{\rm ram}=L^{o(1)}$,
since all prime factors of $d$ exceed $U$. This contradicts the lower
bound for the exceptional conductor in the cited lemma, which is
$\gg (\log \mathcal R_0)^2/(\log\log \mathcal R_0)^4\gg L^{2/5}/\ell^4$.

For admissible $d\le \mathcal R_0$, apply \cite[Theorem~1.4]{TZ} to the
identity class in $\Gal(E(d)/\QQ)$ with abelian subgroup
$\Gal(E(d)/F)$. For $x\le y\le2x$ the size hypothesis follows from
$\log \mathcal H_d=o(L)$. The two exponential errors in relative size are
bounded by
\[
 \exp(-L^{4/5-o(1)})+\exp(-L^{1/2-o(1)}),
\]
using $\log y/\log \mathcal H_d$ and $\sqrt{(\log y)/f}$, respectively.
A possible real-zero term has relative size $O(\exp(-L^{2/3}))$,
since its zero is at most $1-L^{-1/3}$. Let $\Pi_d(y)$ count primes
up to $y$ splitting completely in $E(d)$. The resulting estimate is
\[
 \Pi_d(y)=\frac{\Li(y)}{n\varphi(d)}
       +O\left(\frac{y e^{-L^{2/5}}}{n\varphi(d)\log y}\right).
\]
On $(x,2x]$ the splitting condition in $E(d)$ is exactly the one in
$P_d$. In
\[
 P_d=[\Pi_d(y)\log y]_{x}^{2x}
           -\int_x^{2x}\Pi_d(y)\,\frac{dy}{y},
\]
the main term is $\int_x^{2x}\log y\,d\Li(y)/(n\varphi(d))$.
Consequently
\begin{equation}\label{eq:varyshort}
 P_d=\frac{x}{n\varphi(d)}
       \left(1+O\left(e^{-L^{2/5}}\right)\right)
       \qquad(d\le \mathcal R_0\text{ admissible}).
\end{equation}

\smallskip\noindent
\emph{Step 2. From prime counts to primitive character sums.}
All ideals below are nonzero integral ideals of $\mathcal O_F$.
Write $\Nm$ for their absolute norm. For a character $\eta$ of
$\Gal(E/F)$ use its Hecke character on ideals coprime to
$B_{q,h}^{\rm ram}\mathcal O_F$, extended by zero on the remaining ideals.
The ideal von Mangoldt function $\Lambda_F$ equals $\log\Nm\mathfrak p$
on powers $\mathfrak p^a$ of a prime ideal, $a\ge1$, and is zero
elsewhere. Define
\[
 c_E(j)=\frac1n\sum_\eta
 \sum_{\Nm\mathfrak a=j}\Lambda_F(\mathfrak a)\eta(\mathfrak a),
 \qquad
 R_m=\sum_{\psi\bmod m}^{*}\sum_{x<j\le2x}c_E(j)\psi(j).
\]
The star denotes primitive Dirichlet characters, with the trivial
character included at $m=1$. For a rational prime $p$ in the
interval, degree-one primes over $p$ occur precisely when $p$ splits
in $F$, in which case there are $f$ of them. Their Frobenius
elements in $\Gal(E/F)$ are conjugate over $\QQ$. The sum over
$\eta$ equals $q^h$ if the Frobenius is trivial and zero otherwise.
Hence $c_E(p)=(\log p)\mathbf1_{p\ {\rm splits\ in}\ E}$, because
$fq^h=n$. For $j=v^a$ with $v$ a rational prime, each prime ideal
above $v$ of residue degree $e\mid a$ contributes at most
$e\log v/f$, and the sum of these degrees is at most $f$.
Thus $|c_E(v^a)|\le\log v$, and $c_E$ vanishes off prime powers.

For $d\le \mathcal R_q<x$, character orthogonality gives the indicator of
$p\equiv1\bmod d$ on $p>x$. Each character modulo $d$ is induced by
exactly one primitive character of conductor $m\mid d$, with identical
values on these primes. Extending the prime sum to all integers costs
at most $\sum_{a\ge2,\,v^a\le2x}\log v\ll\sqrt x L^2$ per character,
where $v$ ranges over primes. There are $\varphi(d)$ characters before
normalization. We obtain
\[
 P_d=\frac{1}{\varphi(d)}\sum_{m\mid d}R_m+O(\sqrt x L^2).
\]
For admissible $m\le \mathcal R_0$, multiply by $\varphi(d)$ and invert over
$d\mid m$. Using \eqref{eq:varyshort} and
$\sum_{d\mid m}\mu(m/d)=\mathbf1_{m=1}$ gives
\begin{align*}
 R_m&=\sum_{d\mid m}\mu(m/d)\varphi(d)P_d+O(\mathcal R_0^2\sqrt x L^2)\\
 &=\mathbf1_{m=1}\frac{x}{n}
     +O\left(\mathcal R_0 x e^{-L^{2/5}}+\mathcal R_0^2\sqrt x L^2\right)
 =\mathbf1_{m=1}\frac{x}{n}+O(x e^{-L^{1/3}}).
\end{align*}
The inequalities $\varphi(mk)\ge\varphi(m)\varphi(k)$ and
$k/\varphi(k)\ll\log(2k)$ give
\[
 \sum_{\substack{d\le \mathcal R_q\\m\mid d}}\frac1{\varphi(d)}
 \le\frac1{\varphi(m)}\sum_{k\le \mathcal R_q/m}\frac1{\varphi(k)}
 \ll\frac{L^2}{\varphi(m)} .
\]
The prime-power errors summed over $d$ and the short-conductor errors
therefore cost
$O(\mathcal R_q\sqrt x L^2+xL^4e^{-L^{1/3}})=o(xL^{-10})$.
The contribution of the remaining $R_m$ is bounded by $O(L^2)$ times
the sum of $|R_m|/\varphi(m)$ over admissible $m>\mathcal R_0$ up to $\mathcal R_q$.
Thus it suffices to prove
\begin{equation}\label{eq:varylong}
 \sum_{\substack{\mathcal R_0<m\le \mathcal R_q\\m\ {\rm admissible}}}
          \frac{|R_m|}{\varphi(m)}\ll xL^{-13}.
\end{equation}

\smallskip\noindent
\emph{Step 3. Cancellation in a sum over unrestricted ideals.}
Fix $\eta$ and a primitive character $\psi$ modulo an admissible
$m\in(\mathcal R_0,\mathcal R_q]$. Set $\xi(\mathfrak a)=\eta(\mathfrak a)\psi(\Nm\mathfrak a)$.
On ideals coprime to $mB_{q,h}^{\rm ram}$ this is the character $(\eta,\psi)$ of
the direct product in Step 1 with $d=m$. Since $m>1$ and $\psi$ is
primitive, it is nonprincipal. Its primitive Hecke character $\xi^*$
has finite conductor $\mathfrak f$ satisfying
$\log(\Delta_F\Nm\mathfrak f)\le L^{o(1)}+f\log m$.
We claim that, uniformly for $x^{3/4}\le T\le2x$,
\begin{equation}\label{eq:idealcancel}
 \left|\sum_{\Nm\mathfrak a\le T}\xi(\mathfrak a)\right|
 \ll T x^{-1/(400q)}.
\end{equation}

For a Hecke character $\chi$, $L(s,\chi)$ denotes the continuation
of $\sum_{\mathfrak a}\chi(\mathfrak a)(\Nm\mathfrak a)^{-s}$,
initially on $\Re s>1$. The primitive Hecke $L$-function
$L(s,\xi^*)$ here is entire. The Euler product bounds
its modulus on $\Re s=3/2$ by $\zeta(3/2)^f$. On $s=-1/2+it$ the
functional equation \cite[Section~2]{TZ} introduces the factor
$(\Delta_F\Nm\mathfrak f)^{1/2-\Re s}=\Delta_F\Nm\mathfrak f$.
For each of its $f$ real gamma factors, counted with multiplicity,
Stirling's formula bounds the quotient of the reflected factor by
the original one by $C(2+|t|)$ with absolute $C$. For bounded $t$
this follows by continuity for the two possible parities.
Applying the Phragm\'en--Lindel\"of principle to
$L(s,\xi^*)/(s+2)^f$ gives throughout $-1/2\le\Re s\le3/2$
\[
 |L(s,\xi^*)|\le C_1^f\Delta_F\Nm\mathfrak f\,(2+|t|)^f
\]
with absolute $C_1$. The completed function has finite order, so
the growth condition in the strip is satisfied. Let $L(s,\xi)$
denote the series with the factors over $mB_{q,h}^{\rm ram}$ removed. For
$\Re s\ge3/4$ each extra Euler polynomial has modulus at most two.
There are at most $f$ prime ideals above each rational prime.
Writing $\omega(a)$ for the number of distinct prime factors of $a$,
the multiplier is bounded by
$2^{f\omega(mB_{q,h}^{\rm ram})}\le (mB_{q,h}^{\rm ram})^f\le\exp(f\log m+L^{o(1)})$.

Put $\theta=x^{-1/(100q)}$ and $k=2f+2=2q$.
Let $W$ be a cutoff equal to one on $[0,1]$, zero from $1+\theta$
onwards and between zero and one everywhere. Convolving the indicator
of $(-\infty,1]$ with $k+2$ copies of the uniform probability density
on $[0,\theta/(k+2)]$ gives such a function in $C^k$ with
$\|W^{(j)}\|_\infty\le (Ck/\theta)^j$ for $1\le j\le k$.
Indeed the distributional derivative of each differentiated copy
has total variation $2(k+2)/\theta$. For $s=\sigma+it$ with
$3/4\le\sigma\le3/2$, integration by parts gives
\[
 \widehat W(s):=\int_0^\infty W(u)u^{s-1}\,du
   =\frac{(-1)^k\int_1^{1+\theta}W^{(k)}(u)u^{s+k-1}\,du}
          {s(s+1)\cdots(s+k-1)} .
\]
Each denominator factor is $\gg 2+|t|$ and $u\le2$ in the numerator.
Increasing the absolute constant $C$ gives
$|\widehat W(s)|\le (Ck/\theta)^k(2+|t|)^{-k}$.

By Mellin inversion and a shift from $\Re s=3/2$ to $3/4$,
\[
 \sum_{\mathfrak a}\xi(\mathfrak a)W(\Nm\mathfrak a/T)
 =\frac1{2\pi i}\int_{\Re s=3/4}L(s,\xi)\widehat W(s)T^s\,ds.
\]
There are no poles. The bounds above give decay $(2+|t|)^{f-k}$
on both horizontal segments, with $k-f\ge3$. The new integral is
\[
 \ll T^{3/4}\exp\!\left(2f\log \mathcal R_q+k\log(1/\theta)+L^{o(1)}\right)
 \ll T^{3/4}x^{1/25}.
\]
Indeed $2f\log \mathcal R_q\le L/5000$, $k\log(1/\theta)=L/50$, and
$k\log(Ck)=L^{o(1)}$.

To remove the weight, let $\tau_b(j)$ count ordered factorizations
of $j$ into $b$ positive integers. The number of ideals of norm $j$
is at most $\tau_f(j)$. At each rational prime this follows by
dominating each factor $(1-X^e)^{-1}$ for a residue degree $e$
coefficientwise by $(1-X)^{-1}$, and there are at most $f$ factors.
For $Y\ge1$,
\[
 \sum_{j\le Y}\tau_b(j)^2\le\sum_{j\le Y}\tau_{b^2}(j)
 \le Y(1+\log Y)^{b^2-1}.
\]
For the first inequality, a pair of vectors of nonnegative exponents
with the same sum occurs as the row and column sums of an integral
nonnegative $b$ by $b$ matrix. To construct one, fill each row
successively using the remaining column capacities. Distinct pairs
give distinct matrices. Multiplicativity proves the pointwise bound.
For the second inequality fix all but the last factor and sum their
reciprocals. Cauchy--Schwarz now bounds the smoothing error by
\[
 \sum_{T<j\le(1+\theta)T}\tau_f(j)
 \le (T\theta+1)^{1/2}
      \big(2T(1+\log(2T))^{f^2-1}\big)^{1/2}
 \ll T\theta^{1/2}\exp(O(f^2\ell)).
\]
Here $T\theta\to\infty$ and $f^2\ell=L^{o(1)}=o(L/q)$.
Consequently this error is $\ll T x^{-1/(400q)}$.
The same holds for the integral since
$T^{-1/4}x^{1/25}\le x^{-3/16+1/25}$. This proves
\eqref{eq:idealcancel}. On $(T,2T]$ with $x^{3/4}\le T\le x$,
partial summation allows a weight $\log\Nm\mathfrak a$ at an
additional cost $O(L)$.

\smallskip\noindent
\emph{Step 4. Convolution and the terms with a free ideal.}
For functions on ideals write
$(a*b)(\mathfrak c)=\sum_{\mathfrak u\mathfrak v=\mathfrak c}
 a(\mathfrak u)b(\mathfrak v)$.
Let $\mathbf1$ be the constant function, $\mu_F$ its convolution
inverse and $\mathcal L(\mathfrak a)=\log\Nm\mathfrak a$. A subscript
$\le W_0$ or $>W_0$ restricts the norm, with $W_0=x^{1/8}$.
Unique factorization of ideals gives
$\mathcal L=\mathbf1*\Lambda_F$.
Split $\mu_F$ at $W_0$ in $\Lambda_F=\mu_F*\mathcal L$.
In the term with $\mu_{F,>W_0}$ use
$\mathcal L=\mathbf1*(\Lambda_{F,\le W_0}+\Lambda_{F,>W_0})$ and
$\mu_{F,>W_0}*\mathbf1=\mathbf1_{\{\mathcal O_F\}}-\mu_{F,\le W_0}*\mathbf1$.
The resulting form of Vaughan's identity on ideals is
\begin{align*}
 \Lambda_F={}&\mu_{F,\le W_0}*\mathcal L+\Lambda_{F,\le W_0}
  -\mu_{F,\le W_0}*\mathbf1*\Lambda_{F,\le W_0}\\
 &+(\mu_{F,>W_0}*\mathbf1)*\Lambda_{F,>W_0}.
\end{align*}
Insert this identity into the sum of $\Lambda_F(\mathfrak a)\xi(\mathfrak a)$
over $x<\Nm\mathfrak a\le2x$. The second term vanishes. In the first
and third terms fix the restricted factors, of combined norm $w\le
W_0^2=x^{1/4}$. The remaining ideal has norm in $(x/w,2x/w]$.
Complete multiplicativity of $\xi$ permits us to sum this factor
first, at cost $O((x/w)Lx^{-1/(400q)})$ by Step 3. Moreover
\[
 \sum_{\Nm\mathfrak a\le W_0}\frac1{\Nm\mathfrak a}
 \le\sum_{j\le W_0}\frac{\tau_f(j)}j
 \le (1+\log W_0)^f .
\]
There are at most two restricted factors and at most one further
logarithmic weight. Their total contribution per $\xi$ is therefore
\[
 \ll x^{1-1/(400q)}L^2(1+\log W_0)^{2f}
 \ll x^{1-1/(500q)},
\]
since $f\ell=o(L/q)$. The sum over $\eta$ has weight $q^h/n=1/f$.
There are at most $\varphi(m)$ primitive characters modulo $m$.
After the division in \eqref{eq:varylong} the sum over the moduli
is $\ll \mathcal R_q x^{1-1/(500q)}=x^{1-19/(10000q)}\ll xL^{-20}$.

\smallskip\noindent
\emph{Step 5. The bilinear term.}
In the last convolution, fix $\eta$ and group ideals of equal norm.
For each integer $u$ let $a_u$ be the sum of
$(\mu_{F,>W_0}*\mathbf1)(\mathfrak u)\eta(\mathfrak u)$ over ideals
of norm $u$. Define $b_v$ by summing
$\Lambda_{F,>W_0}(\mathfrak v)\eta(\mathfrak v)$ over ideals of
norm $v$. Both coefficients vanish for norms at most $W_0$.
The ideal count in Step 3 and
$\sum_{j\mid u}\tau_f(j)\tau_f(u/j)=\tau_{2f}(u)$ give
$|a_u|\le\tau_{2f}(u)$ and $|b_v|\ll L\tau_f(v)$ in the range at hand.
The remaining sum is
\[
 \sum_{x<uv\le2x}a_u b_v\psi(u)\psi(v).
\]
For $T>0$ put $\mathcal I_T=(T,2T]\cap\ZZ$.
Subdivide into blocks $u\in\mathcal I_M$, $v\in\mathcal I_N$. A contributing block has
$M,N\gg x^{1/8}$ and $MN\asymp x$. The divisor bounds in Step 3 show
\[
 \sum_{u\in\mathcal I_M}|a_u|^2\le M\exp(O(f^2\ell)),\qquad
 \sum_{v\in\mathcal I_N}|b_v|^2\le N\exp(O(f^2\ell)).
\]

For a block $P<m\le2P$ of moduli, the multiplicative large sieve
for any coefficients $c_u$ gives
\[
 \sum_{P<m\le2P}\sum_{\psi\bmod m}^{*}
 \left|\sum_{u\in\mathcal I_M}c_u\psi(u)\right|^2
 \ll(M+P^2)\sum_{u\in\mathcal I_M}|c_u|^2 .
\]
Indeed put $S(t)=\sum_{u\in\mathcal I_M}c_u e^{2\pi iut}$. The primitive
Gauss sum formula, followed by extending the sum of nonnegative
squares to all characters and using orthogonality, bounds the inner
character sum by
$\varphi(m)m^{-1}\sum_{a\bmod m,\,(a,m)=1}|S(a/m)|^2$.
Reduced fractions of denominator at most $2P$ are spaced by at least
$1/(4P^2)$ modulo one. The additive large sieve \cite{MV} proves
the displayed estimate.

To separate the condition on $uv$, put $\sigma_0=1/L$,
$Y_1=\lfloor x\rfloor+1/2$, $Y_2=\lfloor2x\rfloor+1/2$ and
$T_0=x^8$. For $Y=Y_1,Y_2$, truncated Perron inversion gives
\[
 \mathbf1_{uv<Y}=\frac1{2\pi i}
  \int_{\sigma_0-iT_0}^{\sigma_0+iT_0}
          \left(\frac{Y}{uv}\right)^s\frac{ds}{s}+O(x^{-7}).
\]
In fact $uv\asymp x$ on the whole block, $|Y-uv|\ge1/2$ and
$|\log(Y/(uv))|\gg1/x$. Integration by parts in either tail gives
an error $O((Y/(uv))^{\sigma_0}/(T_0|\log(Y/(uv))|))$. Subtract the
two integrals. Their factors $Y^{\sigma_0}$ are bounded and
$\int_{-T_0}^{T_0}|\sigma_0+it|^{-1}dt\ll L$.
For each $t$, use Cauchy--Schwarz over $m,\psi$ and the two large
sieve estimates with coefficients $a_u u^{-\sigma_0-it}$ and
$b_v v^{-\sigma_0-it}$. These multipliers have modulus at most one.
Since $1/\varphi(m)\ll L/P$ for $m\in\mathcal I_P$, the contribution to
\eqref{eq:varylong} of these three blocks is bounded by
\[
 \ll\frac{L^2}{P}\sqrt{(M+P^2)(N+P^2)MN}\exp(O(f^2\ell))
       +O(x^{-4})
 \ll\frac{x}{P}\exp(O(f^2\ell)).
\]
Here $P\le \mathcal R_q$, so $P^2\le x^{1/(5000q)}\ll\min(M,N)$.
For the truncation errors, the absolute coefficient sum on a block
is $\ll x\exp(O(f^2\ell))$ by Cauchy--Schwarz. The total weight
of all characters after normalization is at most $\mathcal R_q$, giving the
claimed $O(x^{-4})$ bound. All estimates are uniform in $\eta$, and
its total normalized weight is $1/f\le1$. Finally $P\ge \mathcal R_0/2$.
Summing over $O(L^3)$ blocks costs at most
\[
 x\exp\{-L^{1/5}+O(f^2\ell+\ell)\}\ll xL^{-20},
\]
since $f^2\ell=L^{o(1)}$. This proves \eqref{eq:varylong} and hence
\eqref{eq:varyBV}.
\end{proof}

\subsection{Sifting the splitting primes}
The available progression level decreases with $q$. A shorter
sifting range costs a factor at most linear in $q$, which is
absorbed by the degree of the field obtained from $h$ radicals.

\begin{proof}[Proof of \cref{thm:allshort}]
For $r\ge3\ell$ the conclusion is \eqref{eq:shortconstant}.
For $r<3\ell$, take $U,Q,h$ as in \cref{lem:varyBV} and
$V_1=r\ell^3\exp(L/r+\sqrt{L/r})$ as in the proof of
\cref{thm:shortinitial}. Let $\mathcal S'_x$ denote the primes
$x<p\le2x$ such that no prime in $(U,V_1]$ divides $p-1$.
Repeat the sieve in the proof of \cref{thm:shortinitial} using just
the primes in $(U,V_1]$ and imposing no condition modulo eight.
Its level is $x^{1/3}$ and $\log V_1=o(L)$ by \eqref{eq:v1size}.
Consequently
\begin{align*}
 \Px(\mathcal S'_x)
   &=(1+o(1))\prod_{U<v\le V_1,\ v\ {\rm prime}}
        \left(1-\frac{1}{v-1}\right)+O(L^{-4})\\
   &=(1+o(1))\frac{\log U}{\log V_1}
     =(1+o(1))\frac{r\ell}{L+r\ell}.
\end{align*}
The second line follows from Mertens' product estimate,
$\log U\sim\ell$, \eqref{eq:v1size} and $L^{-4}=o(r\ell/L)$.
The ranges $Q<q\le U$ and $q>V_1$ for prime divisors of $J_p$
together cost $o(r/L)$ by the estimates in the same proof.
On $\mathcal S'_x$ the range $U<q\le V_1$ is absent since $J_p\mid p-1$.

For each prime $q\le Q$, the event $q\mid J_p$ implies splitting
in $E$ by \cref{lem:split} applied to the first $h\le r$ generators.
Set $z_q=\min(V_1,\mathcal R_q^{1/\sqrt r})$. Since
$\log V_1\ge L/r$, $\log \mathcal R_q=L/(10000q)$, $q=L^{o(1)}$ and
$r\le3\ell$, we have $z_q>U$ and $\log \mathcal R_q/\log z_q\ge\sqrt r$.
To count an upper bound, retain the condition of splitting in $E$
and exclude from $p-1$ the primes $U<v\le z_q$ other than $b_0$.
Give each such splitting prime $p$ the weight $\log p$.
The unsifted main term is $x/n$. The sieve density is $1/(v-1)$
on the chosen primes and zero elsewhere. Indeed for every squarefree
$d$ supported on them, the sum with $d\mid p-1$ is $P_d$.
Thus \eqref{eq:varyBV} bounds the total absolute remainder at
level $\mathcal R_q$ by $O(xL^{-10})$. The dimension-one bound from the
proof of \cref{thm:shortinitial} persists when primes are omitted.
The fundamental lemma \cite[Lemma~17 and Corollary~19]{TaoFL}
therefore yields
\[
 \sum_{\substack{p\in\mathcal S'_x\\q\mid J_p}}\log p
 \ll \frac{x}{n}\prod_{\substack{U<v\le z_q,\ v\ {\rm prime}\\v\ne b_0}}
     \left(1-\frac1{v-1}\right)+xL^{-10}.
\]
Omitting $b_0$ costs at most a factor $1+O(1/U)$. Mertens' estimate
bounds the product by $O(\log U/\log z_q)$. Since $\log p\ge L$
and $N_x\sim x/L$, we deduce
\begin{align*}
 \Px(\mathcal S'_x,\ q\mid J_p)
 &\ll \frac{\log U}{n}
      \max\left(\frac1{\log V_1},\frac{\sqrt r}{\log \mathcal R_q}\right)+L^{-10}\\
 &\ll \frac{r\ell}{L}\frac{1+q/\sqrt r}{(q-1)q^h}+L^{-10}.
\end{align*}
For $h\ge2$, the sum of the displayed fractions involving $q$ is
at most $3\sum_{j\ge2}j^{-h}\le3(2^{-h}+2^{1-h}/(h-1))$.
This tends to zero with $h$, and $QL^{-10}=o(r\ell/L)$.
The union bound over the three possible ranges gives
$\Px(\mathcal S'_x,J_p>1)=o(r\ell/L)$. Subtract this from
$\Px(\mathcal S'_x)$, using $r\ell/L\le1$ and
$J_p=1$ exactly when $\kappa(p)\le r$.
\end{proof}

\section{Generation from a zero-free half-plane at prime levels}
\label{sec:weakzero}

We return to the uniform distribution on all primes $x<p\le 2x$.
For a number field $E$ write $\zeta_E$ for its Dedekind zeta
function. Fix $0<\delta\le1/2$. A zero-free width $\delta$ for $E$
will mean that $\zeta_E(s)$ has no zeros in $\Re s>1-\delta$.
We use this assumption on the fields specified in each statement.

For an integer $a\ge2$ and a prime $q$ let
$H(a,q)=\QQ(\zeta_q,a^{1/q})$. Let $B(a,q;x)$ count the primes in
$(x,2x]$ splitting completely in $H(a,q)$. Our first input is the
estimate
\begin{equation}\label{eq:Iupper}
 B(a,q;x)\ll_\delta \frac{x}{q(q-1)L}+x^{1-\delta}L .
\end{equation}
When \eqref{eq:Iupper} is assumed for a family, the implied constant
is uniform over the indicated pairs $(a,q)$ and over $x$.

\begin{proposition}\label{prop:Iwidth}
For $2\le a\le L^A$, $q\le x$ prime and $a$ not a rational $q$th
power, \eqref{eq:Iupper} follows if $\zeta_{H(a,q)}(s)$ has no zero
in $\Re s>1-\delta$. Here $x$ is sufficiently large in terms of $A$.
\end{proposition}
\begin{proof}
Write $E=H(a,q)$ and $n=[E:\QQ]$. As the class of $a$ in
$\QQ^\times/(\QQ^\times)^q$ is nontrivial, \eqref{eq:qrank} gives
$n=q(q-1)$. The extension $E/F_q$ has degree $q$. The discriminant
of $X^q-a$ has absolute value $q^q a^{q-1}$, and the relative
discriminant ideal divides the principal ideal generated by that
integer. Its absolute norm is therefore at most
$(q^q a^{q-1})^{q-1}$. The discriminant tower formula gives
\[
 \frac{\log\Delta_E}{n}
 \le\frac{\log\Delta_{F_q}}{q-1}
      +\frac{q\log q+(q-1)\log a}{q}
 \le 2\log q+\log a\le 3L,
\]
using $\Delta_{F_q}=q^{q-2}$ and $A\ell\le L$ for large $x$.

The identity-class specialization of Frei, Sofos and
Widmer \cite[Theorem~1.1]{FSW} for any Galois extension $E/\QQ$
of degree $n$ with zero-free width $\delta$ is
\begin{equation}\label{eq:Ifsw}
 \left|\pi_1(y,E)-\frac{\Li(y)}{n}\right|
 \ll y^{1-\delta}\left(\frac{\log\Delta_E}{\delta n}+\log y\right)
 \qquad(y>2).
\end{equation}
The implied constant is absolute. Indeed, the identity class has
size one, and $n^{-1}\log(\Delta_E^{1/\delta}y^n)$ is the factor
in parentheses. Since $E=H(a,q)$ is the splitting field of
$X^q-a$, we may apply \eqref{eq:Ifsw} at $y=2x$. Now
$B(a,q;x)\le\pi_1(2x,E)$ and $\Li(2x)\ll x/L$, proving
\eqref{eq:Iupper}.
\end{proof}

\begin{theorem}\label{thm:Iwidth}
Assume that there is a fixed $q_0$ such that \eqref{eq:Iupper}
holds for $a=2$ and every prime $q_0<q\le x^{\delta/2}$ for all
sufficiently large $x$. Then uniformly in integers $r\ge1$,
\begin{equation}\label{eq:Iquant}
 \Px(\kappa(p)>r)\ll_\delta 2^{-r}+\frac1L .
\end{equation}
In particular, for every integer-valued $r(p)\to\infty$, the primes
with $\kappa(p)\le r(p)$ have relative density one.
\end{theorem}
\begin{proof}
Set $r_0=\lfloor L/\ell\rfloor$. For $r>r_0$, failure at length
$r$ implies failure at $r_0$ and $2^{-r_0}=o(1/L)$, so it suffices
to treat $r\le r_0$. The prime number theorem gives $p_{r_0}\sim L$.
Thus the first $r$ primes satisfy \eqref{eq:tuple} with $A=2$.
For this tuple, $\kappa(p)>r$ is equivalent to $J_p>1$, hence to
the existence of a prime $q\mid J_p$. Every sum over $q$ below is
over primes. Put $k=\lceil4/\delta\rceil$. For $r<k$ the bound
$1\le 2^k 2^{-r}$ suffices. We may assume $k\le r\le r_0$.

Take $U=C_2L/\ell$ as in \eqref{eq:criticalUV}, decreasing $C_2$
if needed. For $q\le U$ put $h_q=\min(r,\lceil 3\ell/\log q\rceil)$.
If $q\mid J_p$, the prime $p$ splits completely in $T_{q,h_q}$ by \cref{lem:split}. Its degree is $(q-1)q^{h_q}$
by \eqref{eq:qrank}, since the first $h_q$ primes give independent
valuation columns modulo $q$.

We check the size restriction of \eqref{eq:tzab} as in the proof of
\cref{thm:shortinitial}. For $q\le L^{1/3}$, \eqref{eq:manycond}
with $h_q=O(\ell)$ yields
$\log\mathcal Q_{q,h_q}\ll L^{2/3}\ell\log(2\ell)=o(L)$. For
$q>L^{1/3}$ one has $h_q\le9$. The product of the individual
conductors then gives
$\log\mathcal Q_{q,h_q}\le \sum_{i\le h_q}(q\log q+(q-1)\log p_i)
\ll q\log q$. In both cases the cyclotomic terms are
$O(q\log q)=O(C_2L)$, so $2x$ exceeds the required threshold
for sufficiently small fixed $C_2$. By the union bound and
\eqref{eq:tzab},
\begin{align*}
 \Px(\exists q\le U:\ q\mid J_p)
 &\ll\sum_{q\le U}\frac{1}{(q-1)q^{h_q}}\\
 &\le \sum_{q\ge2}\frac{1}{(q-1)q^r}
          +L^{-3}\sum_{q\le U}\frac{1}{q-1}
 \ll 2^{-r}+L^{-3}\log\ell .
\end{align*}
Indeed, either $h_q=r$ or $q^{h_q}\ge e^{3\ell}=L^3$.
For the first sum, $(2/q)^r\le 2/q$ gives the constant
$\sum_{j\ge2}2/(j(j-1))=2$ after factoring out $2^{-r}$.
For the second, $1/(q-1)\le2/q$ and the reciprocal-prime estimate
give $O(\log\log U)=O(\log\ell)$.

For $U<q\le x^{\delta/2}$ the condition $q\mid J_p$ implies
complete splitting in $H(2,q)$, regardless of $r$.
For large $x$ we have $U>q_0$. Divide \eqref{eq:Iupper} by
$N_x\asymp x/L$ and sum at most $x^{\delta/2}$ errors. This costs
\[
 \ll_\delta \sum_{q>U}\frac{1}{q(q-1)}
       + x^{-\delta/2}L^2
 \ll_\delta \frac{1}{U\log U}+ x^{-\delta/2}L^2\ll_\delta L^{-1},
\]
where
$\sum_{q>U}1/(q(q-1))\le 4\int_U^\infty\pi(t)t^{-3}\,dt
\ll 1/(U\log U)$ and $U\log U\asymp L$.
Finally, a prime divisor $q>x^{\delta/2}$ forces $J_p>x^{\delta/2}$.
By Markov's inequality and \cref{lem:moment} at the fixed $k$,
\[
 \Px(J_p>x^{\delta/2})
 \le x^{-\delta/2}\Ex J_p
 \ll_\delta x^{-\delta/2}(1+\ell x^{1/k})
 \ll_\delta x^{-\delta/4}\ell=o(L^{-1}).
\]
Here $1/k\le\delta/4$. Adding the three bounds proves
\eqref{eq:Iquant}.

For variable $r(p)$ take the minimum on each dyadic interval,
which tends to infinity. Given $\epsilon>0$, the exceptional
proportion is then at most $\epsilon$ in every sufficiently large
dyadic interval. Partition $(2,X]$ into intervals by successive
halving, with a bounded final remainder. The upper relative density
of the exceptional primes is at most $\epsilon$, as required.
\end{proof}

\begin{corollary}\label{cor:Iwidth}
At the critical scale of \cref{thm:critical}, suppose that for each
tuple there is an entry $a$ satisfying \eqref{eq:Iupper} uniformly
for $U<q\le V$ in \eqref{eq:criticalUV}. Then
\begin{align*}
 \Px(J_p\nmid D'_x)&\ll_{A,c,\delta}\ell^{-1},\\
 \Px(J_p=t)&=\sum_{e\mid D'_x/t}\frac{\mu(e)}{n_{te}}+o(1)
                        \qquad(t\mid D'_x).
\end{align*}
It suffices that the bound hold outside a set of prime levels
$\mathcal Q_x^{\rm exc}\subset (U,V]$ with
$\sum_{q\in\mathcal Q_x^{\rm exc}}1/q=O(1/\ell)$, with a uniform
implied constant. In this case the first error bound also depends
on that constant.
\end{corollary}
\begin{proof}
We may take $\mathcal Q_x^{\rm exc}=\varnothing$ when there are
no exceptional levels. Since $r\ell/L\to c$, we have
\[
 \log V=\log r+3\log\ell+L/r=(1+1/c+o(1))\ell.
\]
In particular $V<x^{1/2}$ for large $x$. For $q>U$ we have
$\log a\le A\ell<q\log2$, excluding $q$th powers. By
\cref{lem:split}, $q\mid J_p$ requires splitting in $H(a,q)$.
Summing \eqref{eq:Iupper} over $U<q\le V$ outside the exceptional
set and dividing by $N_x$ costs
\[
 \ll_\delta \frac{1}{U\log U}+Vx^{-\delta}L^2
 \ll_{A,c,\delta} L^{-1}.
\]
For each exceptional $q$, Brun--Titchmarsh \cite{MV} gives
$\Px(q\mid J_p)\le\Px(p\equiv1\bmod q)\ll 1/q$ because
$\log(2x/q)\ge L/2$. Thus the entire interval $(U,V]$ costs
$O(1/\ell)$. The other estimates in the proof of
\cref{thm:critical} use the full sample before the final restriction
to $\mathcal S_x$. They cost $O_A(\ell^{-3})$ for excess prime powers
at $q\le\ell$, $O_A(\ell^{-1})$ for $\ell<q\le U$, and
$O_A(\ell^{-2})$ for $q>V$. This proves the first bound.
For $t\mid D'_x$,
\[
 \Px\bigl(\gcd(J_p,D'_x)=t\bigr)
   =\sum_{e\mid D'_x/t}\mu(e)\Px(te\mid J_p)
   =\sum_{e\mid D'_x/t}\frac{\mu(e)}{n_{te}}+o(1),
\]
by \eqref{eq:fixed} since $D'_x\le A$. Changing $\gcd(J_p,D'_x)$
to $J_p$ costs at most the first bound.
\end{proof}

In particular, a fixed zero-free width for the fields $H(2,q)$
at all sufficiently large prime levels suffices for
\cref{thm:Iwidth}, and for \cref{cor:Iwidth} when $2$ is an entry.
A common width for all $H(a,q)$ in \cref{prop:Iwidth} suffices
for the entire critical family. The qualitative density-one
conclusion for growing initial segments under GRH is already in
Pappalardi \cite[Proposition~5.1]{P97}. Here the hypothesis concerns
a single base and needs no information on the location of zeros
on or to the left of $1-\delta$. The assertions of
Cureton and Thorner \cite[Theorem~1.1]{CT} and Hu
\cite[Theorem~1.1]{Hu} would give respectively $\delta=1/32$
and $\delta=1/8$. In the latter case take the trivial representation,
whose $L$-function is the Dedekind zeta function. The results of
\cref{thm:allshort,thm:critical} are independent of these inputs.

\subsection{How far a splitting estimate gives exceptions}

There is a different use of a zero-free half-plane when seeking
infinitely many exceptions. It requires fields of growing rank.
For $q=2$ the construction is the classical one behind Montgomery's
lower bound for the least quadratic nonresidue
\cite[Theorem~13.5]{Mont71}. We record the range in terms of the
number of prime generators, including the logarithmic loss in the
transition to a relative error.

\begin{proposition}\label{prop:Iexceptions}
Fix a prime $q$ and $0<\delta\le1/2$. Let $J_p$ denote the index
for the first $r$ primes. Recall that
$T_{q,r}=\QQ(\zeta_q,p_1^{1/q},\ldots,p_r^{1/q})$. Suppose
$\zeta_{T_{q,r}}$ has no zero in $\Re s>1-\delta$ for the ranks
under consideration. For every fixed $\epsilon>0$, uniformly for
\[
 1\le r\le\frac{\delta L-(2+\epsilon)\ell}{\log q},
\]
one has
\[
 \Px(q\mid J_p)=\frac{1+o(1)}{(q-1)q^r}.
\]
Consequently, under this hypothesis at all ranks, for each
$0<c<\delta/\log q$ there are infinitely many $p$ with
$\kappa(p)>\lfloor c\log p\rfloor$.
\end{proposition}
\begin{proof}
The valuation matrix at the first $r$ primes is the identity, so
$n=[T_{q,r}:\QQ]=(q-1)q^r$ by \eqref{eq:qrank}. The
$q^r$ character conductors of $T_{q,r}/F_q$ have norms at most
$\mathcal Q=\mathcal Q_{q,r}$ as in \eqref{eq:manycond}. Multiplying them bounds
the relative discriminant norm by $\mathcal Q^{q^r}$. Hence
\[
 \frac{\log\Delta_{T_{q,r}}}{n}
 \le\frac{\log\Delta_{F_q}+\log\mathcal Q}{q-1}
 \ll_q 1+r\log(2r)\ll_q L\ell .
\]
The displayed rank restriction implies $r=O_{q,\delta}(L)$ and
$p_r\ll_{q,\delta}L\ell<x$. By \cref{lem:split} and
\eqref{eq:Ifsw} at both endpoints, the number of primes in the
dyadic interval with $q\mid J_p$ is
\[
 \frac{\Li(2x)-\Li(x)}{n}+O_{q,\delta}(x^{1-\delta}L\ell).
\]
The main term has size $\asymp_q x/(q^rL)$. Exponentiating the
assumed bound on $r\log q$ gives $q^r\le x^\delta L^{-2-\epsilon}$.
Thus the relative error is bounded by a constant depending only
on $q$ and $\delta$ times
\[
 \frac{x^{1-\delta}L\ell}{x/(q^rL)}
 =q^r x^{-\delta}L^2\ell
 \le\ell L^{-\epsilon}=o(1).
\]
Division by $N_x\sim\Li(2x)-\Li(x)$ proves the asymptotic.
Take $r=\lfloor c\log(2x)\rfloor$ with $c\log q<\delta$. The
linear gap $(\delta-c\log q)L$ dominates $(2+\epsilon)\ell+O(1)$,
and the main term is $\gg_q x^{1-c\log q}/L\to\infty$.
Each prime counted satisfies
$\kappa(p)>r\ge\lfloor c\log p\rfloor$. Infinitely many disjoint
dyadic intervals give infinitely many such primes.
\end{proof}

Even taking $\delta=1/2$ and $q=2$, the constant reached this way
is at most $1/(2\log 2)<1$. At $r=\lfloor L\rfloor$ the expected
square-obstruction count has order $x^{1-\log 2}/L$, smaller than
the square-root error in this approach. Thus this argument supplies
no assertion of infinitely many failures at Brown and Zassenhaus's
specified length.

\subsection{Counting all failures at a growing rank}\label{sec:Iplus}

The preceding fixed-level estimate counts a subset of the failures.
To estimate the entire exceptional set, we now impose a zero-free
hypothesis on several fields at once. Unlike \cref{thm:Iwidth},
the hypothesis involves all the generators. We do not presume
independence of the splitting conditions at different primes.

Put
\[
 Z=x^{\delta/2},\qquad
 H_x=\frac{\Li(2x)-\Li(x)}{N_x},\qquad
 \mathcal E_\delta(x)=x^{-\delta/2}L^2 .
\]
In particular $H_x=1+o(1)$ by the prime number theorem.
We retain this factor in additive estimates to avoid requesting
a power saving in the ordinary prime number theorem.

\begin{theorem}\label{thm:Iplus}
Fix $0<\delta\le1/2$ and take a tuple as in \eqref{eq:tuple}
with $1\le r\le L$. Assume for every prime $q\le Z$ that
the rank $s_q$ in \eqref{eq:qrank} is $r$ and that $\zeta_{K_q}$ has no zero
in $\Re s>1-\delta$. Then, uniformly over these tuples,
\begin{equation}\label{eq:Iplus}
 \Px(J_p>1)=H_x 2^{-r}
       +O_{A,\delta}\bigl(3^{-r}+\mathcal E_\delta(x)\bigr).
\end{equation}
If the same zero-free region holds for $\zeta_{K_6}$, then
\begin{equation}\label{eq:Iplus6}
 \Px(J_p>1)=H_x\left(2^{-r}+\frac{1-2^{-r}}{2\cdot3^r}\right)
       +O_{A,\delta}\bigl(5^{-r}+\mathcal E_\delta(x)\bigr).
\end{equation}
Both formulas apply in particular to distinct prime generators
of the indicated height under their respective zero-free hypotheses.
\end{theorem}

\begin{proof}
\emph{The cost of summing over prime levels.}
For $q\le Z$, start with $F_q$ and adjoin $a_i^{1/q}$ one at a time.
Each step has degree at most $q$, and the product of the degrees is
$q^r$ by \eqref{eq:qrank}. Hence every step has degree $q$.
The relative discriminant divides the ideal generated by
$q^q a_i^{q-1}$, the absolute value of the polynomial discriminant.
For a step from $B$ to $B'$ the discriminant tower formula gives
\[
 \frac{\log\Delta_{B'}}{[B':\QQ]}
 \le\frac{\log\Delta_B}{[B:\QQ]}
        +\log q+(1-1/q)\log a_i.
\]
Adding the inequalities and using
$\log\Delta_{F_q}\le(q-1)\log q$ gives
\[
 \frac{\log\Delta_{K_q}}{n_q}
 \le (r+1)\log q+\sum_{i=1}^r\log a_i\ll_A L^2 .
\]
All the fields are Galois over $\QQ$. For the identity class,
\eqref{eq:Ifsw} bounds the absolute error at $y=x,2x$
by a constant times
\[
 y^{1-\delta}
 \left(\frac{\log\Delta_{K_q}}{\delta n_q}+\log y\right).
\]
The division of the discriminant term by $n_q$ is essential.
Since $q$ and all $a_i$ are smaller than $x$, \cref{lem:split}
applies throughout the interval. Subtracting the endpoint estimates
and dividing by $N_x\asymp x/L$ gives
\begin{equation}\label{eq:Ipluslocal}
 \Px(q\mid J_p)=\frac{H_x}{(q-1)q^r}
                   +O_{A,\delta}(x^{-\delta}L^3).
\end{equation}
Since $\log Z=\delta L/2$, the sum of the absolute errors is
\[
 \ll_{A,\delta} \pi(Z)x^{-\delta}L^3
 \ll_{A,\delta} Zx^{-\delta}L^2=\mathcal E_\delta(x).
\]

\smallskip\noindent
\emph{The remaining levels.}
For $b=3$ or $5$, the contribution from $b\le q\le Z$ is at most
$O_{A,\delta}(b^{-r}+\mathcal E_\delta(x))$ by the union bound.
Indeed, $q^{-r}\le b^{-r}(b/q)$ when $q\ge b$ and $r\ge1$, so
\[
 \sum_{q\ge b}\frac1{(q-1)q^r}
 \le b^{-r}\sum_{j\ge b}\frac{b}{j(j-1)}
 =\frac{b}{b-1}b^{-r}.
\]
For a prime factor $q>Z$ one necessarily has $J_p>Z$.
By Markov's inequality and \cref{lem:moment} with $k=r$,
\[
 \Px(J_p>Z)\ll_A x^{-\delta/2}(1+r\ell e^{L/r}).
\]
If $r\ge\delta L/(8\log5)$ then $e^{L/r}\le5^{8/\delta}$
and $r\ell\le L^2$, giving $O_{A,\delta}(\mathcal E_\delta(x))$.
For $\lceil4/\delta\rceil\le r<\delta L/(8\log5)$, we have
$e^{L/r}\le x^{\delta/4}$ and $5^{-r}>x^{-\delta/8}$. Consequently
the same Markov bound is $O_A(x^{-\delta/4}L^2)=O_{A,\delta}(5^{-r})$,
since $x^{-\delta/8}L^2\to0$. For smaller $r$ we use
$1\le 5^{\lceil4/\delta\rceil}5^{-r}$. This proves in both cases that
\begin{equation}\label{eq:Iplustail}
 \Px(\exists\ q\ge b\text{ prime with }q\mid J_p)
       \ll_{A,\delta} b^{-r}+\mathcal E_\delta(x).
\end{equation}
Use $b=3$ and \eqref{eq:Ipluslocal} at $q=2$ to obtain
\eqref{eq:Iplus}.

\smallskip\noindent
\emph{The joint square and cube obstruction.}
The intersection $K_2\cap K_3$ has degree dividing both $2^r$
and $2\cdot3^r$. The group $\Gal(K_3/F_3)$ has odd order $3^r$,
so every homomorphism from $\Gal(K_3/\QQ)$ onto a group of order
two has this subgroup as kernel. Thus $F_3=\QQ(\sqrt{-3})$
is the only quadratic subfield of $K_3$. It cannot lie in the real
field $K_2$. The intersection is trivial, so \cref{lem:split} gives
\[
 K_6=K_2K_3,\qquad n_6=2^r\cdot2\cdot3^r .
\]
Starting at $K_2$, adjoin $\zeta_3$ and then the $r$ cube roots.
The degrees are $2,3,\ldots,3$ by the degree just computed.
The first step contributes at most $(\log3)/2$ to the normalized
logarithmic discriminant since $X^2+X+1$ has discriminant $-3$.
The remaining steps are bounded as above. Hence
$\log\Delta_{K_6}/n_6\ll_A L^2$. The additional zero-free hypothesis
and the same endpoint argument yield
$\Px(6\mid J_p)=H_x/n_6+O_{A,\delta}(x^{-\delta}L^3)$.
Now use
\[
 \Px(2\mid J_p\text{ or }3\mid J_p)
 =\Px(2\mid J_p)+\Px(3\mid J_p)-\Px(6\mid J_p)
\]
and \eqref{eq:Iplustail} with $b=5$. The main coefficient is
\[
 \frac1{n_2}+\frac1{n_3}-\frac1{n_6}
 =2^{-r}+\frac{1-2^{-r}}{2\cdot3^r}.
\]
The individual error $x^{-\delta}L^3$ is
$o(\mathcal E_\delta(x))$, giving \eqref{eq:Iplus6}.
For distinct prime entries the valuation matrix has an identity
minor, which verifies $s_q=r$ for every prime $q$.
\end{proof}

\begin{corollary}\label{cor:Iplusex}
For the first $r$ primes take $A=2$ and assume the prime-level
hypotheses of \cref{thm:Iplus} at all ranks up to $\lfloor L\rfloor$.
Then \eqref{eq:Iplus} holds with $\Px(\kappa(p)>r)$ on the left
for every positive integer $r$. In particular, for every fixed
$\epsilon>0$, if $r\to\infty$ and
\begin{equation}\label{eq:Ipluswindow}
 r\log2\le \tfrac{\delta}{2}L-(2+\epsilon)\ell ,
\end{equation}
then
\[
 \#\{x<p\le2x:\kappa(p)>r\}
                \sim\frac{x}{2^r\log x}.
\]
Under the additional hypotheses at level six,
\eqref{eq:Iplus6} also extends to all $r$. For $r\to\infty$
in the range $r\log3\le\delta L/2-(2+\epsilon)\ell$,
one has $\Px(J_p>1,\ 2\nmid J_p)\sim 1/(2\cdot3^r)$.
In this last range $r<\lfloor L\rfloor$ for all large $x$.
\end{corollary}
\begin{proof}
The first $\lfloor L\rfloor$ primes lie below $L^2$ for large $x$,
and at these lengths $\kappa(p)>r$ is equivalent to $J_p>1$.
For larger $r$, monotonicity bounds the left side by the probability
at $\lfloor L\rfloor$, which is $O_\delta(\mathcal E_\delta(x))$
since $\log2>\delta/2$. Both displayed main terms are then
$O(\mathcal E_\delta(x))$ as well. In \eqref{eq:Ipluswindow},
$2^r\mathcal E_\delta(x)\le L^{-\epsilon}$ and
$2^r3^{-r}\to0$, proving the first asymptotic. Its right side
tends to infinity. Thus for $0<c<\delta/(2\log2)$, taking
$r=\lfloor c\log(2x)\rfloor$ gives infinitely many failures
even at length $\lfloor c\log p\rfloor$. The wider infinitude
range in \cref{prop:Iexceptions} needs only the square obstruction.
For the last assertion subtract \eqref{eq:Ipluslocal} at $q=2$
from \eqref{eq:Iplus6}. This gives
\[
 \Px(J_p>1,\ 2\nmid J_p)
   =H_x\frac{1-2^{-r}}{2\cdot3^r}
      +O_\delta(5^{-r}+\mathcal E_\delta(x)).
\]
As $H_x\to1$ and $r\to\infty$, the two relative errors tend
to zero since $(3/5)^r\to0$ and $3^r\mathcal E_\delta(x)\le
L^{-\epsilon}$.
\end{proof}

\subsection{A sharper transition under the same zero-free width}
\label{sec:sharpwidth}
The announced ERH for Dedekind zeta functions
\cite[Theorem~1.1]{OAI384} would give $\delta=1/2$ in every
application below. The independent verification report
\cite{MIT384} concerns the formal challenge statements at the cited
revision. We use the explicit zero-free hypotheses in each result.
The next lemma develops the smooth explicit formula in the spirit of
\cite[Appendix~A]{OAI384}, with estimates uniform in the field and in
the transition width of the test function.

\begin{lemma}[A common conductor and a smooth estimate]\label{lem:sharpsmooth}
For the field $K_q$ of \eqref{eq:tuple} at a prime level $q$,
without any assumption on $s_q$,
\begin{equation}\label{eq:Irdsharp}
 \log\operatorname{rd}(K_q)\ll \log q+\sum_{i=1}^r\log a_i .
\end{equation}
For a finite Galois extension $E/\QQ$ put $n=[E:\QQ]$,
$D_E=\log\operatorname{rd}(E)$ and
$P_E=(\pi_1(2x,E)-\pi_1(x,E))/N_x$.
Suppose no prime in $[x/2,3x]$ ramifies in $E$ and
$\zeta_E$ has no zero in $\Re s>1-\delta$, $0<\delta\le1/2$.
For all sufficiently large $x$ one has
\begin{align}
 P_E&\ll n^{-1}+x^{-\delta}(D_E+1),\label{eq:Ismoothupper}\\
 \left|P_E-\frac{H_x}n\right|
 &\ll \frac{v}{n}
  +x^{-\delta}(D_E+1+\log(1/v))\log(2/v),
 \qquad 0<v\le1/4.\label{eq:Ismoothsharp}
\end{align}
The implied constants are absolute.
\end{lemma}
\begin{proof}
\emph{A simultaneous conductor bound.}
For each nontrivial extension $F_q(a_i^{1/q})/F_q$ the nonprincipal
characters have the same finite conductor $\mathfrak f_i$ and
$\log\Nm\mathfrak f_i\le q\log q+(q-1)\log a_i$, by the argument of
\cref{prop:medium}. Here $\Nm$ denotes absolute ideal norm. Take
$\mathfrak f_i$ to be the unit ideal in the trivial case.
The Kummer pairing of \cref{lem:rank} realizes every character of
$K_q/F_q$ as a product of powers of these individual characters.
At a prime ideal the conductor exponent of a product is at most the
maximum of the exponents, since all factors are trivial on the
deepest local unit subgroup in question. Hence all the finite
conductors divide the ideal least common multiple $\mathfrak f$ of
the $\mathfrak f_i$.

At the unique prime of $F_q$ above $q$, the contribution to
$\log\Nm\mathfrak f$ is bounded by the maximum of the preceding
individual bounds. Away from $q$, the ramification is tame, since
the relative Galois group has $q$-power order. Each conductor
exponent there is at most one, supported over primes dividing
$\prod_i a_i$ by \cref{lem:split}. The product of the norms of
the primes of $F_q$ above a rational prime $p$ is at most $p^{q-1}$.
Therefore
\[
 \log\Nm\mathfrak f
 \le q\log q+(q-1)\max_i\log a_i+(q-1)\sum_i\log a_i .
\]
There are $n_q/(q-1)$ characters. The conductor--discriminant formula
and the discriminant tower formula give
\[
 \log\operatorname{rd}(K_q)
 \le \log\operatorname{rd}(F_q)+\frac{\log\Nm\mathfrak f}{q-1}.
\]
Since $\operatorname{rd}(F_q)\le q$ and $q/(q-1)\le2$, this proves
\eqref{eq:Irdsharp}, also at $q=2$.

\smallskip\noindent
\emph{Smooth cutoffs.}
Choose a fixed nondecreasing smooth function $\psi$ that is zero
on $(-\infty,0]$ and one on $[1,\infty)$. For $0<v\le1/4$ set
\[
 \begin{aligned}
 w_+(t)&=\psi((t-1+v)/v)\psi((2+v-t)/v),\\
 w_-(t)&=\psi((t-1)/v)\psi((2-t)/v).
 \end{aligned}
\]
Then $0\le w_-\le\mathbf1_{(1,2]}\le w_+\le1$. Both weights have
support in $[1-v,2+v]$ and differ from the indicator in $L^1$
by at most $2v$. For either choice of $w$ let
\[
 g(t)=w(t)L/\log(xt)\quad(1-v\le t\le 2+v),\qquad
 G(s)=\int_0^\infty g(t)t^{s-1}\,dt ,
\]
where $g$ is extended by zero outside this interval. The transform
$G$ is entire. For $-1/2\le\sigma\le2$, the function
$y\mapsto g(e^y)e^{\sigma y}$ and its first two derivatives have
$L^1$ norms $O(1),O(1),O(1/v)$, respectively. In fact each
derivative of order $j=1,2$ of the cutoff is $O(v^{-j})$ on
intervals of total length $O(v)$ and is zero elsewhere. All other
factors have uniformly bounded derivatives of these orders.
With $u\in\mathbb R$, the substitution $t=e^y$ and zero, one or two
integrations by parts give
\begin{equation}\label{eq:Imellin}
 |G(\sigma+iu)|\ll
 \min\bigl((1+|u|)^{-1},v^{-1}(1+|u|)^{-2}\bigr).
\end{equation}

\smallskip\noindent
\emph{Local count of zeros.}
Let $\rho=\beta+i\gamma$ range over the nontrivial zeros of
$\zeta_E$, with multiplicity. Write $r_1,r_2$ for the numbers of
real places and complex conjugate pairs of $E$, so $r_1+2r_2=n$.
Write $\Gamma_{\rm Eul}$ for Euler's gamma function, set
$\Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma_{\rm Eul}(s/2)$, and let
\[
 \Xi_E(s)=s(s-1)\Delta_E^{s/2}
 \Gamma_{\mathbb R}(s)^{r_1+r_2}
 \Gamma_{\mathbb R}(s+1)^{r_2}\zeta_E(s).
\]
By the analytic continuation and functional equation for Dedekind
zeta functions (see \cite{LO}), $\Xi_E$ is entire of order one,
$\Xi_E(s)=\Xi_E(1-s)$, and its zeros are precisely the $\rho$.
Pairing zeros about $1/2$ in the Hadamard product cancels the
linear exponential term. Indeed, after translation by $1/2$ the
product over pairs is even, and any central zero has even multiplicity.
The exponential factor must therefore be even and hence constant.
Thus
\[
 \Re\frac{\Xi_E'}{\Xi_E}(2+iu)
 =\sum_\rho\frac{2-\beta}{(2-\beta)^2+(u-\gamma)^2}.
\]
The real-part series converges absolutely by the inverse-square
summability of zeros of an entire function of order one. The
logarithmic derivative of the Euler product on $\Re s=2$ is
$O(n)$, by comparison with $-n\zeta'(2)/\zeta(2)$ for the Riemann
zeta function $\zeta$. The gamma factors contribute
$O(n\log(3+|u|))$ by Stirling's formula and the discriminant
factor contributes $\tfrac12 nD_E$. Each summand for
$|\gamma-u|\le1$ is at least $1/5$. Therefore
\begin{equation}\label{eq:Ilocalzeros}
 \#\{\rho:|\gamma-u|\le1\}\ll n(D_E+\log(3+|u|)).
\end{equation}
For later use write $W_E(v)=(D_E+1+\log(1/v))\log(2/v)$.
With $T=1/v$, integral comparison gives
\begin{align*}
 \sum_{0\le j\le T}\frac{D_E+\log(3+j)}{1+j}
 &\ll (D_E+\log(3+T))\log(2+T),\\
 T\sum_{j>T}\frac{D_E+\log(3+j)}{(1+j)^2}
 &\ll D_E+\log(3+T).
\end{align*}
For the second bound, sum on $2^kT<j\le2^{k+1}T$, using
$\sum_{k\ge0}2^{-k}(1+k)<\infty$. The zero-free hypothesis,
\eqref{eq:Imellin} and \eqref{eq:Ilocalzeros} now show that
\begin{equation}\label{eq:Izerosum}
 \frac1n\sum_\rho |x^\rho G(\rho)|
 \ll x^{1-\delta}W_E(v).
\end{equation}

\smallskip\noindent
\emph{Contour shift.}
For a nonzero integral ideal $\mathfrak a$ of $E$ put
$\Lambda_E(\mathfrak a)=\log\Nm\mathfrak p$ if
$\mathfrak a=\mathfrak p^j$ for a prime ideal $\mathfrak p$ and
$j\ge1$, and zero otherwise. Mellin inversion and absolute
convergence on $\Re s=2$ give
\[
 \frac1n\sum_{\mathfrak a}\Lambda_E(\mathfrak a)g(\Nm\mathfrak a/x)
 =\frac1{2\pi i n}\int_{2-i\infty}^{2+i\infty}
     -\frac{\zeta_E'}{\zeta_E}(s)x^sG(s)\,ds.
\]
Shift the line to $\Re s=-1/2$. The pole at $1$ contributes
$xG(1)/n$, and each nontrivial zero contributes $-x^\rho G(\rho)/n$
with its multiplicity. The order of $\zeta_E$ at zero is
$r_1+r_2-1$, so its normalized contribution is $O(1)$.
No other trivial zero lies between the two lines.

For completeness, take $E,x,v$ fixed while moving the horizontal
edges to infinity. By \eqref{eq:Ilocalzeros} an interval $[j,j+1]$
at large integer height contains a point $u_j$ at distance
$\gg_E1/\log(3+j)$ from all zero ordinates. Indeed the intervals
of that radius around the $O_E(\log(3+j))$ ordinates in $[j-1,j+2]$
have total length less than one if the constant is sufficiently small.
Complex conjugation gives the same separation at $-u_j$.
For $s=\sigma+iu_j$, $-1/2\le\sigma\le2$, subtract the logarithmic
derivative of the Hadamard product at $s_0=2+iu_j$. The difference is
\[
 \frac{\Xi_E'}{\Xi_E}(s)-\frac{\Xi_E'}{\Xi_E}(s_0)
 =\sum_\rho\frac{s_0-s}{(s-\rho)(s_0-\rho)} .
\]
The zeros within unit distance in height contribute
$O_E(\log^2(3+j))$. At distances between $k$ and $k+1$, $k\ge1$,
the bound is $O_E(\log(3+j+k)/k^2)$, summable with total
$O_E(\log(3+j))$. Stirling's formula and the absolutely convergent
Euler product at $s_0$ thus give
$\zeta'_E(s)/\zeta_E(s)=O_E(\log^2(3+j))$ on the horizontal edges.
By \eqref{eq:Imellin} their integrals tend to zero.

On $\Re s=-1/2$ the functional equation, Stirling's formula and
absolute convergence at $3/2$ give
\[
 \frac1n\left|\frac{\zeta_E'}{\zeta_E}(-1/2+iu)\right|
 \ll D_E+\log(3+|u|).
\]
Applying the two preceding summation bounds to the integral over
unit intervals gives a normalized remainder $O(x^{-1/2}W_E(v))$.
Thus \eqref{eq:Izerosum} yields, with an absolute constant,
\[
 \frac1n\sum_{\mathfrak a}\Lambda_E(\mathfrak a)g(\Nm\mathfrak a/x)
 =\frac{xG(1)}n+O\bigl(x^{1-\delta}W_E(v)\bigr).
\]

\smallskip\noindent
\emph{Extraction of split primes.}
For a rational prime $p$ write $f_{\mathfrak p}$ for the residue
degree at a prime $\mathfrak p$ above $p$. The coefficient multiplying
$\log p$ at norm $p^m$ after division by $n$ is
\[
 \frac1n\sum_{\substack{\mathfrak p\mid p\\f_{\mathfrak p}\mid m}}
 f_{\mathfrak p}\le1,
\]
by the degree formula with ramification indices. Since $g$ is bounded,
the total cost for $m\ge2$ is
\[
 \ll\sum_{2\le m\le\log(3x)/\log2}
          \sum_{p\le(3x)^{1/m}}\log p
 \ll\sqrt x+x^{1/3}\log x\ll\sqrt x
\]
by Chebyshev's estimate. For $m=1$, the primes on the support
are unramified. In a Galois extension their residue degrees are
all equal, so the coefficient is one exactly at completely split
primes and zero elsewhere. Since $\delta\le1/2$, we have proved
\[
 L\sum_{p\ {\rm split}}w(p/x)
 =\frac{xG(1)}n+O\bigl(x^{1-\delta}W_E(v)\bigr).
\]
Replacing $w$ by the indicator in the integral defining $G(1)$
costs $O(v)$, so $xG(1)=L(\Li(2x)-\Li(x))+O(vx)$. Divide by
$LN_x\asymp x$ and use the two bounding weights. This gives
\eqref{eq:Ismoothsharp}. Taking $v=1/4$ and using $H_x=O(1)$ gives
\eqref{eq:Ismoothupper}.
\end{proof}

\resultroom
\begin{theorem}[Relative and aggregate windows]\label{thm:Isharp}
Fix $0<\delta\le1/2$ and let $\lambda_{\rm gap}(x)$ be any real function
tending to positive infinity.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Under the fixed-prime hypotheses of \cref{prop:Iexceptions},
the same relative asymptotic holds whenever
\begin{equation}\label{eq:Isharpone}
 r\log q\le\delta L-\ell-\log\ell-\lambda_{\rm gap}(x).
\end{equation}
\item For \cref{thm:Iplus} let the upper limit on prime levels
instead be any $Z'$ with
$x^{\delta/2}\le Z'\le x^{\delta/2}\sqrt{L\ell}$. Then
\eqref{eq:Iplus} and, with the extra hypothesis on $K_6$,
\eqref{eq:Iplus6} hold with the error term $\mathcal E_\delta(x)$
replaced by
\begin{equation}\label{eq:Isharpagg}
 x^{-\delta} Z'+L\ell/Z' .
\end{equation}
For $r\ge2$ one may weaken the assumptions for $Y<q\le Z'$,
where $Y=x^{\delta/4}$. In this range it suffices to assume
zero-free width $\delta$ for $F_q(a_1^{1/q},a_2^{1/q})$, and
the condition $s_q=r$ may be omitted.
\end{enumerate}
For the first $r$ primes, choosing $Z'=x^{\delta/2}\sqrt{L\ell}$
gives an analytic error of $O_{\delta}(x^{-\delta/2}\sqrt{L\ell})$,
alongside the terms $O(3^{-r})$ or $O(5^{-r})$, respectively.
The two asymptotic windows in \cref{cor:Iplusex} for $r\to\infty$
can be enlarged, with the corresponding hypotheses, to
\[
 r\log b\le\delta L/2-\tfrac12(\ell+\log\ell)-\lambda_{\rm gap}(x),
 \qquad b=2,\ 3,\quad\text{respectively}.
\]
\end{theorem}
\begin{proof}
For the fields in (i) and (ii), the only possible ramified primes
divide the level or a generator, by \cref{lem:split}. These are
all $<x/2$ for large $x$ since $Z'=o(x)$ and the generator heights
are bounded by a fixed power of $L$.

In (i), write $E=T_{q,r}$, so $n_q=(q-1)q^r$ and
$D_E\ll_q L\ell$ by \eqref{eq:Irdsharp}, since $r=O_q(L)$ and
$p_r\ll_q L\ell$. Set $v=n_q x^{-\delta}L\ell$. Then
\[
 x^{-\delta}\le v\le(q-1)e^{-\lambda_{\rm gap}(x)}=o(1)
\]
by \eqref{eq:Isharpone} and $e^{\ell+\log\ell}=L\ell$.
Thus $v\le1/4$ eventually and $\log(1/v)\le L$. Apply
\eqref{eq:Ismoothsharp} to obtain
$|n_q\Px(q\mid J_p)-H_x|\ll_q v\log(2/v)=o(1)$.
This proves the result since $H_x\to1$.

For (ii), let $Y=x^{\delta/4}$. When $r=1$, the probability
and both main terms are bounded, and the terms $3^{-1}$ and
$5^{-1}$ absorb these bounds. Hence take $2\le r\le L$.
For $b=3,5$, sum \eqref{eq:Ismoothupper} at $b\le q\le Y$
with $E=K_q$. The terms $1/n_q$ sum to $O(b^{-r})$ as before.
The bound \eqref{eq:Irdsharp} gives
$\log\operatorname{rd}(K_q)\ll_A\log q+r\ell\ll_A L\ell$.
The errors sum to $O_A(x^{-\delta}Y L\ell)$, which is
$o(x^{-\delta}Z')$ since $Y/Z'\le x^{-\delta/4}$. 
For $Y<q\le Z'$ retain only $a_1,a_2$. Their valuation columns
have a nonzero integer minor of order two by independence.
Every valuation is at most $\log a_i/\log2\le A\ell/\log2$,
so the absolute value of that minor is at most
$2(A\ell/\log 2)^2<Y$ for large $x$. The columns therefore have
rank two modulo every prime in this range. Put
$E=F_q(a_1^{1/q},a_2^{1/q})$. By
\eqref{eq:qrank} and \eqref{eq:Irdsharp} it has degree $(q-1)q^2$ and
$D_E\ll_A L$. The extension $K_q/E$ is abelian as $K_q/F_q$
is abelian. Thus $\zeta_{K_q}/\zeta_E$ is a product of entire
nonprincipal Hecke $L$-functions, and the zero-free hypothesis
for $K_q$ implies the required one for $E$. Splitting in $K_q$
forces splitting in $E$. Since $\sum_{q>Y}1/((q-1)q^2)\ll Y^{-2}$
and $\log Z'\ge\delta L/2$, summing \eqref{eq:Ismoothupper} costs
\[
 \ll_{A,\delta} Y^{-2}+x^{-\delta}L\pi(Z')
 \ll_{A,\delta} x^{-\delta}Z'.
\]
The saving comes from retaining just two radicals before applying
the smooth estimate. For $q>Z'$ use \cref{lem:moment} to get
$\Px(J_p>Z')\ll_A (1+r\ell e^{L/r})/Z'$.
If $r\ge\delta L/(8\log5)$ then $e^{L/r}\le5^{8/\delta}$, giving
$O_{A,\delta}(L\ell/Z')$. For smaller $r$, the corresponding cases
in the proof of \cref{thm:Iplus} give $O_{A,\delta}(5^{-r})$ since
$Z'\ge x^{\delta/2}$. Together these bounds give
\[
 \Px(\exists\,q\ge b\text{ prime with }q\mid J_p)
 \ll_{A,\delta} b^{-r}+x^{-\delta}Z'+L\ell/Z'
 \qquad(b=3,5).
\]
At the individual levels $2,3,6$ the errors in \cref{thm:Iplus} are
$O_{A,\delta}(x^{-\delta}L^3)$ each, absorbed by
\eqref{eq:Isharpagg}. The inclusion--exclusion computation in \cref{thm:Iplus}
now gives (ii). At $Z'=x^{\delta/2}\sqrt{L\ell}$ the expression
in \eqref{eq:Isharpagg} equals $2x^{-\delta/2}\sqrt{L\ell}$.
In the stated window for $b=2$ or $3$,
\[
 b^r x^{-\delta/2}\sqrt{L\ell}\le e^{-\lambda_{\rm gap}(x)}\longrightarrow0.
\]
The remaining relative errors are $O((2/3)^r)$ and $O((3/5)^r)$,
respectively, as in \cref{cor:Iplusex}. For initial segments longer
than $\lfloor L\rfloor$, monotonicity still gives the asserted
additive bounds since $2^{-\lfloor L\rfloor}=o(x^{-\delta/2})$.
\end{proof}

\section{A finite census at the Brown--Zassenhaus length}\label{sec:census}

For each of the $3{,}001{,}131$ primes $7\le p\le50{,}000{,}000$
we computed $m=\lfloor\log p\rfloor$, $\kappa(p)$ and the index
$J_{p,m}$, where for $1\le j\le\pi(p-1)$ we write
\[
 J_{p,j}=[\FF_p^\times:\langle p_1,\ldots,p_j\bmod p\rangle].
\]
Thus $J_{p,j}$ is $J_p$ for the first $j$ primes. Bertrand's postulate gives $p_m\le 2^m$ by induction, so
$p_m\le p^{\log 2}<p$. At the two omitted odd primes $3$ and $5$, the
orders of $2$ are $2$ and $4$, respectively, so $\kappa(p)=1=m$.
The finite value of $N(50{,}000{,}000)$ is therefore nine.

\begin{table}[htbp]
\centering
\caption{All failures through $50{,}000{,}000$. The last column gives
the first prime quadratic nonresidue modulo $p$.}\label{tab:census}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & $m$ & $\kappa(p)$ & $J_{p,m}$ & $p_{\kappa(p)}$ \\
\midrule
$7$ & 1 & 2 & 2 & 3 \\
$18{,}191$ & 9 & 10 & 2 & 29 \\
$31{,}391$ & 10 & 11 & 2 & 31 \\
$366{,}791$ & 12 & 14 & 2 & 43 \\
$514{,}751$ & 13 & 14 & 2 & 43 \\
$22{,}000{,}801$ & 16 & 17 & 2 & 59 \\
$36{,}415{,}991$ & 17 & 18 & 2 & 61 \\
$40{,}101{,}071$ & 17 & 18 & 2 & 61 \\
$48{,}473{,}881$ & 17 & 19 & 2 & 67 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Determining the cutoffs exactly}
For integers $1\le k\le18$, set $S(k)=\sum_{j=0}^{100}k^j/j!$.
The ratio of two consecutive terms following the first omitted
term is at most $k/102$. Summing a geometric series gives
\[
 S(k)<e^k\le S(k)+\frac{k^{101}}{101!\,(1-k/102)}.
\]
The floors of the two rational endpoints agree for every $k$ in
this range. The list ends with $\lfloor e^{18}\rfloor=65{,}659{,}969$.
For an integer $p$ in the census, $p>\lfloor e^k\rfloor$ exactly
when $p>e^k$, since the two strict bounds certify that $e^k$ is
between consecutive integers. Counting the true comparisons gives
$m$ without rounding a logarithm.

\subsection{First computation, by orders}
Write $M=p-1$. For each base $a=p_i<p$, start with $t=M$.
For every prime $q\mid M$ divide $t$ by $q$ repeatedly while
$q\mid t$ and $a^{t/q}\equiv1\pmod p$. At each step
$\ord_p(a)$, the order of $a$ modulo $p$, divides $t$.
A failed division cannot later succeed, since a later test would
use an exponent dividing the earlier one. If $t/\ord_p(a)>1$
at termination, a prime divisor of this ratio would permit another
division. Hence $t=\ord_p(a)$.

In a cyclic group of order $M$, subgroups of orders $t_i$ generate
the subgroup of order $\lcm_i t_i$. Indeed, writing a generator
of the ambient group as $g$, the subgroup of order $t_i$ is
$\langle g^{M/t_i}\rangle$. B\'ezout's identity therefore gives
\[
 J_{p,j}=\gcd_{1\le i\le j}\frac{M}{\ord_p(p_i)}
       =\frac{M}{\lcm_{1\le i\le j}\ord_p(p_i)}.
\]
Once the running gcd reaches one, it remains one. Its first such
position is $\kappa(p)$.

\subsection{Second computation, by prime powers}
For each prime $q\mid M$ define
\[
 j_q=\min\{i:p_i<p,\ p_i^{M/q}\not\equiv1\pmod p\}.
\]
The subgroup of order $M/q$ is exactly the kernel of the map
$a\mapsto a^{M/q}$. Since all primes below $p$ generate the full
group, $j_q$ exists. The prefix subgroup lies in that kernel
exactly when $q\mid J_{p,j}$, equivalently when $j<j_q$.
Testing all prime divisors thus gives
\[
 \kappa(p)=\max_{q\mid M}j_q,\qquad
 v_q(J_{p,m})=\max\{0\le b\le v_q(M):
     p_i^{M/q^b}\equiv1\pmod p\text{ for all }i\le m\}.
\]
The second equality follows by using the subgroup of order $M/q^b$
in the same argument. The product of these prime powers gives
$J_{p,m}$. This computation requires no individual orders.

\subsection{Witnesses and checks}
In all nine rows $J_{p,m}=2$, so the subgroup at length $m$ equals
the squares. Its index can only stay two or fall to one. The first
prime quadratic nonresidue therefore gives precisely the missing
generator. For example, modulo $7$ one has $2^3\equiv1$ and
$3^3\equiv-1$. The first subgroup has order $3$, and adjoining
$3$ generates the group of order $6$. For $p=366{,}791$ the
twelfth and thirteenth prefix indices are both two. The next prime
is $43$, and $43^{183395}\equiv-1\pmod{366791}$. This explains
why one additional prime need not suffice.

The two CPU implementations use separate prime sieves, factorizations
and modular exponentiation routines. They produced identical records
$(p,m,\kappa(p),J_{p,m})$ in increasing order of $p$. A CUDA
implementation of order descent gave the same SHA-256 digest of all
$48{,}018{,}096$ bytes. The companion archive specifies the encoding
and supplies the witnesses. This computation establishes a finite
count and gives no asymptotic estimate.

\section{Conclusions and scope}

The varying-rank problem admits a finite description because large
levels are excluded by three distinct estimates and the surviving
small-degree fields fit into a single radical field of level below
the height exponent. For initial primes this gives
\eqref{eq:bz} without a hypothesis on zeros. The loss
$L/(r\ell)$ in the method comes from the length of the interval
between $U_0$ and $V_0$ on the logarithmic scale. At rank comparable
to $L/\ell$ our unconditional bound no longer forces a vanishing exceptional
proportion.

The single-base hypothesis in \cref{thm:Iwidth} gives density
one even for arbitrarily slowly growing lengths. A separate
hypothesis at growing rank yields the exceptional probability
in \cref{thm:Iplus}. For $\delta=1/2$, \cref{thm:Isharp}
reduces the analytic error to $O_A(x^{-1/4}\sqrt{L\ell})$.
These estimates leave open the unboundedness
of $N(X)$ at the full Brown--Zassenhaus length.
Pappalardi \cite[p.~865]{P97} attributes this assertion to the lower
bound of Graham and Ringrose \cite{GR} for the least quadratic
nonresidue. To infer a failure of generation from an initial run
of quadratic residues alone, that run must reach the
$\lfloor\log p\rfloor$th prime, of size asymptotic to
$\log p\log\log p$. The lower bound of order
$\log p\log\log\log p$ quoted in that argument does not, by itself,
reach this scale. The density result above is independent of this issue.

For fixed initial segments the relevant obstruction is the sum of
the reciprocal prime-level degrees. A determinant of the large-prime
valuation matrix reduces the exponential-rate criterion to finitely
many ranks under polynomial growth. The prime-density interpretation
in \cref{prop:grh} assumes GRH for the stated fields.
The additional results of \cref{sec:weakzero} specify their
zero-free hypotheses separately. In the finite range of
\cref{tab:census} the quadratic obstruction accounts for every
failure. This observation does not exclude other obstructions at
larger primes.

\subsection{Two questions without hypotheses on zeros}
The loss in \cref{sec:criticalclassification} leaves a precise test
for strengthening the critical-scale lower bound. For the initial
primes the probability of divisibility of the index by any fixed
prime tends to zero. Thus tightness of $J_p$ would force generation
with probability tending to one. Indeed, first bound the index by a
fixed $H$ outside a set of probability less than $\epsilon$, then
sum over the finitely many primes at most $H$. The converse follows
by taking $H=1$ in the limiting estimate.

\begin{question}\label{que:tight}
For every fixed $c>0$, is the family of indices of the first
$\lfloor c L/\ell\rfloor$ primes tight as $x$ tends to infinity?
\end{question}

For the longer initial segment, even a vanishing exceptional
proportion can hide infinitely many exceptions. The lower bound in
\cref{sec:oddpowers} counts exceptions for shorter segments.
Adjoining primes can destroy their common cubic obstruction.
\begin{question}\label{que:infinite}
Is $\kappa(p)>\lfloor\log p\rfloor$ for infinitely many primes?
\end{question}

\section*{Code and reproducibility}
The code and data for the finite census in \cref{sec:census} are
available on Zenodo (version 1.0.0,
\href{https://doi.org/10.5281/zenodo.25142457}{DOI 10.5281/zenodo.25142457}).
The archive includes the full census, two independent C++17 programs,
an optional CUDA implementation and a Python verifier.
Running \texttt{python3 verify.py} regenerates the census on a CPU and
compares every record. The command \texttt{python3 verify.py --quick}
checks individual certificates and examples. The analytic proofs are
independent of the census.

\section*{Use of artificial intelligence}
OpenAI ChatGPT and Codex were used in developing and checking arguments,
searching the literature, preparing computational checks and drafting
the manuscript.

\end{document}